\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Chow--Lefschetz projectors}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ch}{\operatorname{Hom}}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Chow--Lefschetz projectors]{Chow--Lefschetz projectors: structural criteria, descent and Griffiths groups}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}

\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}

\begin{document}
\begin{abstract}
We separate membership of an idempotent in the divisor algebra from existence of a retraction and membership up to isomorphism. Two obstructions over the ground field give a criterion for a specified projector. One rational graph encodes membership of an arbitrary class at the cost of changing the summand. Graphs on constant abelian varieties realize prescribed descent fields inside a tower. In dimension three the variation at a fixed Betti class recovers a rational Griffiths group under the stated equivalence.
Over infinite fields a single split graph to a fixed Grassmannian tests a list of classes in all degrees up to the target dimension under a numerical independence condition. On a Weil fourfold we give an abstract Lefschetz summand realized by split dominant graphs for which every graph projector fails even numerically. For constant products of elliptic curves we exhibit a split space of independent graph obstructions and compute its dimension from the Galois action.
For every smooth even-dimensional quadric of positive dimension we characterize the existence of split dominant graphs over the complex numbers and, under commutativity of the endomorphism algebra, of such graphs with Lefschetz projector.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{s:intro}
Kahn's Question~6.3 \cite{KahnCL} concerns the projector displaying a motive as a summand of an abelian motive. Forgetting the inclusion can change the answer. The separate negative answer to the general simplicity variant is due to O'Sullivan, as recorded by Kahn.

We use rational Chow groups. For $A$ abelian write $\mathsf L^*(A)$ for the algebra generated by divisors over the field of definition. A Lefschetz projector means a projector belonging to $\mathsf L^*(A\times A)$. We start with graphs, then allow the inclusion and retraction to vary independently. Sections~\ref{field27}--\ref{multi30sec} treat descent and the ground-field obstructions. Sections~\ref{grass31sec} and~\ref{grfour31sec} determine what changes for Grassmannian targets. The distinction in Kahn's question is substantive even if one varies the dominant rational map over all split graphs with fixed source and target.

\subsection{Main results}
Write $h(X)$ for the rational Chow motive of a smooth projective
variety $X$. A map $j:h(X)\to h(A)$ is split if it has a left inverse
$r$. The corresponding projector is $jr$ and depends on $r$.
For a sum of Tate motives, the columns of $j$ are its restrictions
to the individual summands and the rows of $r$ its components on
those summands. Multiplication of endomorphisms means composition,
with the rightmost map applied first. For a rational map, pullback
means the correspondence given by the
transpose of the graph closure. A divisor algebra is taken on the
source or its square as appropriate. A Betti fiber is the set of
correspondences with one specified rational cohomology class.
For projective space the normalized projector uses the graph
pullbacks of the powers of the hyperplane and the dual rows obtained
by multiplying the complementary columns by $L^{g-d}$ and normalizing
their pairings. Here $g=\dim A$, $d$ is the target dimension and
$L$ is the chosen very ample class on the source. For a base ideal
$\mathcal I$ with blowup $\pi:B\to A$ and
$\mathcal I\mathcal O_B=\mathcal O_B(-E)$, the pushed Segre
component in positive codimension $i$ is $(-1)^{i-1}\pi_*(E^i\cap[B])$.
We write $\operatorname{cl}$ for Betti cycle class and use the
rational Griffiths group of homologically trivial cycles modulo
algebraic equivalence.

\begin{introtheorem}[Graph projectors]\label{X}
For $1\le d\le g$ and a dominant rational map from a complex abelian $g$-fold to
$\mathbb P^d$, the normalized projector of \eqref{eq:graphfive}
belongs to the divisor algebra exactly when the pushed Segre
components of the base scheme through codimension $d$ do.
For a fixed very ample class $L$, let $q_{L,d}$ be the projector of a
general linear system of $d+1$ sections of $L$, and $q_L=q_{L,g}$.
At its Betti class every triple product of differences from $q_{L,d}$
vanishes in Chow, and this exponent is optimal in general.
For $d=g=3$, modulo algebraic equivalence, the span of its differences
from $q_L$ with fixed Betti class $\operatorname{cl}(q_L)$ is canonically
isomorphic, for the chosen $L$, to the rational Griffiths group in
codimension two. Products of any two such differences under composition
are zero.
\prooflink{s:projfive}
\end{introtheorem}

The normalized construction above chooses a particular retraction. We next fix only the inclusion and ask whether a suitable retraction exists.

\begin{introtheorem}[Inclusions of Tate summands]\label{AA}
Let $j:h(X)\to h(A)$ be a Chow correspondence over $\C$, where
$A$ is abelian and $h(X)$ is a sum of Tate motives. The maximal
split multiplicities of $j$ are its Betti ranks in the corresponding
degrees. If $j$ is split and all numerical columns are Lefschetz,
some retraction yields a Lefschetz projector precisely when all Chow
columns are Lefschetz. For a given retraction its rows must also be
Lefschetz, and together these conditions suffice. A split rational
graph to $\mathbb P^1\times\mathbb P^2$ can have singular graph
pairing.
\prooflink{s:viiitest}
\end{introtheorem}

For maps to projective space, even when inclusion and retraction
move together, an entire space of correspondences is lost in Betti
cohomology. We use vector bundles on the source to vary the pullbacks
of all hyperplane powers simultaneously.

\begin{introtheorem}[The space at one Betti class]\label{AB}
For $A,L,d$ as in Theorem~\ref{X} and an adequate equivalence
$\sim$ finer than or equal to Betti equivalence, let $V_\sim$ be
the direct sum in degrees $1$ through $d$ of the images of the
homologically trivial Chow groups. The span $W_\sim$ of differences
at the fixed Betti projector splits by evaluation on powers of $L$ as
\[
 W_\sim\simeq V_\sim\oplus
 \operatorname{span}\left\{\sum_{i=1}^{d-1}
 (L^{g-d}z_{d-i})\times z_i : z\in V_\sim\right\}.
\]
Composition is the ordered bilinear product of
Theorem~\ref{t:sixspan}. In Chow its nilpotence length is three for
every $2\le d\le g$, and two for $d=1$.
\prooflink{s:span}
\end{introtheorem}

We now allow an arbitrary abelian summand and use its nondegenerate pairing to test a retraction.

\begin{introtheorem}[Recovering the retraction]\label{AE}
Let $A$ be a complex abelian variety and $X$ smooth projective
over $\C$. A correspondence $j:h(X)\to h(A)$ of degree zero
splits precisely when it is injective on Betti realization and the
explicit complementary projector $Z$ of Theorem~\ref{t:phantom7}
vanishes. The latter condition is automatic for Kimura finite-dimensional
motives. In the split case put $G={}^t j S j$, using the
algebraic polarization of Section~\ref{s:images7} in the ring of
all degrees. A Lefschetz projector with inclusion $j$ exists
precisely when the degree-zero part of $jG^{-1}{}^tj S$ belongs
to the divisor algebra.
\prooflink{s:images7}
\end{introtheorem}

For a threefold we can prescribe all the columns of a single graph simultaneously.

\begin{introtheorem}[One graph with simultaneous prescribed classes]\label{AF}
Let $A/\C$ be an abelian threefold, $L$ very ample and $1\le d\le3$.
For each $1\le i\le d$ choose $x_i\in\mathrm{CH}^i(A)$ with
the Betti class of $L^i$. A single dominant rational map
$A\dashrightarrow\mathbb P^d$ pulls the $i$th power of the
hyperplane class back to a positive rational multiple of $x_i$
for every $i$. In the Betti fiber of $q_{L,3}$ all self-transpose
Chow idempotents arise as normalized graph projectors.
\prooflink{s:single7}
\end{introtheorem}

The graph question also admits a quantitative version. We use
the constant elliptic product and the permutation action on
the copies of its generic point in Section~\ref{field27}.
\begin{introtheorem}[A family of independent obstructions]\label{multi30intro}
Let $s\ge2$, let $A$ be a product of $s$ mutually nonisogenous
complex elliptic curves without complex multiplication and
let a group $G$ of order $n$ act regularly on the $n$ copies
in $A^n$. By the transferred algebra we mean the span of transfers of
divisor products from finite separable extensions. Set
$k=\mathbb C(A^n)^G$. Take the last graph columns of dominant
rational maps from $A_k$ to $\mathbb P^s$ and reduce them modulo
the ordinary divisor subspace. Their span in the resulting
quotient of the transferred algebra has dimension at least
\[
                       n^{s-1}-1 .
\]
The abstract projective-space summand is already available
over $k$.\prooflink{multi30sec}
\end{introtheorem}

The projective-space target can be replaced by a single Grassmannian
even for a list of input classes. Here $\operatorname{Gr}(r,r+s)$
parametrizes $r$-planes, and $s_\lambda$ denotes the Schur polynomial
of a partition in the $r$ by $s$ rectangle. A split graph means that
the transpose of the graph closure gives a split inclusion of rational
Chow motives. A projector for it must retain this inclusion.

\begin{introtheorem}[One graph for a list]\label{intrograss31}
Let $A$ be abelian over an infinite field, $r,s\ge1$, and
$d=rs\le\dim A$. Assume there are ample divisors $L_1,\ldots,L_r$
such that the classes $s_\lambda(L_1,\ldots,L_r)$ in each degree
are numerically independent. For arbitrary
$z_i\in\mathrm{CH}^i(A)_\Q$, $1\le i\le d$, a single dominant
rational map $A\dashrightarrow\operatorname{Gr}(r,r+s)$ has split
graph and satisfies the following equivalence over every field
extension and in every adequate quotient. A Lefschetz projector
for the graph exists exactly when every $z_i$ is a divisor polynomial
in that quotient.
\prooflink{grass31sec}
\end{introtheorem}

For the smallest Grassmannian beyond the projective spaces,
numerical independence holds on every complex abelian variety of
dimension at least four and Picard number at least two. In Picard
number one a different phenomenon occurs.

\begin{introtheorem}[A summand inaccessible to every dominant graph]
\label{introweil31}
Let $A$ be a complex abelian fourfold of Weil type whose rational
endomorphism algebra is the defining imaginary quadratic field.
Assume its Weil classes are algebraic. Then $h(\operatorname{Gr}(2,4))$
is isomorphic to a Lefschetz summand of $h(A)$. There exist dominant
rational maps
\[
                      A\dashrightarrow\operatorname{Gr}(2,4)
\]
with split graph. For every such map, every projector with that graph
inclusion fails the Lefschetz test already modulo numerical equivalence.
\prooflink{grfour31sec}
\end{introtheorem}

For even quadrics the duplication of the middle Tate summand
persists in every dimension. This makes the target suitable for
testing the dependence of the splitting on the Picard number.

\begin{introtheorem}[Even quadrics]\label{introquad32}
Let $Q$ be a smooth complex quadric of dimension $2p\ge2$ and
$A$ a complex abelian variety of dimension at least $2p$. Write
$N^i(A)$ for rational codimension-$i$ cycles modulo numerical
equivalence. A dominant rational map $A\dashrightarrow Q$ with
split transpose graph exists if and only if $\dim N^p(A)\ge2$.
Every plane containing the $p$th power of a given very ample
class is realizable as its numerical middle image. If the rational
endomorphism algebra of $A$ is commutative, such a map with a
Lefschetz projector exists if and only if $\dim N^1(A)\ge2$.
\prooflink{quadrics32}
\end{introtheorem}

\section{Proof strategy and dependencies}\label{s:dep}

Each row gives a route to a main result. The left column names the input, the middle column records the operation, and the shaded boxes link to the corresponding statements. The hypotheses of each row are those of the linked result.
\begin{center}
\begin{tikzpicture}[box/.style={rectangle,draw,rounded corners=2pt,align=center,minimum height=8mm,text width=41mm,font=\small},link/.style={-Stealth,thin}]
\node[box,draw=citeblue,dashed] (a0) at (0,-0.0){Segre classes};
\node[box] (b0) at (5.15,-0.0){Graph variations};
\node[box,thick,text width=28mm,fill=black!6] (c0) at (9.7,-0.0){Theorem~\ref{X}};
\draw[link] (a0) -- (b0);\draw[link] (b0) -- (c0);
\node[box,draw=citeblue,dashed] (a1) at (0,-1.15){Betti pairing};
\node[box] (b1) at (5.15,-1.15){Split inclusions};
\node[box,thick,text width=28mm,fill=black!6] (c1) at (9.7,-1.15){Theorem~\ref{AA}};
\draw[link] (a1) -- (b1);\draw[link] (b1) -- (c1);
\node[box,draw=citeblue,dashed] (a2) at (0,-2.3){Chow differences};
\node[box] (b2) at (5.15,-2.3){Composition law};
\node[box,thick,text width=28mm,fill=black!6] (c2) at (9.7,-2.3){Theorem~\ref{AB}};
\draw[link] (a2) -- (b2);\draw[link] (b2) -- (c2);
\node[box,draw=citeblue,dashed] (a3) at (0,-3.4499999999999997){Residual curves};
\node[box] (b3) at (5.15,-3.4499999999999997){Prescribed classes};
\node[box,thick,text width=28mm,fill=black!6] (c3) at (9.7,-3.4499999999999997){Theorem~\ref{AF}};
\draw[link] (a3) -- (b3);\draw[link] (b3) -- (c3);
\end{tikzpicture}
\end{center}

\par\smallskip
The following routes indicate the additional dependencies.
The arrows indicate inputs to an argument, with the final
step in a shaded box.
\begin{center}
\begin{tikzpicture}[stepbox/.style={draw,rounded corners=2pt,align=center,text width=38mm,minimum height=10mm,font=\small}]
\node[stepbox] (N00) at (0,-0.0){Point factors\\\ref{r18:kahnsep}};
\node[stepbox] (N01) at (5,-0.0){Graph columns\\\ref{r18:kahngraph}};
\node[stepbox,very thick,fill=black!6] (N02) at (10,-0.0){Orbit dimensions\\\ref{multi30}};
\draw[-Stealth] (N00)--(N01); \draw[-Stealth] (N01)--(N02);
\end{tikzpicture}
\end{center}

The Grassmannian tests use the following additional chains. The
first row uses the Schubert pairing and the second uses the image
of a numerical Lefschetz projector as an invariant subspace.
\begin{center}
\begin{tikzpicture}[b/.style={draw,rounded corners=2pt,align=center,
 text width=38mm,minimum height=11mm,font=\small}]
\node[b] (M) at (0,0) {Segre prescription\\\ref{move31}, \ref{segre31}};
\node[b] (N) at (5,0) {Graph and duality\\\ref{graph31}, \ref{r19:projsplit}};
\node[b,very thick,fill=black!6] (O) at (10,0) {Test \ref{univ31}\\Theorem~\ref{intrograss31}};
\node[b] (P) at (0,-1.6) {Split graphs\\\ref{graph31}, \ref{grrank31}};
\node[b] (Q) at (5,-1.6) {Rank obstruction\\\ref{grchar31}, \ref{grall31}};
\node[b,very thick,fill=black!6] (R) at (10,-1.6) {Weil plane \ref{weil31}\\Theorem~\ref{introweil31}};
\draw[-Stealth] (M)--(N); \draw[-Stealth] (N)--(O);
\draw[-Stealth] (P.south)--++(0,-.25)-|(R.south);
\draw[-Stealth] (Q)--(R);
\end{tikzpicture}
\end{center}
For Theorem~\ref{AE} the inverse polynomial in
Lemma~\ref{l:nilimg7} and the polarization in Lemma~\ref{l:starimg7}
give Theorem~\ref{t:gram7}. Theorem~\ref{t:phantom7} isolates the
remaining projector when finite dimensionality is unavailable.

\section{Prescribed projectors and rational maps from abelian varieties}\label{s:projfive}
Question~6.3 of Kahn \cite[pp.~23--24]{KahnCL} asks when the projector
exhibiting the motive of a smooth projective variety as a summand of an
abelian motive belongs to the divisor algebra. It singles out dominant
rational maps. We first separate two meanings for an arbitrary summand.
We then specify a splitting intrinsically from a graph and determine
its obstruction. Even for projective space the choice matters.

\subsection{Two lifting problems}
Work over $\C$ with rational coefficients. Use ordinary Chow correspondences
and their usual composition, with a graph acting by pushforward and its
transpose by pullback. Write $\mathsf L^*(A)$ for the subalgebra generated
by \emph{all} divisor classes, including algebraically trivial divisors.
A subscript $\sim$ denotes the image modulo an adequate equivalence.
Kahn \cite[Theorems~1--4 and Corollary~4.1]{KahnCL} gives the correspondence
calculus, equality in top codimension over our field and a multiplicative
section on numerical Lefschetz correspondences compatible with composition.
The motives here carry their ordinary correspondence symmetry.

Fix $g=\dim A\ge1$. Put $R=\mathrm{CH}^g(A\times A)$,
$B=\mathsf L^g(A\times A)$, both with composition, and
$I=\ker(R\to R_{\rm num})$. Use bars for numerical reduction.
Every element of $I$ is nilpotent by finite dimensionality of abelian
motives and Kimura's nilpotence theorem \cite[Proposition~7.5]{KimuraFive}.

\begin{prop}[Two off-diagonal tests]\label{p:offfive}
Let $p^2=p$ in $R$. Membership in $B$ requires $\bar p\in\bar B$.
When this condition holds, let $e\in B$ be the section of $\bar p$.
Then the following conditions are equivalent.
\begin{enumerate}
\item $p\in B$.
\item Both $ep(1-e)$ and $(1-e)pe$ belong to $B$.
\item $p=ueu^{-1}$ for a unit $u\in 1+(I\cap B)$.
\end{enumerate}
Even without either off-diagonal test, $p$ and $e$ are conjugate in $1+I$.
\end{prop}
\begin{proof}
Write the blocks of $p$ relative to $e,1-e$ as $a,b,c,d$ in row order.
The diagonal equations of $p^2=p$ give, for $x=e-a$,
\[
 x=x^2+bc,\qquad d=d^2+cb .
\]
Both $x$ and $d$ reduce to zero. For nilpotent $z$ with
$z=z^2+w$ put $z_0=0$ and $z_{j+1}=z_j^2+w$.
Since $w=z-z^2$, all $z_j$ are polynomials in $z$ without constant
term. Thus $z-z_{j+1}=(z-z_j)(z+z_j)$ is inductively divisible
by $z^{j+2}$ as a polynomial in $z$. The sequence reaches $z$.
Taking $w=bc$ and $cb$ recovers both diagonal blocks inside $B$ if
$b,c\in B$. The converse follows by multiplication in $B$.

Finally $u=pe+(1-p)(1-e)$ satisfies $pu=ue$ and $\bar u=1$.
The geometric series for the inverse terminates since $1-u\in I$.
If $p\in B$ both $u$ and $u^{-1}$ lie in $B$. Conversely conjugation
by any such unit preserves $B$.
\end{proof}

For existence up to isomorphism use semisimplicity of numerical motives
due to Jannsen \cite[Theorem~1]{JannsenFive} and of numerical Lefschetz
motives \cite{KahnCL}. Write the Lefschetz object $h(A)$ as
$\bigoplus_i S_i^{m_i}$, with pairwise nonisomorphic simples. Denote
the inclusion on correspondences by $J$ and list the distinct ordinary
simple constituents of $Jh(A)$ as $T_j$. Define
\[
 b_{ji}=\dim_{\operatorname{End}(T_j)}\ch(T_j,JS_i),
 \qquad n_j=\dim_{\operatorname{End}(T_j)}
                  \ch(T_j,\operatorname{im}\bar p).
\]
These are right spaces over division algebras by precomposition.
In particular this prescription allows a simple to split under $J$.

\begin{prop}[A bounded multiplicity criterion]\label{p:multfive}
The Chow summand $(A,p)$ is isomorphic to $(A,e')$ for an idempotent
$e'\in B$ if and only if
\[
 n_j=\sum_i b_{ji}z_i\quad\text{for all }j,\qquad
 z_i\in\Z,\quad 0\le z_i\le m_i .
\]
This is a finite test given the simple decompositions and the matrix.
\end{prop}
\begin{proof}
A numerical idempotent in $\bar B$ selects a direct summand of the
Lefschetz object, hence precisely such multiplicities. Conversely
select $z_i$ copies of each $S_i$ and project onto their sum.
The section lifts this idempotent to $e'$. Its ordinary numerical
image is isomorphic to that of $\bar p$ by the displayed equalities.
Lift a numerical isomorphism and its inverse to Chow correspondences,
multiplying on both sides by the appropriate projectors. Call
the lifts $v:(A,p)\to(A,e')$ and $w$ in the reverse direction.
Then $wv-p$ and $vw-e'$ are in $I$ and nilpotent in their
respective corners. Thus $wv$ and $vw$ are invertible there.
The maps $(wv)^{-1}w$ and $w(vw)^{-1}$ are respectively
a left and a right inverse to $v$, and therefore agree.
\end{proof}

The difference between the two tests is intrinsic to local restriction.
For any rigid additive symmetric tensor category write an endomorphism
of $M$ as a state of $M^\vee\otimes M$. If two split idempotents have
isomorphic images, choose maps $v,w$ through these images with
$wv=p$, $vw=e'$, $vp=v=e'v$ and $we'=w=pw$. Applying $w^\vee,v$
to the legs of $p$ gives $vpw=e'$. Applying $v^\vee,w$ to the legs
of $e'$ gives the reverse restriction. Thus every monotone character
on these two-site states gives the same answer. This uses the larger
category in which $v,w$ exist. It does not produce a factorization of
the specified arrows inside the divisor algebra.

\subsection{Normalizing a graph}
Fix a very ample class $L$ on $A$ and a dominant rational map
$f:A\dashrightarrow\mathbb P^d$ with $1\le d\le g$. Write $H$ for the
hyperplane class. With $f^*$ and $f_*$ defined by the graph closure put
\[
 a_i=f^*H^i,\quad b_i=L^{g-d}a_{d-i},\quad
 m_i=\deg(b_i a_i)\qquad(0\le i\le d).
\]
Here $L$ also denotes the operation of intersecting with this divisor.
In particular $a_0=1$. We never use multiplicativity of $f^*$.
The factor $L^{g-d}$ supplies the missing codimension for pushforward.

\begin{lem}[Positivity of the diagonal]\label{l:posfive}
Each $m_i$ is strictly positive.
\end{lem}
\begin{proof}
General linear spaces of codimensions $i,d-i$ in the target meet in
one general point $y$. Their inverse images on the graph, pushed to $A$,
give effective representatives of $a_i,a_{d-i}$. Indeed successive
general members of the pulled-back base point free system cut properly,
and pushforward discards components of smaller image dimension. On a
dense open of $A$ the map is smooth and the graph projection is an
isomorphism. Its image contains an open set, so choose a point $x$
there above $y$. At $x$ both representatives are smooth and meet
transversally along a smooth germ of dimension $g-d$.

Cut the second representative with $g-d$ general hyperplanes of $L$.
On the closure of the component of the fiber through $x$ the cuts
reach the smooth open transversally. In fact the closure has positive
degree and the boundary has smaller dimension, so general cuts meet
the former and avoid the latter. For $g=d$ keep $x$. We now have two
effective cycles of complementary dimensions meeting transversally at
some point. Other components might meet improperly. On the product of
the two components through that point the difference map to $A$ has
surjective differential there, hence is dominant and generically finite.
For every component pair the difference map either misses a general
point or has finite nonempty general fiber, by properness and dimension.
Translating one cycle by a general point therefore gives a proper,
nonempty intersection of positive degree. Translation preserves algebraic
equivalence, hence preserves this degree.
\end{proof}

Write $T=f_* L^{g-d}f^*$, where juxtaposition denotes composition.
By the projective bundle formula the correspondence ring of degree
zero on $\mathbb P^d$ is diagonal, with orthogonal idempotents
$H^{d-i}\times H^i$. The coefficient of $T$ on the $i$th idempotent
is obtained by pairing $T(H^i)$ with $H^{d-i}$. Transposition gives
exactly $m_i$. Thus $T$ is invertible in Chow correspondences. Define
\begin{equation}\label{eq:graphfive}
 p_{f,L}=f^*T^{-1} f_* L^{g-d}
       =\sum_{i=0}^d\frac{b_i\times a_i}{m_i}.
\end{equation}
The second formula follows by composing each external product through
the two graph correspondences. Since $T^{-1} f_* L^{g-d}$ is a left
inverse to $f^*$, this is a projector onto a copy of $h(\mathbb P^d)$.
For $d=g$ write $p_f$. It is symmetric under transposition since
$m_i=m_{g-i}$. For rational maps one must justify any attempted
replacement of all $m_i$ by the generic degree.

The next step uses the classical relation between graph classes and
Segre classes. We include the calculation in the Chow ring of the
source, following the blowup definition in Fulton
\cite[\S\S3.3, 4.2, 16]{FultonFive}. For the projective-degree
form of this relation see Aluffi \cite[Proposition~3.1]{AluffiFive}.
Keeping the classes before taking degrees is essential here.

\begin{thm}[Graph criterion for Question~6.3]\label{t:segfive}
Present $f$ by sections of a line bundle of class $D$ with base
scheme $Z$. Denote the codimension $j$ component of the pushed-forward
Segre class of $Z$ in $A$ by $s_j$. For rational equivalence and in
each adequate quotient the following conditions are equivalent.
\begin{enumerate}
\item $p_{f,L}\in\mathsf L^g_\sim(A\times A)$.
\item $a_i\in\mathsf L^i_\sim(A)$ for $0\le i\le d$.
\item $s_j\in\mathsf L^j_\sim(A)$ for $1\le j\le d$.
\end{enumerate}
In particular the answer is independent of the auxiliary $L$.
\end{thm}
\begin{proof}
The action of \eqref{eq:graphfive} on $L^i$ is
\[
 (p_{f,L})_* L^i=\frac{\deg(L^{g-d+i}a_{d-i})}{m_i}\,a_i.
\]
Only the indicated term has the correct codimension on the first
factor. Its numerator is positive by very ampleness and the nonzero
effective representative in Lemma~\ref{l:posfive}. Lefschetz
correspondences carry products of divisors into the divisor algebra by
Kahn's pushforward theorem. This proves necessity. Conversely all
$b_i$ then belong to that algebra as well, so the formula for the
projector proves sufficiency.

The graph closure is $\pi:\operatorname{Bl}_Z A\to A$, since the
sections generating the base ideal after trivialization present its
Rees algebra as a quotient of a polynomial algebra. The relative
Proj is integral and agrees with the graph off $Z$. For the exceptional
Cartier divisor $E$ the hyperplane pullback is $\pi^*D-E$. By definition
$s_j=(-1)^{j-1}\pi_*(E^j\cap[\operatorname{Bl}_Z A])$. Expanding and
applying the projection formula gives
\[
 a_i=D^i-\sum_{j=1}^i \binom{i}{j}D^{i-j}s_j .
\]
For an empty center the sum vanishes. The coefficient of $s_i$ is
$-1$, so induction proves the last equivalence before and after passage
to the quotient.
\end{proof}

In particular every morphism in this family gives a Lefschetz
projector. For a codimension $c$ base scheme the first possible
obstruction is in codimension $c$. We next show that this possibility
actually detects the entire quotient in that degree.

\subsection{Realizing a prescribed class}
Put $V^c_\sim(A)=\mathrm{CH}^c_\sim(A)/\mathsf L^c_\sim(A)$ and fix
$2\le c\le g-1$. The next two constructions preserve \emph{rational}
equivalence. This matters for the strength of the resulting statement.

\begin{lem}[Effective representatives up to a divisor power]\label{l:efffive}
For every rational cycle class $\alpha$ of codimension $c$ there
are integers $n>0$, $b\ge0$ and a reduced pure codimension $c$
subscheme $Y$ with
\[
 [Y]=n\alpha+b L^c
 \quad\text{in }\mathrm{CH}^c(A).
\]
We allow the empty scheme for the zero class.
\end{lem}
\begin{proof}
Clear denominators and write the multiple as a signed sum of integral
subvarieties with repetitions. For a negative term $-[Z]$ choose
$r$ large enough that $\mathcal I_Z(rL)$ is generated by global
sections. Take $c$ general such sections. Off $Z$ successive cuts
have the expected dimension or are empty, by avoidance of the finitely
many components at each step. Along $Z$ the common locus has no
component of dimension greater than $g-c$. At its generic point
the sections span the conormal space, since generation makes this
an open nonempty condition. In the regular local ring at that point
they generate the maximal ideal by Nakayama's lemma. Thus the
intersection has multiplicity one along $Z$. The proper intersection
cycle is $[Z]+R_Z$ with $R_Z$ effective, whence
$-[Z]=R_Z-r^cL^c$.

Repeated components of the resulting effective cycle can be separated
by torsion translation. Indeed translation by a torsion point $a$
fixes every divisor class with rational coefficients by the theorem
of the square. Kahn's equality $\mathrm{CH}^g(A)=\mathsf L^g(A)$
then gives $[a]=[0]$. Pushing the external product with this equality
through addition shows that translation fixes every Chow class.
For a proper integral subvariety the stabilizer is a proper closed
subgroup. Avoiding finitely many already used translates thus excludes
only a finite union of proper closed cosets. Torsion points are dense
by the complex torus description. Choose translates successively
and take their reduced union. Its fundamental cycle has precisely
the required multiplicities in the Chow group.
\end{proof}

The next projection records the contribution of the center of the blowup to the graph.

\begin{lem}[Projection of a blowup]\label{l:blowfive}
For every such nonempty $Y$ and every sufficiently large integer $t$
there exists a dominant rational $f:A\dashrightarrow\mathbb P^g$ with
\[
 a_i=(tL)^i\quad (i<c),\qquad a_c=(tL)^c-[Y].
\]
\end{lem}
\begin{proof}
Let $\pi:B_Y\to A$ be the blowup and $E$ its exceptional divisor.
Global generation of $\mathcal I_Y(rL)$ for large $r$ embeds $B_Y$
into $A\times\mathbb P^N$ over $A$ with hyperplane pullback
$r\pi^*L-E$. Tensoring with the pullback of $(t-r)L$ for $t>r$
makes $t\pi^*L-E$ very ample by the Segre embedding. On the integral
projective $g$-fold $B_Y$ take $g+1$ general sections of this bundle.
Successive proper cuts have empty total intersection. The resulting
morphism $F$ to $\mathbb P^g$ contracts no curve by ampleness,
hence is finite and surjective by dimension and properness.
Off $Y$ it defines $f$. The map $(\pi,F)$ is proper of degree one
onto the graph, since it is an isomorphism over $A\setminus Y$.
Thus $a_i=\pi_*((t\pi^*L-E)^i\cap[B_Y])$.

For $1\le j<c$, $E^j$ pushes to zero by dimension. For $j=c$,
remove the intersections and singular loci of the components of $Y$.
Over the remaining smooth center the exceptional divisor is a
projective bundle with normal bundle $\mathcal O(-1)$, so that
$\pi_* E^c=(-1)^{c-1}[Y]$ there. The removed set has dimension
less than $g-c$, hence contributes nothing by localization. Expansion
gives the assertion, including the sign.
\end{proof}

The proof exploits the fact that exceptional divisors begin to
contribute in a predictable degree. There is no need to control the
later components if only a truncated list is wanted. Composing the
constructed map with a general linear projection to $\mathbb P^c$
preserves $a_0,\ldots,a_c$. Indeed the inverse image on $B_Y$ of
the projection center has codimension $c+1$ by finiteness of $F$.
On its complement the graph calculation is the ordinary pullback.
The two resulting dimension $g-i$ cycles on $B_Y$ agree by localization
for $i\le c$, and push forward to the asserted equality on $A$.

\begin{thm}[Joint range of graph projectors]\label{t:rangefive}
For each adequate equivalence the following linear map is onto:
\[
 \operatorname{span}_{\Q}\{p_f:A\dashrightarrow\mathbb P^g\}
 \longrightarrow \bigoplus_{i=0}^g V^i_\sim(A),\qquad
 P\longmapsto \big((P_* L^i)\bmod\mathsf L^i_\sim(A)\big)_i .
\]
Here the span runs over dominant $f$. Every nonzero direction in
$V^c_\sim(A)$ occurs in the $c$th coordinate for a single graph
with all earlier coordinates zero. In particular all these projectors
are Lefschetz if and only if $\mathrm{CH}^*_\sim(A)=\mathsf L^*_\sim(A)$.
\end{thm}
\begin{proof}
The only possible nonzero targets have $2\le i<g$ by the divisor
definition and Kahn's theorem in top degree. Lift a nonzero class in
degree $c$ to $\alpha$ in Chow. Lemmas~\ref{l:efffive} and
\ref{l:blowfive} give $a_c\equiv-n\alpha$ modulo divisor products
and pure powers in smaller degrees. The action computed in
Theorem~\ref{t:segfive} multiplies this class by a positive rational
number. Starting with the largest nonzero degree, one can therefore
realize individual coordinates in the span by subtracting previously
realized higher coordinates. Descending induction proves surjectivity.
For Lefschetz projectors the map vanishes. The converse follows
from the graph formula.
\end{proof}

\subsection{Keeping the Betti projector fixed}
Let $\operatorname{cl}$ denote the rational Betti cycle class and put
\[
 q_{L,d}=\frac{\sum_{i=0}^d L^{g-i}\times L^i}{\deg L^g},
 \qquad q_L=q_{L,g}.
\]
This is the normalized graph projector of a general linear system of
$d+1$ sections of $L$ with the weighting in \eqref{eq:graphfive}.
Indeed for $d=g$ use a finite projection as above and for $d<g$
use its linear truncation. If every $\operatorname{cl}(a_i)$ is a
nonzero multiple of $\operatorname{cl}(L^i)$, the two scalar factors
in the $i$th external product cancel against the denominator. Hence
$\operatorname{cl}(p_{f,L})=\operatorname{cl}(q_{L,d})$ as classes on
the product.

\begin{thm}[One Betti projector]\label{t:fixedbetti}
For $2\le c<g$, among maps to $\mathbb P^c$ with
$\operatorname{cl}(p_{f,L})=\operatorname{cl}(q_{L,c})$, the nonzero
directions of $(p_{f,L})_* L^c$ in $V^c_\sim(A)$ are precisely the
directions coming from homologically trivial Chow classes.
If $c=g-1$, all directions in $V^{g-1}_\sim(A)$ occur, even for maps
to $\mathbb P^g$ with $\operatorname{cl}(p_f)=\operatorname{cl}(q_L)$.
In particular this applies to the full obstruction in dimension three.
\end{thm}
\begin{proof}
Necessity follows by subtracting $(q_{L,c})_*L^c=L^c$ in Chow.
For sufficiency let $\alpha$ be a homologically trivial representative
of a nonzero direction. Form $Y$ as in Lemma~\ref{l:efffive} and use
Lemma~\ref{l:blowfive} with $t^c>b$. Truncate to $d=c$. The first
$c$ classes are powers of $tL$ starting in degree zero, and the
last has Betti class $(t^c-b)\operatorname{cl}(L^c)$. The preceding
cancellation gives the fixed projector. In fact the last output
in the quotient is $-n\alpha/(t^c-b)$ since $b_c=L^{g-c}$.

When $c=g-1$, hard Lefschetz identifies rational degree two with
degree $2g-2$ via $L^{g-2}$, respecting Hodge structures after a twist.
The inverse image of the class of any curve is of type $(1,1)$,
hence the class of a rational divisor by the Lefschetz theorem on
$(1,1)$ classes \cite{HodgeFive}. Subtracting the corresponding divisor
product gives the desired homologically trivial representative.
For the untruncated graph the only further class is $a_g$, of strictly
positive degree and automatically proportional in cohomology to $L^g$.
The same cancellation works, and $b_{g-1}=tL$ gives the identical
output scalar.
\end{proof}

Taking an Abel curve as center makes this dependence visible in a familiar Chow group.

\begin{ex}[The Abel curve as the center]\label{e:cerfive}
Take a very general complex curve $C$ of genus $g\ge3$, an Abel
embedding into $A=J(C)$ and a very ample multiple $L$ of its principal
polarization $\theta$. Use $Y=C$ directly in Lemma~\ref{l:blowfive}.
Then $p_f$ has the Betti class of $q_L$ and is outside the divisor
algebra even modulo algebraic equivalence.
\end{ex}
\begin{proof}
The Poincar\'e formula gives
$\operatorname{cl}(C)=\theta^{g-1}/(g-1)!$ in cohomology. Indeed the
Abel map identifies first cohomology with that of $C$. In a symplectic
basis $u_j,v_j$ the polarization is $\sum u_j\wedge v_j$.
Pairing the divided power with each basis wedge in degree two
gives precisely its integral on $C$, since only a missing pair
$u_j,v_j$ can complete the top product. These wedges span by the
exterior algebra of a torus. This proves the formula by duality.
Hence all the graph classes $a_i$ are proportional in cohomology to
the respective powers of $L$, including $a_g$ by degree.

Inversion fixes the divisor algebra modulo algebraic equivalence
since it acts trivially on the N\'eron--Severi group. Ceresa's
theorem \cite{CeresaFive} says that $[C]-[-1]_*[C]$ is nonzero
modulo algebraic equivalence with rational coefficients here.
Thus $a_{g-1}=(tL)^{g-1}-[C]$ cannot be a divisor polynomial in
that quotient. Apply Theorem~\ref{t:segfive}.
\end{proof}

The finite projection giving $q_L$ already exhibits a Lefschetz
copy of $h(\mathbb P^g)$ on this very same $A$. In particular the
example concerns a prescribed splitting in Kahn's question.
The numerical variant about simple objects has its own negative
answer due to O'Sullivan, recorded in \cite[Question~6.3]{KahnCL}.

\subsection{Products of differences before algebraic equivalence}
There is a uniform nilpotence statement even in the Chow ring of
correspondences, independent of the dimension. Its proof uses the
normalization of each pair of dual factors. In particular it avoids
the potentially much larger nilpotence bounds for arbitrary elements
of a numerical ideal.

Fix $1\le d\le g$ and retain the chosen $L$. Let $W_{L,d}^{\rm rat}$
be the rational span, in Chow correspondences, of
$p_{f,L}-q_{L,d}$ with $\operatorname{cl}(p_{f,L})=
\operatorname{cl}(q_{L,d})$. Write $D_L=\deg L^g$ and let
$K_B^d(A)$ denote the \emph{kernel} of the
rational Betti cycle class map on $\mathrm{CH}^d(A)$.

\begin{prop}[Triple products and the last coordinate]\label{p:cubefive}
Every composition of three elements of $W_{L,d}^{\rm rat}$ is zero.
Evaluation $P\mapsto P_* L^d$ maps $W_{L,d}^{\rm rat}$ onto
$K_B^d(A)$. For every nonzero element of this
kernel, a nonzero rational multiple is obtained by evaluation of
a single difference.
\end{prop}
\begin{proof}
Since $q_{L,d}$ fixes $L^i$ for $0\le i\le d$, the action formula
of Theorem~\ref{t:segfive} implies that
$\operatorname{cl}(a_i)=\lambda_i\operatorname{cl}(L^i)$ with
$\lambda_i\ne0$. Set $x_i=a_i/\lambda_i$ and $e_i=L^i$.
In \eqref{eq:graphfive} the scalars cancel. In this notation
$p_{f,L}=P(x,x)$ and $q_{L,d}=P(e,e)$, where for two normalized
lists $x,y$ we put
\[
 P(x,y)=D_L^{-1}\sum_{i=0}^d
          (L^{g-d} y_{d-i})\times x_i .
\]
Extend this expression bilinearly to arbitrary lists. For normalized
$x,y,u,v$ we have $P(x,y)P(u,v)=P(x,v)$, with the right factor
acting first. Indeed unequal indices vanish by codimension. Equal
indices give the middle degree $\deg(L^{g-d} y_{d-i}u_i)=D_L$,
computed in cohomology. In particular
\[
 (P(x,x)-P(e,e))(P(u,u)-P(e,e))=P(x-e,u-e).
\]
A further product with any difference on either side is zero,
since all the middle pairings with a homologically trivial entry
vanish. Multilinearity proves the first claim.

Directly $P(x,x)_*L^d=x_d$, since $x_0=1$. Evaluation of a
difference is therefore homologically trivial. For $2\le d<g$
repeat the effective construction of Theorem~\ref{t:fixedbetti}
on an arbitrary nonzero homologically trivial $\alpha$, including
one that is a divisor polynomial. In Chow itself the last normalized
class is
\[
 x_d=\frac{(tL)^d-[Y]}{t^d-b}
      =L^d-\frac{n}{t^d-b}\alpha .
\]
For $d=g\ge2$ the same construction works with a reduced set
of points. In Lemma~\ref{l:efffive} a negative point is replaced
by its residual zero-cycle in a complete intersection of $g$
divisors, with multiplicity one at that point by exactly the
conormal argument there. Torsion translates again separate the
repetitions. The exceptional fibers are $\mathbb P^{g-1}$, and the
proof of Lemma~\ref{l:blowfive} gives precisely the required top
term. No truncation is needed.

For $d=1$, clear denominators so $n\alpha$ is represented by a
divisor of zero Betti class. For large $t$ the class $tL+n\alpha$
is very ample. Take a general pencil in this system, with no fixed
divisor, so $a_1=tL+n\alpha$. The normalized class is then
$x_1=L+(n/t)\alpha$. The pencil has the desired Betti projector
and this treats $g=1$ as well. Closure under rational linear
combinations proves surjectivity.
\end{proof}

This computes one quotient of the variation before dividing by any
divisor products. We next show that the nonzero product allowed by the formula
really occurs, even among base point free maps.

\begin{ex}[Optimality of the exponent in Chow]\label{e:sharpfive}
On $A=E\times E$ for a complex elliptic curve $E$, two differences
in $W_{L,2}^{\rm rat}$ can have nonzero composition. Both can come from
finite morphisms. In particular their individual projectors belong
to the divisor algebra.
\end{ex}
\begin{proof}
We use Mumford's zero-cycle obstruction \cite{MumfordFive} in the
diagonal form of Bloch and Srinivas \cite{BSFive,VoisinFive}.
There exist points $a,b\in E(\C)$ for which
\[
 ([a]-[0])\times([b]-[0])\ne0\quad\text{in }\mathrm{CH}_0(E\times E)_\Q .
\]
Indeed otherwise every point $(a,b)$ would be a rational combination
of points on the two axes. To spell out the rational-coefficient
argument, define the surface $S=E\times E$ and axes $Z$ over a
countable algebraically closed subfield $k$ of $\C$. Embed $k(S)$
in $\C$ and use the asserted equality at the geometric point arising
from the generic point. The rational equivalence uses finitely many
data, hence holds over a finitely generated extension of $k(S)$.
Spread over an integral smooth model after shrinking and specialize
at a closed point. The resulting finite extension of $k(S)$ can be
removed by pushforward and division by its degree. Thus the generic
point of $S$ as a zero-cycle on $S_{k(S)}$ is supported on $Z$ with
rational coefficients. Taking closures of the cycles on the axes
and using localization on the first factor decomposes the diagonal
over $\C$ into cycles supported on $S\times Z$ and $D\times S$
for a proper closed $D\subset S$. More explicitly, after subtracting
the closures the class vanishes over the generic point, hence over
some open set, since Chow groups there form the defining direct limit.
The complement gives $D$.

Neither support can act nontrivially on $H^{2,0}(S)$. On a resolution
of each surface in the decomposition, either the first or the second
projection factors generically through a curve or point. The pullback
of a holomorphic two-form by that projection vanishes. Pairing the
action with the conjugate two-form therefore gives zero in both cases.
The diagonal has nonzero pairing since a product of the two elliptic
differentials is a nonzero holomorphic two-form. This proves the claim.

Let $p:A\to E$ be first projection and $\iota:E\to A$ the inclusion
on the first axis. Take $\delta_a=p^*([a]-[0])$ and define $\delta_b$
similarly. For either divisor choose a general finite projection to
$\mathbb P^2$ from the very ample system of $tL+\delta$ with common
$t$ sufficiently large. The normalized classes are
$x_i=(L+\delta/t)^i$ in Chow. They have the prescribed Betti classes.
In the product formula above the terms of indices zero and two vanish
because $x_0=e_0$. With the two projections in the appropriate order
the composition is
\[
 \frac{\delta_a\times\delta_b}{t^2 D_L}.
\]
Pulling back by $\iota\times\iota$ gives the nonzero class just
constructed up to the displayed scalar. This proves optimality.
\end{proof}

\subsection{The Griffiths group inside a fiber of the Betti realization}
Theorem~\ref{t:fixedbetti} prescribes a line in a quotient of a Chow group. On a threefold one can recover the entire variation of these
projectors modulo algebraic equivalence from that line and a scalar.
This gives a correspondence interpretation of the infinite rank
phenomena studied by Schoen and Nori.

Let $A$ be a complex abelian threefold and put $d_L=\deg(L^3)$ for a
very ample divisor class $L$. We write $\operatorname{cl}$ for the rational
Betti cycle class map and set
\[
 \mathcal G=\mathrm{Griff}^2(A)_{\Q}
   =\ker\bigl(\mathrm{CH}^2_{\rm alg}(A)
       \xrightarrow{\operatorname{cl}}H^4(A,\Q(2))\bigr).
\]
Here and below the subscript $\rm alg$ denotes the quotient by
algebraic equivalence. Define $W_L$ in
$\mathrm{CH}^3_{\rm alg}(A\times A)$ as the rational span of the
differences $p_f-q_L$ for dominant rational maps
$f:A\dashrightarrow\mathbb P^3$ with
$\operatorname{cl}(p_f)=\operatorname{cl}(q_L)$.

\begin{cor}[A square-zero space of graph differences]\label{c:schoenfive}
There are isomorphisms
\[
 \mathrm{CH}^2_{\rm alg}(A)/\mathsf L^2_{\rm alg}(A)
 \ \xleftarrow{\ \sim\ }\ \mathcal G
 \ \xrightarrow[\ \sim\ ]{\,T_L\,}\ W_L,
 \qquad T_L(z)=\frac{L\times z+z\times L}{d_L}.
\]
The left arrow is projection. Every line in $W_L$ contains a nonzero
graph difference as above. Under composition,
\[
 W_L\circ W_L=0,\qquad
 W_L\cap\mathsf L^3_{\rm alg}(A\times A)=0.
\]
If $\mathrm{CH}^2(A,\Z)/\ell$ is infinite for some prime $\ell$,
then $\dim_{\Q}W_L=\aleph_0$. This holds for the cube of the Fermat
elliptic curve and for a very general principally polarized complex
abelian threefold, with any choice of $L$.
\end{cor}
\begin{proof}
Cup product with $\operatorname{cl}(L)$ identifies $H^2(A,\Q(1))$ with
$H^4(A,\Q(2))$ by hard Lefschetz. The inverse image of the class of
a codimension-two cycle is therefore a rational Hodge class of
divisor type. The Lefschetz $(1,1)$ theorem represents it by a
rational divisor $D$ \cite{HodgeFive}. Subtracting $L D$ from our cycle gives an
element of $\mathcal G$. Conversely, every class in
$\mathcal G\cap\mathsf L^2_{\rm alg}(A)$ is numerically trivial,
since its pairing with every complementary cycle factors through
cohomology. On the divisor algebra numerical and algebraic
equivalence agree by \cite[Theorem~3(a)]{KahnCL}. This proves both
surjectivity and injectivity of the left arrow.

For the second arrow, intersection with the pullback of $L^2$
and pushforward to the second factor give
\[
       T_L(z)_*(L^2)=z.
\]
Indeed the first term pairs $L^2$ with $L$ to give $d_L$, and the
second pairs it with a class in codimension two, beyond the top
degree. Thus $T_L$ is injective. For $z,w\in \mathcal G$ the only middle
products of complementary codimensions in $T_L(w)\circ T_L(z)$
are $Lz$ and $Lw$. Both have degree zero. The other two terms
vanish since the middle factor has the wrong dimension. Moreover,
if $T_L(z)$ lies in the divisor algebra, its action on $L^2$
belongs to $\mathsf L^2_{\rm alg}(A)$ by the pushforward theorem
of Kahn \cite[Theorem~1]{KahnCL}, applied to $A\times A\to A$.
The first isomorphism then forces $z=0$.

To determine the image, let $a_i=f^*(H^i)$ for the hyperplane class
$H$ and use \eqref{eq:graphfive} with $g=d=3$. On Betti classes the image
of $p_f$ in degree $2i$ is contained in the span of
$\operatorname{cl}(a_i)$. Since $q_L$ fixes the nonzero class
$\operatorname{cl}(L^i)$, there are nonzero $\lambda_i\in\Q$ with
$\operatorname{cl}(a_i)=\lambda_i\operatorname{cl}(L^i)$. Set $x_i=a_i/\lambda_i$.
The denominators in the graph formula become
$\deg(x_i x_{3-i})=d_L$ after this rescaling. Modulo algebraic
equivalence,
\[
 x_0=1,\qquad x_1=L,\qquad x_2=L^2+z,\qquad x_3=L^3
 \qquad (z\in \mathcal G).
\]
The assertions for divisors and zero-cycles use
\cite[Theorems~2 and~3(a)]{KahnCL}, since over $\C$ every zero-cycle
belongs to the divisor algebra. Expanding the four exterior products
now gives $p_f-q_L=T_L(z)$. Conversely, given $0\ne z\in \mathcal G$, its
image in $V^2_{\rm alg}(A)$ is nonzero. By
Theorem~\ref{t:fixedbetti} applied with $c=2$, $g=3$ and algebraic
equivalence there is a graph projector in this Betti fiber whose evaluation on
$L^2$ projects onto a nonzero multiple of that image. Since
$(q_L)_*L^2=L^2$ projects to zero, the first isomorphism and the
evaluation identity show that the resulting
difference is a nonzero multiple of $T_L(z)$. This proves the
claim about lines and the equality $W_L=T_L(\mathcal G)$, also when $\mathcal G=0$.

We give the rank argument with integral coefficients because
reduction modulo a prime can detect torsion that disappears over
$\Q$. For the Fermat cubic $E$ given by $x^3+y^3+z^3=0$, Schoen
\cite[Theorem~(0.2) and Remark~(14.1)]{SchoenFive} gives the
required infinitude on $E^3$ for $\ell\equiv1\bmod 3$.
Scavia \cite[Theorems~1.1--1.2]{ScaviaFive} recalls this result
and extends the range to every prime $\ell>5$. Kahn already
notes the infinite rational Chow cokernel on this cube
\cite[p.~3]{KahnCL}. In the very general principally polarized case
Nori \cite{NoriFive} proved infinite rational Griffiths rank.
Rosenschon and Srinivas \cite[Theorem~1.2]{RSFive} established
infinitude modulo almost all primes, and Totaro
\cite[Theorem~3.1]{TotaroFive} proved it for every prime.
Thus one may use $\ell=7$ in both examples.

Write $M=\mathrm{CH}^2(A,\Z)$, let $D_0$ be its subgroup of
algebraically trivial classes and put $G=M/D_0$. The group $D_0$
is divisible \cite[Example~19.1.2]{FultonFive}. Indeed, over
$\C$ a difference defining algebraic equivalence can be taken over
a smooth projective connected curve \cite[Proposition~3.14]{ACMVFive}.
The correspondence sends the difference of two points to the
prescribed difference of fibers. Degree-zero divisor classes on this
curve form the complex points of its Jacobian, on which multiplication
by every positive integer is surjective. Their images remain
algebraically trivial. It follows that
\[
 M/\ell M\simeq G/\ell G,\qquad M[\ell]\twoheadrightarrow G[\ell].
\]
For the second map, if $\ell m\in D_0$, write $\ell m=\ell b$
with $b\in D_0$ and use $m-b$ as the lift.

The torsion cycle map of Bloch \cite{BlochFive} is injective in
codimension two by Merkurjev and Suslin \cite[(18.4)]{MSFive}.
Here $A$ is smooth projective over an algebraically closed field
of characteristic zero, so the map embeds $M[\ell]$ into
$H^3_{\rm \acute et}(A,\Q_\ell/\Z_\ell(2))[\ell]$. By comparison
with singular cohomology this target has $\ell^{20}$ elements.
Indeed $A(\C)$ is a real six-torus with free integral homology
and third Betti number $\binom63=20$. In particular $G[\ell]$
is finite.

Put $U=G_{\rm tors}$. Any finite list of elements of $U/\ell U$
lifts into a finite subgroup $F$ of $U$, generated by the chosen
lifts. For such a group
\[
      |F/\ell F|=|F[\ell]|\le |G[\ell]|.
\]
This bounds the number of distinct elements in every finite list,
so $U/\ell U$ is finite. Right exactness of reduction modulo $\ell$
shows that $(G/U)/\ell(G/U)$ is infinite. Lift arbitrarily long
finite independent lists from this vector space to $G/U$. A nonzero
rational dependence would give a nonzero integral relation after
clearing denominators, since $G/U$ is torsion-free. Dividing by the
largest power of $\ell$ common to its coefficients and reducing
modulo $\ell$ contradicts independence. Thus $G\otimes\Q$ has
infinite dimension. Its Betti image is finite-dimensional, so the
same infinite-dimensional conclusion holds for the kernel $\mathcal G$.

Finally there are at most countably many classes of integral curves
modulo algebraic equivalence. Fix an embedding of $A$. Each curve
is cut out scheme-theoretically by some finite list of homogeneous
equations. There are countably many lists of degrees. For each list
the coefficients form an affine parameter space with a closed
incidence scheme in its product with $A$. Stratify the parameter
space into finitely many smooth integral locally closed pieces on
which the incidence scheme is flat. To do this, take disjoint dense
smooth opens of the reduced irreducible components, shrinking by
generic flatness \cite{FlatFive}, and repeat on the closed complement
of smaller dimension. On any one piece the fundamental classes of
integral curve fibers are algebraically equivalent
\cite[\S10.3]{FultonFive}. Indeed flatness preserves a regular
sequence of local parameters at each base point, so the refined
fiber class is the class of its scheme-theoretic fiber.
These countably many possible classes generate $G$, proving the
upper bound and hence the stated dimension.
\end{proof}

The infinite ranks in this argument come from the theory of cycles.
The graph construction locates all their rational directions among
splittings with a single Betti projector. Even the composition of
two differences vanishes modulo algebraic equivalence. Thus the
multiplicity of lifts persists after passing from rational to
algebraic equivalence, while the numerical realization identifies
all of them.

\subsection{A nilpotence bound for arbitrary summands}
The threefold calculation concerns the image of a particular geometric
construction. The exponent three itself has a more general explanation.
The middle factor in a product of three differences induces a
homologically trivial map between two copies of the summand. If this
map must vanish, the outer two differences have already done their job.
We state the argument for an arbitrary quotient by an ideal, so that
it applies to more than one realization.

\begin{prop}[An estimate from the endomorphisms of the summand]\label{p:cornersfive}
Let $R$ be the endomorphism algebra of an object in an additive
$\Q$-linear category and $I$ a two-sided ideal of $R$. Fix an
idempotent $e$ such that $(e I e)^r=0$ for some $r\ge1$. Take a family
of split idempotents $p$ with $p-e\in I$ whose images are all
isomorphic to the image of $e$, assumed split. Then every product
of $2r+1$ elements of the span of the differences $p-e$ vanishes.
If every element of $I$ is nilpotent, the splitting and isomorphism
requirements on $p$ follow from the splitting of $e$.
\end{prop}
\begin{proof}
For each $p$ choose $a_p,b_p$ with $a_pb_p=p$, $b_pa_p=e$,
$a_p=p a_p e$ and $b_p=e b_p p$ using the two splittings and an
isomorphism of the images. Include $p=e$ with $a_e=b_e=e$.
By multilinearity it suffices to take a product of $2r+1$ actual
differences. Expand only the factors in odd positions. Up to a
sign each term is
\[
 p_0\delta_1p_1\cdots\delta_r p_r
 = a_{p_0}\left(\prod_{j=1}^r b_{p_{j-1}}\delta_j a_{p_j}\right)b_{p_r},
 \qquad \delta_j\in I .
\]
The order of the product is increasing from left to right. Each inner
factor belongs to $e I e$ because $I$ is an ideal. Hence the product
vanishes. For the last assertion take $u=pe+(1-p)(1-e)$ as in
Proposition~\ref{p:offfive}. The element $1-u$ belongs to $I$, so
$u$ is invertible. The relation $pu=ue$ transports the given
splitting to $p$.
\end{proof}

For a Chow summand of $h(A)$ apply this result to the kernel of
Betti realization, which consists of numerically trivial elements
and hence of nilpotent elements by Kimura. If Betti realization is
injective on the endomorphisms of the summand, one has $r=1$.
In particular every direct sum of Tate motives satisfies this
condition. Maps between distinct twists vanish and the endomorphisms
of repeated copies of one twist are ordinary rational matrices.
Thus the triple-product bound holds for \emph{all} lifts of the same
Betti projector onto such a summand. This includes the case of
$h(X)$ for any smooth projective $X$ whose rational Chow motive is
a sum of Tate motives and for which the indicated splitting is given.
It does not require a rational map to $X$. Theorem~\ref{t:segfive}
provides the extra information about membership in the divisor algebra
in the projective space case, which the nilpotence bound alone cannot
detect.

\begin{proof}[Proof of Theorem~\ref{X}]
The graph criterion is Theorem~\ref{t:segfive}.
Proposition~\ref{p:cubefive} and Example~\ref{e:sharpfive} give
the optimal exponent. Theorem~\ref{t:fixedbetti} supplies the lines
used in Corollary~\ref{c:schoenfive}, which proves the final assertion.
\end{proof}

\section{Rank and normalization for targets of Tate type}\label{s:viii}

We next turn from Kahn's question on transfer to the projector
in Question~6.3 \cite{KahnCL}. A rational map to projective space has only one column in each
codimension. Positivity of a number then suffices to construct the
retraction in \eqref{eq:graphfive}. For a target with repeated Tate
summands there are two ranks to compute. One measures what the graph
retains. The other measures what can be read back by the transposed graph
and a chosen polarization. We give exact tests and separate the ranks
on a product of three elliptic curves. Throughout this section we work
in the Chow category over $\C$ with rational coefficients, as in
Section~\ref{s:projfive}.

\subsection{Arbitrary rows and the maximal split part}

Let $A$ be abelian of dimension $g$ and let $X$ be smooth projective
and connected of dimension $d\le g$. Assume we have an isomorphism
\[
 h(X)\simeq\bigoplus_{i=0}^d T_i^{b_i},\qquad T_i=\Q(-i).
\]
This is a Chow hypothesis. A list of Betti numbers alone would leave
the identity correspondence on $X$ undetermined. Our convention gives
$\ch(T_i,h(A))=\mathrm{CH}^i(A)$ and
$\ch(h(A),T_i)=\mathrm{CH}^{g-i}(A)$.
For $X$ the analogous groups give columns $e_{ia}$ and rows
$e_{ia}^{\vee}$ of mutually inverse isomorphisms. Thus
\[
 \deg_X(e_{ia}^{\vee} e_{ib})=\delta_{ab},\qquad
 \Delta_X=\sum_{i,a}e_{ia}^{\vee}\times e_{ia}.
\]
Indeed $\ch(T_i,T_k)$ is zero for $i\ne k$ and equals $\Q$ for $i=k$,
by the Chow groups of a point. Composition through one Tate factor
is the indicated exterior product by the correspondence formula
\cite[Chapter~16]{FultonFive}. In particular $b_{d-i}=b_i$, the
$e_{ia}$ form a basis in codimension $i$, and any change of this basis
acts contragrediently on the corresponding rows.

Fix a correspondence $j:h(X)\to h(A)$, and put $u_{ia}=j e_{ia}$.
Write $U_i$ for the span of the Betti classes of these columns and
$\rho_i=\dim_\Q U_i$. All numerical ranks below can be computed in
Betti cohomology by Lieberman's theorem \cite{LiebermanFive}.

\begin{thm}[Split rank and all retractions]\label{t:viiirank}
The largest multiplicities of a direct summand of $h(X)$ on which $j$
is split injective are $(\rho_i)_i$, attained simultaneously.
In particular $j$ has a left inverse precisely when $\rho_i=b_i$
for every $i$. This is equivalent to finding cycles
$w_{ia}\in\mathrm{CH}^{g-i}(A)$ with all matrices
\[
 G_i=\big(\deg_A(w_{ia}u_{ib})\big)_{a,b=1}^{b_i}
\]
invertible. For any such choice put
\[
 v_{ia}=\sum_c(G_i^{-1})_{ac}w_{ic},\qquad
 r=\sum_{i,a}e_{ia}v_{ia},\qquad
 p=jr=\sum_{i,a}v_{ia}\times u_{ia}.
\]
Here $e_{ia}v_{ia}$ denotes composition through $T_i$.
All retractions are obtained by adding to each $v_{ia}$ any row
annihilating the columns of its degree. Distinct retractions yield
distinct projectors.
\end{thm}
\begin{proof}
A summand of the source corresponds to a collection of images of
idempotent matrices over $\Q$, one in each degree. After choosing
bases of images and kernels it is a sum of Tate objects. A left inverse
on it gives a left inverse in cohomology, so each multiplicity is at
most $\rho_i$. Choose $\rho_i$ independent columns in each degree and
restrict to their coordinate summands. On their rational span, linear
forms arising by intersection with complementary cycles separate
points. Otherwise some nonzero linear combination in cohomology would
be numerically zero. A subspace of the dual of a finite-dimensional
space with zero annihilator is the whole dual. Choose complementary
cycles realizing a basis of that dual and normalize by the inverse
matrix as in the statement. The composites of the resulting rows
with the selected columns are the Kronecker symbols in the same degree
and zero between different degrees. These equalities hold in Chow
since the composites are morphisms between Tate objects. This proves
attainment and the full-rank assertion, including the empty blocks.
Conversely an invertible test matrix rules out any numerical relation
by multiplication with the coefficient vector. For full rank the
identity $rj=1$ says exactly that each row is dual to its column on
the given span. Subtracting two such systems gives all the stated
ambiguities. Finally $jr=jr'$ implies $r=r'$ by left cancellation
using any left inverse of $j$.
\end{proof}

\subsection{The pairing selected by the graph}

Let $f:A\dashrightarrow X$ be dominant and take $j=f^*$ defined by the
transpose of the graph closure. Let $L$ be very ample on $A$. Consider
the specific rows and endomorphism
\[
 w_{ia}=L^{g-d} f^*e_{ia}^{\vee},\qquad
 T=f_* L^{g-d} f^* .
\]
Write $M_i$ for the matrix $G_i$ of these rows. Its entries use two
separate pullbacks. Applying the projection formula on a resolution
to a product of classes on $X$ would in general give different entries.

\begin{prop}[Criterion for the graph normalization]\label{p:viiigram}
The endomorphism $T$ of $h(X)$ has blocks $M_i$. It is invertible
exactly when every $M_i$ is nonsingular. In that case
\[
 p_{f,L}=f^*T^{-1} f_* L^{g-d}
       =\sum_{i,a,c}(M_i^{-1})_{ac}\,w_{ic}\times u_{ia}
\]
is a projector with inclusion $f^*$. For a morphism $f$ all blocks
are $m$ times the identity, with $m$ the positive degree of
$L^{g-d}$ on the generic fiber. For a rational map and $d\le 2$,
full split rank is sufficient for invertibility of $T$.
\end{prop}
\begin{proof}
The $(a,b)$ entry in degree $i$ is $e_{ia}^{\vee}T e_{ib}$.
Transposing the graph across the degree pairing gives precisely
$\deg_A(w_{ia}u_{ib})$. Matrix multiplication and
Theorem~\ref{t:viiirank} give the assertion for invertible blocks.
For a morphism, pullback respects products and
$f_* L^{g-d}=m[X]$ as a cycle class on $X$ by restriction to its
generic point. The projection formula now gives $M_i=mI_{b_i}$.
Ampleness on the generic fiber gives $m>0$.

For a rational map the two extreme blocks are nonzero. Indeed the
point class has degree one and spans $\mathrm{CH}^d(X)$, and its
graph pullback has positive $L$-degree. To see this, take a smooth
projective resolution of the graph with maps $\pi$ to $A$ and $q$ to
$X$. A general fiber of $q$ is effective of dimension $g-d$ and meets
the open where $\pi$ is an isomorphism, by dominance of the restriction
to that open and generic smoothness. Its pushforward therefore has a
component of the same dimension. Also $f^*1=1$. This handles $d\le1$
and the outer degrees for $d=2$.

In dimension two, $U_1$ contains a class of positive square for the
form $(x,y)\mapsto\deg_A(L^{g-2}xy)$. In fact compose $f$ with a finite
map $X\to\mathbb P^2$ obtained by general linear projection of a
projective embedding. The graph of the composite is the pushforward
of the original graph under this map on the second factor, with
generic degree one over $A$. Hence the composite hyperplane pullback
lies in $U_1$ and has positive square by Lemma~\ref{l:posfive}. The
Hodge index theorem in its polarized divisor form
\cite{HodgeFive} gives negative definiteness on the perpendicular
to a positive vector in the real N\'eron--Severi space. Restricting
to a subspace containing the vector thus leaves a nondegenerate form.
Under full rank the pulled-back basis and pulled-back dual basis are
both bases of $U_1$. The matrix between them is invertible.
\end{proof}

These tests already extend the list of positive cases. For example, if
$f$ is a surjective morphism to a product of projective spaces, all
columns are products of divisors and all the rows above have the same
property. The projective bundle formula gives the Tate decomposition,
and the displayed sum belongs to $\mathsf L^g(A\times A)$. Surjections
of this kind are obtained by taking products of finite linear
projections from embedded abelian varieties, followed if desired by
forgetting an additional factor. The following two examples locate
the precise failures for rational maps.

\begin{ex}[Two pencils with a common numerical class]\label{ex:viiipencils}
Let $A$ be an abelian surface. A general three-dimensional subspace of
a very ample system defines a finite map $A\to\mathbb P^2$. The three
sections have no common zero by dimension, and a contracted curve
would have degree zero against the very ample class. Take the pencils of
lines through two distinct points of the plane. The induced rational
map to $\mathbb P^1\times\mathbb P^1$ is birational on the plane,
since two general lines from the respective pencils recover their
intersection point. The composite from $A$ is dominant and generically
finite. Each pencil has only a finite base locus on $A$, hence the
two graph pullbacks of ruling classes are the same divisor class $D$.
Thus $\rho_1=1<2$. The degree-one matrix for the two ruling classes
and their duals has four entries equal to $\deg_A D^2$. No choice of
rows can split this graph. The ambient motive can still admit other
copies of the target. On a product of two elliptic curves the product
of finite maps to the two lines gives one by the preceding proposition.
\end{ex}

\subsection{A split graph with singular middle pairing}

In dimension three the two spaces in the middle pairing occur in
different degrees. The first may be a nondegenerate space of divisors
for the Hodge index form while the second fails to detect a direction
in it. The next construction gives an actual graph with that behavior.

\begin{ex}[A pencil and a net on three elliptic curves]\label{ex:viiisingular}
Let $A=C_1\times C_2\times C_3$ be a product of elliptic curves,
$H_i$ the pullback of an origin divisor, and $t\ge3$ an integer. Write
\[
 D=t(H_1+2H_2+2H_3),\qquad E=t(H_1+H_2+H_3).
\]
There is a dominant rational map to $\mathbb P^1\times\mathbb P^2$
whose graph splits and for which $T$ is singular.
\end{ex}
\begin{proof}
Let $Y$ be the transverse intersection of general divisors of classes
$tH_1,tH_2$. It is a disjoint union of $t^2$ fibers isomorphic to
$C_3$. On the blowup $\pi:\widetilde A\to A$ with exceptional divisor
$F$ put $B_0=\pi^* E-F$. This system is base point free. Indeed the
two defining equations give a surjection from the sum of the line
bundles of classes $E-tH_1$ and $E-tH_2$ onto the ideal of $Y$ twisted
by $E$. Both bundles are globally generated by the degree assumption
on the elliptic factors. Pulling the evaluation to the blowup and
taking its image gives the claim. Moreover
\[
 \pi_* B_0=E,\qquad W:=\pi_* B_0^2=E^2-t^2 H_1H_2 .
\]
Here $\pi_*F=0$ by dimension and $\pi_*F^2=-[Y]$ since
$\mathcal O(F)$ has degree $-1$ on the exceptional lines
\cite[Chapter~4]{FultonFive}.

Three general sections of $B_0$ have common zero locus $Z$ finite or
empty, by successive proper cuts in a generated system. Blow up the
base ideal to resolve their net, with map $\sigma:R_0\to\widetilde A$
and morphism $b:R_0\to\mathbb P^2$. Write $B'=b^*H$ for a hyperplane
class. For $k=1,2$ the equality
$\sigma_* (B'^k\cap[R_0])=B_0^k$ holds away from $Z$, and hence
everywhere by localization since the cycles have positive dimension.
Choose on $A$ a general pencil of class $D$ whose base avoids $\pi(Z)$
and contains no component of $Y$. The pencil has no fixed divisor on
$R_0$. A fixed divisor there would either descend to a fixed divisor
on $A$, dominate a component of $Y$, or map to $\pi(Z)$, each of
which has been excluded. On the closure of its graph over $R_0$ the
pullback of a point of $\mathbb P^1$ therefore pushes down to the
class $(\pi\sigma)^*D$ capped with $[R_0]$. This follows on the open
where the pencil is defined and then by localization in codimension one.

The last graph maps birationally to the graph of the pair over $A$,
since both coincide with the graph over a dense open. With $x,y$
the hyperplane classes on the respective factors, the projection
formula applied first over $R_0$ and then over $A$ now gives
\[
 f^*x=D,\quad f^*y=E,\quad f^*(xy)=DE,\quad
 f^*(y^2)=W,\quad f^*(xy^2)=DW .
\]
The degree of the last class is $8t^3$. In particular the pair is
dominant, since otherwise a general point of the target misses the
image. In these computations $H_i^2=0$ and $\deg_A(H_1H_2H_3)=1$.
Pairing the two degree-two columns $DE,W$ with $H_1,H_2,H_3$ gives
$t^2(4,3,3)$ and $t^2(2,2,1)$ respectively. They are independent,
as are $D,E$, and the outer columns are nonzero. Theorem~\ref{t:viiirank}
therefore applies in full rank. Yet the pairing with rows $DE,W$
and columns $D,E$ is
\[
 t^3\begin{pmatrix}16&10\\8&5\end{pmatrix}.
\]
Exchanging rows to put the dual basis in order leaves it singular.
Here $g=d$, so varying the auxiliary polarization cannot change $T$.
All columns are divisor polynomials. Rows from the span of the
$H_i$ in codimension one and the $H_jH_k$ in codimension two detect
the respective columns, by the computed coordinates and their duals.
Together with the outside degrees this gives a divisor-generated
projector even in this singular case.
\end{proof}

\section{A Lefschetz projector for a prescribed inclusion}\label{s:viiitest}

Question~6.3 of Kahn \cite{KahnCL} admits an intermediate formulation
between the two problems in Section~\ref{s:projfive}. Fix the inclusion
of a summand and allow its retraction to vary. This keeps the actual
image of a graph inside the Chow motive of $A$. A change of that image
by an abstract isomorphism can lose information about the original map.
We first treat all summands of $h(A)$, then compute the obstruction
using the individual columns for a Tate source.

\subsection{Normalization along a complementary summand}

Retain $R,B,I$ and bars from Section~\ref{s:projfive}.
Let $P_A$ be the Tannakian group of the numerical Lefschetz category
generated by $h(A)$ and the Tate object, using Betti realization and
the parity correction to the symmetry. These conventions concern the
fiber functor. Composition of the underlying correspondences is
unchanged. By Kahn's results on numerical Lefschetz motives
\cite[Theorems~3--4 and \S5]{KahnCL}, Lieberman's theorem
\cite{LiebermanFive} and Tannakian duality \cite{DM}, we have
\[
 \bar B=\operatorname{End}_{P_A}(H^*(A,\Q)).
\]
In particular a $P_A$-stable subspace admits an equivariant projector
onto it by semisimplicity. Stability here and below means stability
as a rational subrepresentation. The K\"unneth projectors are in
$\bar B$, so one may test the stability of a graded sum degree by
degree. All Betti images of the degree-zero correspondences used
below are graded.

For idempotents $p,q\in R$ we say they have the same image when
$q p=p$ and $p q=q$. This expresses equality of the split subobjects.
Indeed each acts identically on the image of the other, and each
inclusion factors through the other. If $p=jr$ and $rj=1$, an
idempotent $q$ with the same image has the form $j(rq)$ with
$(rq)j=1$.

\begin{thm}[A single obstruction for a fixed image]\label{t:viiiimage}
Let $p\in R$ be idempotent and let $U$ be its image in Betti
cohomology. A projector in $B$ with the same Chow image requires $U$
to be $P_A$-stable. When it is stable, choose any equivariant
projector $\bar e$ onto $U$ and lift it by the Lefschetz section to
$e\in B$. In the corner $eRe$ take the inverse in
\[
 q=p e(e p e)^{-1},\qquad
 \eta=q-e=(1-e)p e(e p e)^{-1}.
\]
Then $q$ is the unique idempotent with the image of $p$ and the
kernel of $e$. The desired projector exists precisely when
$\eta\in I\cap B$. The vanishing of its class modulo $I\cap B$
is independent of the retraction defining $p$ and of the chosen
equivariant complement.
\end{thm}
\begin{proof}
A projector in $B$ gives an equivariant idempotent, proving necessity
of stability. Conversely choose $e$ as stated when stability holds.
The identities $\bar p\bar e=\bar e$ and $\bar e\bar p=\bar p$
hold on cohomology and hence numerically. Thus $epe-e$ and $pep-p$
are numerically trivial, so are nilpotent by Kimura
\cite[Proposition~7.5]{KimuraFive}. In either corner, adding such
an element to the unit gives an inverse by a finite geometric sum.
Regard $a=ep$ as a map from the $p$-summand to the $e$-summand and
$b=pe$ as a map back. Then $ab$ and $ba$ are precisely the two
invertible elements. It follows that $b(ab)^{-1}$ and $(ba)^{-1}b$
are the right and left inverses of $a$ and coincide. Extended by
zero on the complement of $e$, this inverse is $q$. In particular
\[
 qp=p,\qquad pq=q,\qquad qe=q,\qquad eq=e.
\]
The first two equalities give the required image and the last two
give the required kernel. They imply $q^2=q$ by $q p q=q$.
For another projector $q'$ with these properties, $q q'=q'$ by
the image condition and $q q'=q e q'=q$ by the kernel condition.
Thus the normalization depends only on the image for fixed $e$.

Numerically $\bar q=\bar e$, so $\eta\in I$. If $\eta\in B$,
$q$ itself is a solution. If any solution in $B$ exists, replace $p$
in the construction by that solution. All products and the finite
inverse then belong to $B$, and uniqueness gives exactly the same
$q$. This works for each choice of $e$ and proves the asserted
independence of the vanishing test.
\end{proof}

There is a concrete description of the subspace against which this
obstruction is tested. Write $\widehat z$ for the symmetrically
distinguished lift of a numerical cycle $z$ on an abelian variety.
O'Sullivan's theorem and its functoriality
\cite[Theorem~6.2.5 and Corollary~6.2.6]{OSulVII} supply lifts
compatible with linear combinations, products, pullbacks and
pushforwards along homomorphisms. In particular they respect exterior
products and composition. A numerical divisor has as its lift the
symmetric representative. Indeed the lift is fixed by inversion, and
inversion acts by $-1$ on the numerically trivial divisors, which over
$\Q$ form $\operatorname{Pic}^0\otimes\Q$. Hence the lift of a numerical
divisor polynomial is the corresponding polynomial in symmetric
representatives. In $B$, the space $I\cap B$ is the span of degree
$g$ divisor monomials on $A\times A$ with at least one factor from
$\operatorname{Pic}^0\otimes\Q$. Such monomials are numerically zero.
Conversely expand a numerically zero polynomial into symmetric and
algebraically trivial factors. Its purely symmetric part represents
the distinguished lift of zero and vanishes in Chow. This description
also applies to each codimension on $A$. It leaves a potentially
difficult Chow membership problem.

\subsection{Two explicit differences for a Tate source}

For the rest of this section take a split $j$ as in
Theorem~\ref{t:viiirank} and a retraction $r$ with rows $v_{ia}$.
Put $p=jr$. Distinguished lifts permit a linear expression for the
obstruction. In particular the amount of nilpotence required in the
preceding proof disappears from the formula.

\begin{thm}[Tests on the column space and on a specified projector]\label{t:viiitests}
Use $U=\bigoplus_i U_i$ for the image of $j$ in cohomology.
\begin{enumerate}
\item For a projector with the prescribed inclusion $j$ to exist in
$B$, it is necessary and sufficient that $U$ be $P_A$-stable and that
the following test hold. Choose an equivariant projector $\bar e$ onto
$U$ and take $\bar z_{ia}$ to be the rows of $\bar r\bar e$. Then
\[
 \sum_{i,a}\widehat{\bar z_{ia}}\times
       (u_{ia}-\widehat{\bar u_{ia}})\ \in I\cap B .
\]
\item For the specified $p$ itself to belong to $B$, it is necessary
and sufficient that both its Betti image and kernel be $P_A$-stable
and that both differences
\[
 \begin{aligned}
 D_{\rm in}&=\sum_{i,a}\widehat{\bar v_{ia}}\times
                         (u_{ia}-\widehat{\bar u_{ia}}),\\
 D_{\rm out}&=\sum_{i,a}(v_{ia}-\widehat{\bar v_{ia}})\times
                          \widehat{\bar u_{ia}}
 \end{aligned}
\]
belong to $I\cap B$.
\end{enumerate}
\end{thm}
\begin{proof}
The rows in the first assertion are ordinary numerical cycles because
$\bar r$ and $\bar e$ are ordinary numerical correspondences. We have
$\bar j\bar r\bar e=\bar e$ and $\bar r\bar e\bar j=1$ by their Betti
actions. In these identities the first equality can also be read in
numerical correspondences on $A\times A$ and the second in matrices
on the Tate factors. Therefore
\[
 e=\sum_{i,a}\widehat{\bar z_{ia}}\times\widehat{\bar u_{ia}}
\]
is the distinguished lift of $\bar e$ in $B$. Pairing any row with
any column of matching degree gives the same number when either
cycle is replaced by its distinguished lift, since its difference
is numerically trivial. In particular $p e$ is the sum of
$\widehat{\bar z_{ia}}\times u_{ia}$ and $e p e=e$.
The first difference is precisely $q-e$ of Theorem~\ref{t:viiiimage}.

For the second assertion, a linear projector commutes with a group
action precisely when its image and kernel are both subrepresentations.
This follows by writing the action in blocks for their direct sum.
Thus the stability requirement is equivalent to $\bar p\in\bar B$.
Under that requirement choose $e=\widehat{\bar p}$ in $B$.
Replacing $\bar z$ by $\bar v$ in the calculation gives
\[
 pe=e+D_{\rm in},\qquad ep=e+D_{\rm out}.
\]
These equalities prove necessity. Moreover $pep=p$ because the rows
$\widehat{\bar v_{ia}}$ pair dually with the columns $u_{ia}$ and
the rows $v_{ia}$ pair dually with $\widehat{\bar u_{ia}}$.
Consequently $p=(pe)(ep)$, proving sufficiency, including the term
quadratic in the two differences.
\end{proof}

The stability test can simplify when the Lefschetz group acts on each
twisted component through the trivial representation. In the following
criterion a numerical column is called Lefschetz if it is in the
numerical divisor algebra of $A$. Equivalently its Betti class arises
from a $P_A$-equivariant map from the corresponding Tate line, by
Tannakian duality. This is a condition on individual vectors in the
twisted space, stronger than stability of their span.

\begin{cor}[Columnwise detection and the graph criterion]\label{c:viiicolumns}
Suppose all $\bar u_{ia}$ are Lefschetz.
\begin{enumerate}
\item Some retraction gives a projector in $B$ if and only if
$u_{ia}\in\mathsf L^i(A)$ for every $i,a$.
\item A specified $p=jr$ belongs to $B$ if and only if all its
columns and all its rows belong to the respective divisor algebras.
\item For the graph normalization of Proposition~\ref{p:viiigram},
when defined, the column condition alone is necessary and sufficient
for $p_{f,L}\in B$. In particular for $d\le 3$ and $g\le 3$ the
numerical hypothesis holds automatically.
\end{enumerate}
\end{cor}
\begin{proof}
The numerical columns give a monomorphism from a sum of Tate lines
in the semisimple numerical Lefschetz category. This follows by
faithfulness and exactness of its Betti fiber functor and full column
rank. A splitting in that category gives numerical Lefschetz dual
rows. Their distinguished lifts belong to the divisor algebra and
pair dually with the actual columns. If those columns belong to the
divisor algebra, these lifted rows produce a projector in $B$.
Conversely any projector onto this inclusion sends each
$\widehat{\bar u_{ia}}$ to $u_{ia}$ by the degree pairings. A
correspondence in $B$ preserves the divisor algebra by Kahn's calculus
\cite[Theorems~1--2]{KahnCL}. This proves the first assertion and
necessity for the columns in the second. Applying the transpose of
the specified projector to the lifted Lefschetz dual rows recovers
each actual $v_{ia}$ by the same pairings. Sufficiency follows from
the exterior product formula.

In the graph case the dual classes on $X$ are rational linear
combinations of the chosen basis in complementary degree. Hence
each normalized row is a linear combination of corresponding columns
times $L^{g-d}$. This proves the third criterion. For the dimension
claim the only case beyond divisors, the unit and the top class is
codimension two on a threefold. Hard Lefschetz identifies $H^4$ with
$L H^2$, and the preimage of an algebraic class is a rational class
of type $(1,1)$. The Lefschetz $(1,1)$ theorem gives a divisor
\cite{HodgeFive}, and equality of cohomology classes implies numerical
equality.
\end{proof}

\subsection{An exceptional plane of Tate classes}

A numerical Lefschetz projector can select a space of algebraic
classes even when none of its nonzero vectors is a divisor polynomial.
We spell out a case because omitting the distinction between a stable
plane and invariant vectors would give an incorrect necessary condition
in Theorem~\ref{t:viiitests}.

\begin{ex}[A Weil plane and a nonstable line]\label{ex:viiiweil}
On a very general polarized abelian fourfold $A$ of Weil type for
$K=\Q(\sqrt{-1})$ with discriminant one there are the following
split inclusions of Chow motives.
\begin{enumerate}
\item There is an inclusion of $h(\operatorname{Gr}(2,4))$ with
projector in $B$ for which the entire middle space meets the numerical
divisor algebra only at zero.
\item There is an inclusion of $h(\mathbb P^4)$ for which no
retraction gives a projector in $B$.
\end{enumerate}
These are statements about correspondences. In particular the first
inclusion cannot be a dominant rational graph pullback.
\end{ex}
\begin{proof}
Let $\theta$ be the polarization. We use the classical description of
Weil classes reviewed by van Geemen \cite[\S2]{GeemenVIIIb} and
the algebraicity result of Schoen and van Geemen in this case
\cite{SchoenVIII,GeemenVIIIa}. The rational divisor classes are spanned
by $\theta$, and the two-dimensional rational space $W_K$ of Weil
classes consists of algebraic classes. Over $\C$ write
$H^1(A,\C)=V\oplus V'$ for the eigenspaces of the two embeddings of
$K$, each of dimension four. Then
\[
 W_K\otimes\C=\bigwedge^4 V\oplus\bigwedge^4 V'
 \subset H^4(A,\C)=
 \bigoplus_{j=0}^4\bigwedge^j V\otimes\bigwedge^{4-j} V'.
\]
The cup pairing on the plane is nondegenerate since the two determinant
lines pair perfectly and each has zero self-product.

We verify that its projector is numerical Lefschetz. For
$\alpha=1+2\sqrt{-1}$, choose a positive integer $n$ such that
$n\alpha$ is an actual endomorphism. Its pullback, divided by $n^4$
on $H^4$, acts by $\alpha^j\bar\alpha^{4-j}$ on the displayed terms.
Pullbacks of homomorphisms and the degree-four K\"unneth projector
are Lefschetz correspondences \cite{KahnCL}. The five eigenvalues
are distinct because $\alpha/\bar\alpha=(-3+4\sqrt{-1})/5$ is not
a root of unity in $K$. Interpolate the polynomial of degree at most
four taking value one at the two outside eigenvalues and zero at the
other three. Conjugation preserves the prescribed values and permutes
their arguments, so uniqueness makes the polynomial rational.
Applying it in the degree-four corner gives the desired numerical
projector. The polarization transforms by the norm, so $\theta^2$
belongs to the middle eigenspace with eigenvalue $25$ and is
orthogonal to $W_K$ by exterior degrees. In particular $W_K$ contains
no nonzero numerical Lefschetz class.

For clarity, the Grassmannian has Tate multiplicities $(1,1,2,1,1)$.
The row echelon cells with pivot positions $1\le a<b\le4$ have
dimensions $7-a-b$, giving these counts. Their Schubert closures
generate Chow by localization on the cell filtration, and the products
of the cells give the analogous generators on the square
\cite[Chapter~14]{FultonFive}. The cycle classes are independent in
homology by the same filtration, since the relative groups for affine
cells occur only in even real degrees and have the cell fundamental
classes as generators. Poincar\'e duality therefore gives dual cycle
bases. Their exterior products give the diagonal in cohomology and
hence in Chow by independence on the square. This yields the asserted
Tate decomposition.

Choose numerical columns $1,\theta$, a rational basis of $W_K$,
then $\theta^3,\theta^4$. Use the cup-dual basis in the plane and
$\theta^{4-i}/\deg_A(\theta^4)$ in the other degrees for the rows.
The plane term of the resulting projector is the interpolated
projector because all three other exterior summands pair trivially
with the plane. The other terms are divisor products. Lifting all
rows and columns by O'Sullivan's section retains the scalar pairings,
and the sum of their exterior products is the distinguished lift of
a numerical Lefschetz projector. It therefore belongs to $B$.
For a dominant rational graph to the Grassmannian the pullback of
the square of the Pl\"ucker hyperplane would have positive degree
against $\theta^2$. Indeed on a smooth graph resolution two general
hyperplanes cut an effective cycle meeting the open of isomorphism
over $A$, since the map is dominant of equal dimension and generically
finite. Pushing to $A$ leaves a nonzero effective surface. This
contradicts orthogonality and proves the qualification on graphs.

Finally replace the two middle columns by the single distinguished
lift of $\theta^2+w$ with $0\ne w\in W_K$. The resulting columns
have full rank in each degree, giving an inclusion of $h(\mathbb P^4)$.
After twisting by $2$, the projection to the line generated by
$\theta^2$ via cup product with $\theta^2/\deg_A(\theta^4)$ is
equivariant and its target is trivial. It restricts to an isomorphism
of vector spaces on the new line. If that line were stable, it would
be trivial as a representation. Subtracting the invariant
$\theta^2$ would make $w$ invariant after twisting, contrary to
$W_K\cap\mathsf L^2_{\rm num}(A)=0$ and Tannakian duality.
Theorem~\ref{t:viiiimage} excludes every retraction.
\end{proof}

Thus for a Tate target the ranks, the choice of a complement, and
the passage from numerical to Chow correspondences have separate
roles. The singular matrix in Example~\ref{ex:viiisingular} obstructs
only the specified normalization. The last line in
Example~\ref{ex:viiiweil} obstructs every Lefschetz normalization of
that inclusion. When both numerical subspaces are stable, the two
differences of Theorem~\ref{t:viiitests} locate the remaining
question entirely in the numerically trivial cycles.

\begin{proof}[Proof of Theorem~\ref{AA}]
Use Theorem~\ref{t:viiirank} for the maximal summand. Under the
numerical hypothesis Corollary~\ref{c:viiicolumns} gives both tests.
Example~\ref{ex:viiisingular} gives the asserted failure of the
specific pairing.
\end{proof}

\section{Simultaneous variation of all graph classes}\label{s:variation}
The last-coordinate test in Proposition~\ref{p:cubefive} leaves a
problem of simultaneous variation. Changing a base locus can affect
several Segre components, and a graph difference contains products of
two of the resulting classes. To control its span one needs enough
maps to separate quadratic expressions in the entire list. We do this
by an interpolation argument which also handles polynomials of
arbitrary fixed degree. Its inputs are the Chern character, the
incidence description of a kernel line and the top Chern class
formula \cite[Chs.~3, 14 and 15]{FultonFive}.
For comparison, Huh \cite[Theorem~21]{HuhSix} treats representability
of homology classes in products of two projective spaces up to a
positive multiple. Here the cohomology of the normalized list is
fixed. We ask which polynomial identities can hold on its Chow
lifts when the source variety is fixed as well.

\subsection{Producing a list by one rational map}
For this step let $Y$ be any smooth integral projective variety over
$\C$ of dimension $g\ge1$, with a very ample class $L$. We use Chow
groups with rational coefficients. A graph pullback always refers to
the closure of the graph. All ideal sheaves of indeterminacy are thus
included in the definition of the classes.

\begin{lem}[Kernel lines and projection]\label{l:sixbundle}
Let $E$ be a globally generated vector bundle of rank $r\ge g$ on
$Y$. Suppose $1\le d\le g$ and
$\deg(c_d(E)L^{g-d})>0$. There exists a dominant rational map
$f:Y\dashrightarrow\mathbb P^d$ with
$f^*H^i=c_i(E)$ for every $0\le i\le d$.
\end{lem}
\begin{proof}
Use the affine space $T=H^0(Y,E)^{r+1}$ of ordered tuples of sections.
A tuple $s$ defines a map $\mathcal O^{r+1}\to E$. In
$T\times Y\times\mathbb P^r$ consider the incidence scheme
$\sum_{j=0}^r u_j s_j(y)=0$ with $[u]\in\mathbb P^r$.
Over $Y\times\mathbb P^r$ this is the kernel bundle of a surjection
onto $E\boxtimes\mathcal O(1)$, since some $u_j$ is nonzero and
evaluation onto $E_y$ is surjective. It has dimension $\dim T+g$.
Inside it the sublocus where the map at $y$ has rank less than $r$
has dimension at most $\dim T+g-1$. Indeed, at each fixed $(y,[u])$
one may complete $u$ to a basis. The other $r$ columns of the value
matrix are arbitrary in that basis, and the determinant cuts a proper
hypersurface in their space.

The incidence projects onto $T$, as a linear map from dimension $r+1$
to $r$ always has a kernel. By the fiber dimension theorem, for general
$s$ the fiber has dimension $g$ and its rank-deficient part has
dimension at most $g-1$ (discard components not dominating $T$).
The rank-$r$ locus in $Y$ is dense, and there the fiber is the
reduced graph of the kernel line, by elimination using an invertible
minor. Every component of the fiber has dimension at least $g$ since
it is cut out by $r$ equations locally on $Y\times\mathbb P^r$.
Consequently its fundamental cycle is this graph closure $[\Gamma]$
with multiplicity one. The defining section is regular, by expected
codimension in a smooth ambient variety. With $h=c_1(\mathcal O(1))$
on $\mathbb P^r$, suppressing pullbacks, we have
\[
 [\Gamma]=c_r(E\boxtimes\mathcal O(1))
         =\sum_{j=0}^r c_j(E)h^{r-j},
 \qquad (\operatorname{pr}_Y)_*(h^i[\Gamma])=c_i(E).
\]
These are respectively the zero-section formula, the splitting
principle and the projective bundle formula.

If $r>d$, project linearly to $\mathbb P^d$ from a general center of
codimension $d+1$. Its inverse image $Z$ in $\Gamma$ has dimension
at most $g-d-1$, by successive general members of the base point
free system. Negative dimension means emptiness. On the closure
$\widetilde\Gamma$ of the new graph over $\Gamma$, let $\pi$ project
to $\Gamma$ and write $H$ for the new hyperplane class. Off $Z$,
$\pi$ is an isomorphism and $H$ is the pullback of $h$. The difference
$\pi_*(H^i[\widetilde\Gamma])-h^i[\Gamma]$ thus comes from
$\mathrm{CH}_{g-i}(Z)$ by localization. This group is zero for $i\le d$.
The push to $Y\times\mathbb P^d$ has degree one over the new graph
at its generic point, since both graphs are birational to $Y$.
This proves the required identities, with no projection needed for
$r=d$. If the final image were proper, a general point of
$\mathbb P^d$ would miss it, forcing $f^*H^d=0$. The positive degree
assumption excludes this possibility.
\end{proof}

\subsection{Interpolation in a finite Chow subalgebra}
Write $K_B^i(Y)$ for the kernel of the rational Betti cycle class
and $e_i=L^i$. Call a dominant map to $\mathbb P^d$ admissible here if
$\operatorname{cl}(f^*H^i)=\lambda_i\operatorname{cl}(e_i)$ for nonzero
rational $\lambda_i$ in each degree $0\le i\le d$. The scalars are
unique by intersection with $L^{g-i}$. Define
\[
 v(f)_i=\lambda_i^{-1}f^*H^i-e_i,\qquad
 V=\bigoplus_{i=1}^d K_B^i(Y).
\]
Set $v(f)_0=0$ when using a list indexed from zero. By a polynomial
with values in a rational vector space we mean a finite sum of
diagonal evaluations of multilinear maps, including a constant.

\begin{thm}[Polynomial density of graph deviations]\label{t:sixdense}
For any finite-dimensional graded unital subalgebra
$S\subset\mathrm{CH}^*(Y)$ containing $L$, put
$U=\bigoplus_{i=1}^d(S^i\cap K_B^i(Y))$. For $b\ge1$ there are at most
$(bd+1)^{\dim U}$ admissible maps, with common scalars $\lambda_i$
and deviations in $U$, which determine every polynomial on $U$ of
degree at most $b$ by evaluation. In particular a polynomial on $V$
vanishing on all admissible deviations vanishes identically.
\end{thm}
\begin{proof}
Choose a homogeneous basis of $U$ and take the grid with coordinates
$0,\ldots,bd$ in this basis. For a grid point $w=(w_i)$ regard
$\sum_i w_i$ as a Chow class with its other components zero. The
rational Chern character
\[
 \operatorname{ch}:K_0(Y)\otimes\Q\longrightarrow \mathrm{CH}^*(Y)
\]
is an isomorphism for smooth projective $Y$ by Riemann--Roch
\cite[\S15.2]{FultonFive}. Since the grid is finite, a common positive
integer $n$ makes all $n\sum_i w_i$ the characters of integral
virtual bundles $[F]-[G]$ of rank zero. Here $F,G$ may depend on $w$.

We explain how to remove the negative bundle without altering the
positive degree character. Global generation after twisting gives
a surjection $\mathcal O(-aL)^N\to G$ for $a$ sufficiently large.
Its kernel $J$ is locally free. Dualizing a generating surjection for
$\mathcal O(aL)^N$ embeds $\mathcal O(-aL)^N$ as a subbundle in
$\mathcal O^M$ with vector bundle quotient $B$. Consequently
$[F]-[G]=[F]+[J]+[B]-[\mathcal O^M]$. Adding trivial summands now
gives actual bundles $F_w$ of a common rank $r\ge g$, with characters
$r+n\sum_i w_i$. Choose a common integer $t>0$ so large that
$E_w=F_w\otimes\mathcal O(tL)$ is globally generated for each grid
point. Both choices are made before interpolating.

Write $c_z=\sum_i c_i z^i$. Multiplying the factors
$1+(tL+\alpha)z$ for the formal roots $\alpha$ of $F_w$, extracting
$1+tLz$ from each, and expanding the logarithm gives
\begin{equation}\label{eq:sixchern}
 c_z(E_w)=(1+tLz)^r
 \exp\left(n\sum_{j=1}^d
 \frac{(-1)^{j-1}(j-1)!\, w_j z^j}{(1+tLz)^j}\right)
 \pmod {z^{g+1}} .
\end{equation}
Indeed the $j$th power sum of roots is $j!$ times the $j$th
character component. In cohomology only the initial factor survives.
Thus $\lambda_i=\binom ri t^i$ and
$\deg(c_d(E_w)L^{g-d})=\lambda_d\deg L^g>0$.
Lemma~\ref{l:sixbundle} gives the desired maps on the grid.

For the rest of the proof interpret the right side of
\eqref{eq:sixchern} formally on \emph{all} of $U$, with $n,r,t$
fixed. Taking coefficients, normalizing and subtracting $e_i$
defines a polynomial map $F:U\to U$. Products stay in $S$ and every
term left after subtraction contains a homologically trivial factor.
Its $i$th coordinate is
\[
 \frac{n(-1)^{i-1}(i-1)!}{\binom ri t^i}w_i+
       F_i'(w_1,\ldots,w_{i-1})
\]
of total degree at most $i$. Each displayed scalar is nonzero, so
successive solution in increasing order gives a polynomial inverse
on $U$. If a polynomial $P$ of degree at most $b$ vanishes at the
resulting deviations, $P\circ F$ has degree at most $bd$ and
vanishes on the grid. Univariate interpolation in one variable at
a time, valid with vector coefficients by the rational Vandermonde
inverse, makes it zero on $U$. Surjectivity gives $P=0$. This also
covers $U=0$ with the one-point grid.

Finally any finite set of lists lies in such a subspace $U$. Generate
$S$ by the entries, $1$ and $L$. There are finitely many generators
of positive degree and products of more than $g$ of them vanish.
Applying the finite assertion to a list at which a given polynomial
is to be tested proves the last statement.
\end{proof}

The construction fixes the unnormalized Betti classes on each finite
grid. The integers $n,r,t$ may depend on that grid. In particular the
argument gives neither a degree bound uniform over the Chow group
nor the realization of an arbitrary prescribed list by a single graph.

\section{The space of differences and its composition law}\label{s:span}
We return to $A/\C$. The incidence construction controls the part
linear in the differences of classes and also the external products
that disappear on evaluation. The latter supply exactly the gap
between a computation of the image of the evaluation map and a
description of the whole space of projectors.

\subsection{A split evaluation map}
Fix an adequate equivalence $\sim$ finer than or equal to Betti
homological equivalence. Denote the image of $K_B^i(A)$ in the
quotient by $K_i$, set $V_\sim=\bigoplus_{i=1}^d K_i$ and let
$W_\sim$ be the image of $W_{L,d}^{\rm rat}$. Write $W_\sim^j$
for the span of compositions of length $j$. Use the bilinear
expression $P$ of Proposition~\ref{p:cubefive}, padding deviations
with a zero in degree zero. For $z,w\in V_\sim$ define
\[
 T(z)=P(z,e)+P(e,z),\qquad B(z,w)=P(z,w),\qquad
 Q_\sim=\operatorname{span}_\Q\{B(z,z):z\in V_\sim\}.
\]
Polarization identifies $Q_\sim$ with the \emph{image} of the
symmetric square by the symmetrized external product. Relations in
the target are retained throughout.

\begin{thm}[All coordinates and all quadratic terms]\label{t:sixspan}
For $1\le d\le g$, evaluation
$\epsilon(C)=(C_*L^i)_{i=1}^d$ on $W_\sim$ has section $T$, and
\[
 \begin{aligned}
 W_\sim&=T(V_\sim)\oplus Q_\sim,\\
 W_\sim^2&=\operatorname{span}_\Q\{B(z,w):z,w\in V_\sim\},
 &W_\sim^3&=0,\qquad W_\sim\cap W_\sim^2=Q_\sim .
 \end{aligned}
\]
In fact $(T(z)+q)(T(w)+q')=B(z,w)$ for $q,q'\in Q_\sim$.
For $d=g$, $Q_\sim$ is the transpose-invariant subspace of
$W_\sim^2$.
\end{thm}
\begin{proof}
A dominant graph has the prescribed Betti projector precisely when
it is admissible. Necessity follows by applying the projector to each
$L^i$ and using Lemma~\ref{l:posfive} and \eqref{eq:graphfive}.
Conversely the Betti identities imply
$m_i=\lambda_i\lambda_{d-i}D_L$ by taking degree, so the normalization
in \eqref{eq:graphfive} gives $P(e+v(f),e+v(f))$ in Chow and $P(e,e)$
in cohomology. Each generator is therefore $T(z)+B(z,z)$ for the
image $z$ of a graph deviation.

Consider the degree-two polynomial on the original rational $V$ of
Theorem~\ref{t:sixdense} sending a list to $T(z)+B(z,z)$ in
$\mathrm{CH}^g_\sim(A\times A)/W_\sim$. It is zero at every graph
deviation, so it is zero everywhere by that theorem. Every $z$ lifts
by the definition of $K_i$. Subtracting the evaluations at $z,-z$
and dividing by two shows that $T(z)\in W_\sim$. Adding instead
gives $B(z,z)\in W_\sim$. This proves the asserted sum.

For a single external product $(a\times b)_*L^j$ the value is
$\deg(a L^j)b$ when the degrees match and zero otherwise. For
$P(z,e)$ the result is $z_j$ since $\deg L^g=D_L$. For $P(e,z)$
and $B(z,w)$ it is zero, since a homologically trivial class occurs
in the degree pairing. Thus $\epsilon T$ is the identity and the sum
is direct. In a composition $P(x,y)P(u,v)$ only the equal indices
can contribute and the middle degree is
$\deg(L^{g-d}y_{d-i}u_i)$. Among entries from $e$ and deviations
this is zero unless both middle lists are $e$, in which case it
is $D_L$. Expansion gives the stated product and shows that any
$B(z,w)$ annihilates $W_\sim$ from both sides. This gives both
powers, and $\epsilon(W_\sim^2)=0$ gives the intersection since
$Q_\sim\subset W_\sim^2$. When $d=g$, switching factors and
replacing $i$ by $g-i$ transposes $B(z,w)$ to $B(w,z)$.
Averaging with the transpose and polarizing proves the final claim.
\end{proof}

One can read off the precise role of complementary degrees from the
formula. A summand of $B$ is
$D_L^{-1}(L^{g-d}w_{d-i})\times z_i$ with $1\le i\le d-1$.
By taking lists concentrated in single degrees one obtains every
ordered product separately in $W_\sim^2$. Inside $W_\sim$ the
paired terms must instead be symmetrized. This distinction matters
even when the graph projectors have isomorphic images as motives.

\begin{cor}[Divisors and the Griffiths quotient]\label{c:sixgriff}
Put $V_{\mathsf L}=\bigoplus_{i=1}^d(K_i\cap\mathsf L^i_\sim(A))$.
Then
\[
 W_\sim\cap\mathsf L^g_\sim(A\times A)
 =T(V_{\mathsf L})\oplus
       \bigl(Q_\sim\cap\mathsf L^g_\sim(A\times A)\bigr).
\]
For algebraic equivalence this intersection is zero and $K_i$ is the
rational Griffiths group $\operatorname{Griff}^i(A)_\Q$. If $d\le3$,
then $W_{\rm alg}^2=0$. If $d=4\le g$, its square is precisely the
image of
\[
 \operatorname{Griff}^2(A)_\Q^{\otimes 2}
 \longrightarrow \mathrm{CH}^g_{\rm alg}(A\times A),\qquad
 u\otimes v\longmapsto (L^{g-4}u)\times v.
\]
Its intersection with $W_{\rm alg}$ is the image of symmetric tensors.
\end{cor}
\begin{proof}
Evaluation on a power of $L$ preserves the divisor algebra by
Kahn's functoriality \cite[Theorem~1]{KahnCL}. If an element of $W_\sim$
is Lefschetz, its evaluated list belongs to $V_{\mathsf L}$. The
section on this list is itself a divisor polynomial, so subtracting
it gives the claimed decomposition. The converse is immediate by
addition. For algebraic equivalence every member of $W_{\rm alg}$
is numerically zero, and on the divisor algebra numerical equivalence
already gives algebraic equivalence
\cite[Theorem~3(a)]{KahnCL}. By definition $K_i$ is then the
homologically trivial group modulo algebraically trivial classes.
In particular $K_1=0$ by the description of $\operatorname{Pic}^0$.
For $d\le3$ every complementary pair has a zero entry. For $d=4$
only $(2,2)$ remains, and polarization gives the symmetric part.
\end{proof}

For $g=d=3$ in Chow, Theorem~\ref{t:sixspan} identifies the space
for the chosen $L$ with
\[
 \operatorname{Pic}^0(A)_\Q\oplus K_B^2(A)
 \oplus\mathrm{CH}_0(A)^0_\Q\oplus
 \operatorname{im}\bigl(u\otimes v\longmapsto u\times v+v\times u\bigr),
\]
where the source of the last map is
$\operatorname{Pic}^0(A)_\Q\otimes K_B^2(A)$ and the superscript
zero means degree zero. Indeed only degrees one and two pair.
Modulo algebraic equivalence the first, third and fourth terms vanish
and the second becomes the group in Corollary~\ref{c:schoenfive}.
In dimension four the displayed image in Corollary~\ref{c:sixgriff}
leaves a genuine external-product question. Nonvanishing of a
Griffiths group alone does not prove nonvanishing of its image.

\subsection{Sharpness on every abelian variety}
We finish by testing the quadratic term before algebraic equivalence.
The nonvanishing argument is a use of Mumford's method
\cite{MumfordFive} in the correspondence form of Bloch and Srinivas
\cite{BSFive,VoisinFive}. We include the passage from pointwise
vanishing to a support statement since the equivalence relation is
essential here.

\begin{lem}[A square of a translated divisor]\label{l:sixsquare}
If $g\ge2$, there exists $a\in A(\C)$ such that
$\delta_a=t_a^*L-L$ satisfies
$L^{g-2}\delta_a^2\ne0$ in $\mathrm{CH}_0(A)_\Q$.
\end{lem}
\begin{proof}
Choose rational numbers $b_0,\ldots,b_g$ giving extraction of the
coefficient of $X^2$ on polynomials of degree at most $g$ by
evaluation at $0,\ldots,g$. They exist by interpolation. By the
theorem of the square \cite{MilneKAV}, $t_{ja}^* L=L+j\delta_a$
in the Picard group. If the asserted classes all vanished, then for
every $a$ one would have
\[
 \sum_{j=0}^g b_j t_{ja}^*(L^g)
       =\binom g2 L^{g-2}\delta_a^2=0 .
\]
Represent $L^g$ by $\sum_x n_x[x]$. On $A\times A$ form the
correspondence $Z=\sum_{j,x} b_j n_x[\Gamma_{j,x}]$ of the graphs
of the maps $a\mapsto x-ja$. All its fibers over the first factor
are zero as rational Chow classes.

Here are details of the support argument. Define the finitely many
data over a countable algebraically closed subfield $k\subset\C$.
Choose a $k$-embedding of the function field $k(A)$ into $\C$,
possible by finite transcendence degree over $k$ and the uncountable
transcendence degree of $\C$ over $k$. The resulting complex point
above the generic point has zero fiber. The rational equivalence,
after clearing denominators, involves only finitely many equations,
curves and rational functions. It descends to a finitely generated
field extension of $k(A)$ by taking their coefficients, enlarging the
field to include the components used in the equality of cycles.
Specialize along a smooth integral model of that extension over $k(A)$.
More explicitly, spreading the curves, functions and equality of
divisors and shrinking this model gives a zero class on the product
with that open model, by the direct limit description of Chow groups
over the generic point. Pullback to a closed point of the open by
the regular embedding gives the same vanishing over a finite
extension of $k(A)$. Pushforward back multiplies the original class
by the extension degree, invertible over $\Q$. Thus the generic
fiber vanishes. Localization \cite[Chs.~1 and 6]{FultonFive} and
base change back to $\C$ express $Z$ by a cycle supported over a
proper closed subset of the first factor.

Such a correspondence acts by zero from target to source on
$H^{2,0}$. Indeed, resolve each supporting component and integrate a
pulled-back holomorphic two-form against the pullback from the source
of a complementary class of type $(g-2,g)$. The latter has
antiholomorphic degree $g$ and pulls back to zero since the projection
has rank less than $g$. Poincar\'e duality and Hodge decomposition
give the assertion \cite{HodgeFive}. On the other hand each graph
acts by pullback, which on invariant two-forms is multiplication by
$j^2$. These forms span $H^{2,0}(A)$ and this space is nonzero for
$g\ge2$. The sum acts by $D_L\sum_j b_j j^2=D_L\ne0$, a contradiction.
\end{proof}

The upper bound on the length of products has a matching example in the Chow ring.

\begin{cor}[Exact nilpotence length]\label{c:sixsharp}
In Chow, for every complex abelian $g$-fold with $g\ge1$ and each
very ample $L$, the first vanishing power of $W_{L,d}^{\rm rat}$ is
two for $d=1$ and three for $2\le d\le g$. In the latter case at
least one actual graph difference has nonzero square.
\end{cor}
\begin{proof}
For $d=1$ the complementary sum has no nonzero terms, whereas
$\operatorname{Pic}^0(A)_\Q$ is nonzero since the complex points of
the dual abelian variety are uncountable and its torsion is countable.
For $d\ge2$ choose $\delta_a$ as in Lemma~\ref{l:sixsquare}. Take
$z$ concentrated at $1$ with entry $\delta_a$ and $w$ concentrated
at $d-1$ with entry $L^{d-2}\delta_a$. Both lists have homologically
trivial entries. For the diagonal $\Delta:A\to A\times A$,
\[
 \Delta^*\bigl(B(z,w)+B(w,z)\bigr)
       =2D_L^{-1} L^{g-2}\delta_a^2\ne0 .
\]
This includes $d=2$, when the two lists coincide. It follows by
polarization that $B(v,v)$ is not the zero polynomial. By
Theorem~\ref{t:sixdense} it is nonzero on some actual graph
deviation. By Theorem~\ref{t:sixspan} it equals the square of that
difference, and every triple product vanishes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{AB}]
Theorem~\ref{t:sixspan} identifies the direct summands and the
product. In its quadratic term one may omit the common nonzero
rational factor $D_L^{-1}$ when taking the span. Apply
Corollary~\ref{c:sixsharp} to obtain the exact vanishing power.
\end{proof}

\section{A geometric test for an inclusion of abelian type}\label{s:images7}
We return to Question~6.3 of Kahn \cite{KahnCL}. For a map out
of an abelian variety the graph supplies a proposed inclusion,
whereas a retraction may be unknown. Even for a sum of Tate motives
the obvious transpose pairing can be singular, as in
Example~\ref{ex:viiisingular}. We give a construction that uses the
inclusion alone. Two choices will be made on the ambient abelian
variety. One polarizes its cohomology, the other projects a Chow group
onto its divisor algebra. Neither choice uses a decomposition of the
target or a basis for the numerically trivial cycles.

\subsection{Allowing all degrees in the inversion}
All varieties in this section are smooth projective over $\C$ and
all Chow groups have rational coefficients. Put
\[
 \mathcal R(X,Y)=\bigoplus_{i\in\Z}
            \mathrm{CH}^{\dim X+i}(X\times Y),\qquad
 \mathcal R(X)=\mathcal R(X,X).
\]
Composition is the usual one, adding degrees $i$. Transposition
reverses composition. It need not preserve degree zero between
different varieties. This is the familiar correspondence calculation
in the orbit category by Tate twist, as in the work of Kontsevich and
Tabuada \cite{TabuadaImg}. Betti realization here acts on total
cohomology, shifting degree by $2i$ for the $i$th component. We use
ordinary Chow symmetry. On the subring of degree zero this agrees
with our previous conventions.

A motive of abelian type is a summand of a finite sum of twists
of motives of abelian varieties, allowing different varieties in
the sum \cite{VialImg,FuVialImg}. In particular it is finite
dimensional in the sense of Kimura \cite{KimuraFive}. The next
calculation makes explicit how to use Kimura's nilpotence theorem
in the total correspondence ring. The bound is convenient for
constructing a polynomial. There is no optimality claim for it.

\begin{lem}[Polynomial inverse in total degree]\label{l:nilimg7}
Suppose $h(X)$ is Kimura finite dimensional. Put $d=\dim X$,
$b_+$ and $b_-$ equal to the sums of its even and odd Betti numbers,
and
\[
 p=(2d+1)b_+,\qquad q=(2d+1)b_-,\qquad
 N=(p+1)(q+1)-1 .
\]
If $u\in\mathcal R(X)$ acts as zero on total Betti cohomology, then
$u^N=0$. If $v\in\mathcal R(X)$ acts invertibly, let $\chi$ be its
Betti characteristic polynomial and set
$B(t)=(1-\chi(t)/\chi(0))/t$. Then
\[
 v^{-1}=B(v)\sum_{a=0}^{N-1}\bigl(1-vB(v)\bigr)^a.
\]
\end{lem}
\begin{proof}
First consider a Kimura decomposition $M=M_+\oplus M_-$ with
respective Betti dimensions $p,q$. The realization of the first
summand is even, and that of the second is odd. Indeed a nonzero
odd component would survive all exterior powers, and a nonzero
even component would survive all symmetric powers of the second
summand. Thus $\bigwedge^{p+1}M_+$ and $\operatorname{Sym}^{q+1}M_-$
have zero realization. Both are Kimura finite dimensional by
stability under tensor products and summands. Their identity
endomorphisms are numerically trivial, hence nilpotent by
\cite[Proposition~7.5]{KimuraFive}, so both objects vanish.

For a Betti-zero endomorphism $a$ of $M_+$ and $p>0$, compose
$1\otimes a^{\otimes p}$ with the antisymmetrizer on $p+1$ factors
and take the categorical trace on the last $p$ factors. Every
permutation with a cycle missing the first position contributes
a factor $\operatorname{Tr}(a^j)=0$ for some $j\ge1$. This follows
by closing each such cycle, with the trace computed after Betti
realization since the endomorphism ring of the unit is $\Q$.
Following the cycle containing the open position composes the
remaining copies of $a$. The $p!$ full cycles all have sign
$(-1)^p$ and each contributes $a^p$ before this sign. The
antisymmetrizer vanishes, so $a^p=0$. The symmetrizer gives the
identical argument without signs for the second summand and exponent
$q$. A zero-dimensional summand is zero by nilpotence of its identity.

Now write a Betti-zero endomorphism of $M$ in blocks as
$F=\left(\begin{smallmatrix}a&b\\c&e\end{smallmatrix}\right)$.
When both dimensions are positive, put
\[
 R(t)=\sum_{i=0}^{p-1}(ta)^i,\qquad
 D(t)=te+t^2cR(t)b,\qquad
 J(t)=\sum_{i=0}^{q-1}D(t)^i .
\]
For every rational $t$ the endomorphism $D(t)$ is Betti-zero on
the odd summand. Hence $D(t)^q=0$ as a polynomial by interpolation.
Eliminating the upper left block gives
\[
 (1-tF)^{-1}=
 \begin{pmatrix}
 R+t^2RbJcR & tRbJ\\
 tJcR & J
 \end{pmatrix}.
\]
Indeed the first diagonal block of $1-tF$ has inverse $R$, and
the resulting second diagonal block is $1-D$ with inverse $J$.
The right side has degree at most
$2p+(p+1)(q-1)=N-1$. Comparing with the formal series
$\sum_{i\ge0} t^iF^i$ proves the bound. When one dimension
vanishes the single-summand calculation already gives it.

Apply this argument to the direct sum of $h(X)(j)$ for
$-d\le j\le d$. The twists preserve parity, giving exactly the
displayed $p,q$. If $u=\sum_i u_i$, every $u_i$ acts by zero
separately, since its shift is distinct. Form the matrix $F$ with
entry $u_{j-k}$ from twist $k$ to twist $j$, using the convention
that the degree is target twist minus source twist. For every
$m\ge1$ the entry of $F^m$ from twist zero to twist $j$ equals
$(u^m)_j$. In fact, any omitted partial product would have degree
outside $[-d,d]$ and would vanish by codimension. This proves the
first claim. Finally $1-vB(v)$ is Betti-zero by Cayley--Hamilton.
Its geometric sum provides the displayed two-sided inverse because
all factors are polynomials in $v$.
\end{proof}

\subsection{A polarization on the ambient motive}
Let $A$ be an abelian variety of dimension $g$. Denote by
$\mathcal B=\mathsf L^*(A\times A)$ its divisor correspondences in
all degrees. This is a unital subalgebra for composition, stable
under transposition, by Kahn's calculus \cite{KahnCL}.
The form used next is allowed to pair degrees of different parity
with different symmetry conventions.

\begin{lem}[A form nondegenerate on graded Hodge subspaces]\label{l:starimg7}
There exists $S\in\mathcal B$ such that
\[
               (x,y)_S=\int_A x\cup S_*y
\]
makes different cohomological degrees orthogonal and restricts
nondegenerately to every graded rational Hodge substructure of
$H^*(A,\Q)$.
\end{lem}
\begin{proof}
Choose a symmetric ample class $L$. Write the Lefschetz decomposition
in degree $i$ as the sum of $L^j P^m$, where $m+2j=i$,
$0\le m\le g$, $0\le j\le g-m$, and
$P^m=\ker(L^{g-m+1}:H^m\to H^{2g-m+2})$.
Define the required map on each summand by
\[
 S_*(L^j x)=(-1)^{m(m-1)/2} L^{g-m-j}x,\qquad x\in P^m .
\]
The output has degree $2g-i$. Two summands of the same input degree
with $j>j'$ have pairing zero, since the exponent on the primitive
class of degree $m'=i-2j'$ is then $g-m'+j-j'>g-m'$.
For $j<j'$ the exponent exceeds $g-m$ on the other primitive
class. On matching summands the pairing is the primitive
polarization with the displayed sign. The Hodge--Riemann relations
\cite{HodgeFive} give positivity after inserting the Weil operator
and complex conjugation, since shifting both Hodge indices by $j$
does not change their difference. Every graded rational Hodge
substructure is closed under these operations after complexification,
which proves nondegeneracy there.

For algebraicity work in the semisimple numerical Lefschetz category
of \cite[Theorems~3--4 and Corollary~4.1]{KahnCL}, inserting Tate
twists for all shifts. The K\"unneth summands and multiplication by
$L$ belong to that category. Kernels and images therefore exist,
and exact faithful Betti realization identifies them with the
subspaces above. The morphism from the direct sum of the primitive
summands with their powers of $L$ to the indicated degree is an
isomorphism, since it is so on Betti realization. Its inverse
followed by the displayed powers with signs constructs the numerical
map. Lifting each homogeneous correspondence by the Lefschetz
section gives $S$ as required.
\end{proof}

The ability to use all degrees temporarily is important. An inverse
computed in the total correspondence ring will first give a
retraction with several components. Only the component of degree
zero is needed at the end.

\begin{thm}[Retraction from an inclusion alone]\label{t:gram7}
Let $X$ have Kimura finite-dimensional motive and let
$j\in\mathrm{CH}^{\dim X}(X\times A)$. The morphism
$j:h(X)\to h(A)$ admits a left inverse if and only if $j_*$ is
injective on Betti cohomology. When this holds, define
\[
 G={}^t j\,S j,\quad r=G^{-1}{}^t j\,S,\quad Q=j r,
 \qquad Q_0=j r_0 ,
\]
where a subscript zero takes the component of degree zero.
The inverse exists in $\mathcal R(X)$, and $r_0j=1$. The following
are equivalent.
\begin{enumerate}
\item Some retraction of $j$ in degree zero gives a Lefschetz projector.
\item $Q\in\mathcal B$.
\item $Q_0\in\mathsf L^g(A\times A)$.
\end{enumerate}
The truth of these tests is independent of the choice of $S$ in
Lemma~\ref{l:starimg7}.
\end{thm}
\begin{proof}
Split injectivity implies injectivity under every realization.
Conversely, the image of an injective $j_*$ is a graded rational
Hodge substructure. For the total Poincar\'e pairing on $X$ we have
\[
 \int_X x\cup G_*y=\int_A j_*x\cup S_*j_*y .
\]
This is the projection formula for transposed correspondences, with
the order of the two inputs preserved. The right side gives a
nondegenerate form by the lemma and injectivity. Thus $G_*$ is
invertible by Poincar\'e duality, and Lemma~\ref{l:nilimg7} supplies
$G^{-1}$. Now $rj=1$ in total degree. Since $j$ has degree zero,
taking degree zero gives $r_0j=1$. It follows that $Q_0$ itself is an
idempotent with the desired inclusion, even though taking degree
zero is generally not multiplicative.

Suppose $p=ju$ with $uj=1$ in degree zero and $p\in\mathcal B$.
Form the correspondence
\[
       D={}^t p\, S p+{}^t(1-p)\,S(1-p).
\]
The pairing it induces is the direct sum of the restrictions of
$(\, ,\,)_S$ to the image and kernel of $p_*$. Both are graded
Hodge substructures, so $D$ acts invertibly. Lemma~\ref{l:nilimg7}
applied to $A$ gives $D^{-1}$ as a polynomial in $D$, hence in
$\mathcal B$. Now $Dj={}^t u\,G$, since $pj=j$. Consequently
\[
             D^{-1}{}^t p\, S
        = D^{-1}{}^t u\,{}^t j\,S=jG^{-1}{}^t j\,S=Q .
\]
This proves the second condition. The second implies the third by
the grading of the divisor algebra. The third gives the first by
taking $r_0$. The first condition does not mention $S$.
\end{proof}

\subsection{A fixed correspondence testing all targets}
The last theorem still asks for membership of a class in the divisor
algebra. This can be converted to vanishing after one fixed geometric
operation on $A^2$. The operation uses the image projector in the
construction of Theorem~6.2~\cite{series3}. There the kernel projector
on the source was needed to compute relations.

\begin{prop}[Universal divisor projection]\label{p:divimg7}
Let $Y$ be an abelian variety of dimension $n$ over $\C$. For each
$0\le c\le n$ there is an idempotent
$\mathcal E_{Y,c}\in\mathsf L^n(Y\times Y)$ given by weight-zero
divisor correspondences, acting on $\mathrm{CH}^c(Y)$ with image
exactly $\mathsf L^c(Y)$. Its construction uses only numerical
divisor data on powers of $Y$ and their symmetric lifts.
\end{prop}
\begin{proof}
The same splitting is proved independently over any field in
Lemma~\ref{r19:projsplit} below. Here we use
Theorem~6.2~\cite{series3} with $d=n-c$ and trivial Galois
action. Take a basis $x_i$ of the weight-zero space
$\mathsf L^c_{(0)}(Y)$. For $\delta(y,y')=y'-y$ the row
$T=(\delta^*x_i)_i$ acts from copies of $\mathrm{CH}_0(Y)$ by
$\sum_i z_i*x_i$. The image is the entire divisor algebra in
codimension $c$ by Theorem~3.2~\cite{series3} and
Lemma~5.1~\cite{series3}, since over $\C$ the transferred and ordinary
divisor algebras coincide. The proof of
Theorem~6.2~\cite{series3} gives a column $U$ of complementary
degree satisfying $TUT=T$ in Chow. It uses the numerical perfect
pairing and the multiplicative section for weight-zero Lefschetz
correspondences. Set $\mathcal E_{Y,c}=TU$, now acting on the
target. The identity gives $(TU)^2=TU$ and places its image between
$\operatorname{im}T$ and itself. All these operations are on
symmetric lifts of numerical divisor polynomials.
\end{proof}

Thus on $Y=A^2$ a single choice $\mathcal E=\mathcal E_{Y,g}$
works for all inclusions. Write
$\mathcal C=\Delta_Y-\mathcal E$. The distinction between
composition on $A$ and the action of $\mathcal C$ on cycles on
$A^2$ is essential. The following test uses no knowledge of
$ I\cap B$ and no choice of a candidate retraction.

\begin{cor}[Incidence test for rational maps]\label{c:incidence7}
Let $f:A\dashrightarrow X$ be dominant with $X$ smooth projective
of dimension $d$ and $h(X)$ of abelian type. Put
$j={}^t[\Gamma_f]$, the transpose of its closed graph, and form
$G=[\Gamma_f] S\,{}^t[\Gamma_f]$. First test injectivity of the
graph pullback on Betti cohomology. If this fails the graph does
not split. Otherwise let $P_G$ be the inverse polynomial from
Lemma~\ref{l:nilimg7}. A Lefschetz projector with this inclusion
exists if and only if
\begin{equation}\label{eq:incidence7}
 \mathcal C_*\bigl[
 {}^t[\Gamma_f]\,P_G(G)\,[\Gamma_f]\, S
                   \bigr]_0=0\quad\text{in }\mathrm{CH}^g(A^2).
\end{equation}
For a prescribed degree-zero retraction $u$ the corresponding test
is $\mathcal C_*({}^t[\Gamma_f]u)=0$. For the normalization using
$T=f_*L^{g-d}f^*$ one first tests Betti invertibility of $T$ and
then substitutes $u=P_T(T)f_*L^{g-d}$ if that test succeeds.
\end{cor}
\begin{proof}
Apply Theorem~\ref{t:gram7} to this $j$. Its $Q_0$ is the degree-zero
component inside the action in \eqref{eq:incidence7}. By
Proposition~\ref{p:divimg7} a cycle of this codimension is in the
divisor algebra exactly when $\mathcal E_*$ fixes it. This proves
both vanishing tests. For the last assertion Lemma~\ref{l:nilimg7}
applies to $T$ as well. Its inverse polynomial stays in degree zero
because $T$ has degree zero. Conversely invertibility implies Betti
invertibility, and the proposed $u$ then satisfies $uj=1$.
\end{proof}

The input to the vanishing test consists of intersections and
pushforwards of the graph, fixed divisors and rational coefficients
computed in Betti realization. Its output is a rational equivalence
to be proved. In particular this criterion supplies no general
decision algorithm for rational equivalence. In one family the
required membership can be verified before doing the inversion.

\begin{cor}[Finite quotients after an abelian fibration]\label{c:quotimg7}
Let $a:A\to B_0$ be a surjective homomorphism of abelian varieties
and let $\pi:B_0\to X$ be the quotient by a finite group $F$ of
automorphisms acting faithfully. Assume $X$ smooth projective,
$\dim X=d$. For $f=\pi a$ and each ample $L$ on $A$, the normalized
projector $f^*(f_* L^{g-d} f^*)^{-1} f_* L^{g-d}$ is Lefschetz.
\end{cor}
\begin{proof}
Since $f$ is surjective the degree $m$ of $L^{g-d}$ on its generic
fiber is positive. The projection formula for the morphism gives
$f_* L^{g-d}f^*=m\Delta_X$ as correspondences, by intersecting
the two graphs on their common $A$ coordinate and pushing along
$(f,f)$. The graph composition $\pi^*\pi_*$ on $B_0$ has cycle
$\sum_{\sigma\in F}[\Gamma_\sigma]$. Indeed it is supported on
$B_0\times_X B_0$, finite over $B_0$, and has these multiplicities
on the dense open with free action. The boundary has dimension
less than $d$ and contributes no component of dimension $d$.
Each automorphism of $B_0$ is a translation followed by a
homomorphism by rigidity \cite{MilneKAV}. Its graph is the fiber
of $(x,y)\mapsto y-h(x)$ over a point for a homomorphism $h$.
This difference map is smooth and point classes belong to the
divisor algebra by \cite[Theorem~2]{KahnCL}. The same argument
applies to $a$ and then to its graph transpose. Multiplication by
$L^{g-d}$ uses the diagonal and divisors. Kahn's closure under
composition now puts
\[
 m^{-1} a^*\Big(\sum_{\sigma\in F}[\Gamma_\sigma]\Big)a_*L^{g-d}
\]
in the divisor algebra, as claimed.
\end{proof}

For example take $B_0=E\times E'$ for complex elliptic curves and
let the involution be $(x,y)\mapsto(x+b,-y)$ for $b\ne0$ of order
two. It acts freely, giving a smooth quotient. The invariant first
cohomology contains $H^1(E)$ by translation invariance and descends
by the averaging formula above. Thus this example has odd cohomology
and lies outside the case of sums of Tate motives.

\subsection{The obstruction for an arbitrary smooth projective target}
There is a way to remove the finite-dimensionality hypothesis from
the \emph{test} for splitting. An isomorphism on realization can
miss a summand of the source motive with zero realization. We
construct this summand by a polynomial and isolate the one extra
Chow equality it costs. The only nilpotence theorem needed to
construct it is on the ambient abelian variety.

\begin{thm}[An explicit summand with zero realization]\label{t:phantom7}
Let $X$ be any smooth projective complex variety and
$j:h(X)\to h(A)$ any degree-zero correspondence into the motive
of a complex abelian variety. Suppose $j_*$ is injective on Betti
cohomology. Form $G={}^t j S j$ as in Theorem~\ref{t:gram7}, let
$\chi$ be its characteristic polynomial on total Betti cohomology
and put
\[
 B(t)=\frac{1-\chi(t)/\chi(0)}{t},\qquad
 u=\big[B(G){}^t j S\big]_0,\qquad T=u j .
\]
Let $N$ be the bound of Lemma~\ref{l:nilimg7} computed for $A$.
Define
\[
 e(t)=t^{N+1}\sum_{i=0}^{N-1}\binom{N+i}{i}(1-t)^i,
 \qquad E=e(T),\qquad Z=1-E.
\]
Then $E,Z$ are complementary Chow projectors. The summand $E$
embeds as a split subobject of $h(A)$ by $jE$, and $Z$ has zero
Betti realization. The following conditions are equivalent.
\begin{enumerate}
\item The prescribed $j$ has a left inverse in degree zero.
\item $Z=0$ in $\mathrm{CH}^{\dim X}(X\times X)$.
\item $h(X)$ has no nonzero direct summand with zero Betti realization.
\item $h(X)$ is Kimura finite dimensional.
\end{enumerate}
In particular the vanishing of $Z$ is independent of $S$ and,
among Betti-injective choices, of $j$. For this arbitrary $X$,
existence of a Lefschetz projector with inclusion $j$ is equivalent
to $Z=0$ together with the divisor test of Theorem~\ref{t:gram7}.
\end{thm}
\begin{proof}
The Poincar\'e pairing argument in Theorem~\ref{t:gram7} uses
only injectivity on Betti cohomology and the ambient polarization
to prove invertibility of $G_*$. In particular $\chi(0)\ne0$.
Cayley--Hamilton gives $B(G)_*G_*=1$. Hence the composite
$B(G){}^t j S j$ has realization the identity. Since the different
degree shifts act into different graded pieces, its degree-zero
component also acts as the identity. This says $T_*=1$.

Work now with degree-zero correspondences. Put $F=ju$ on $h(A)$.
Then $F_*^2=j_*T_*u_*=F_*$. The endomorphism $F(1-F)$ of the
ambient motive has zero realization, so Lemma~\ref{l:nilimg7} on
$A$ gives $F^N(1-F)^N=0$. Multiplication on the left by $u$
and on the right by $j$, using $Fj=jT$, gives
\[
                   T^{N+1}(1-T)^N=0 .
\]
This step avoids any assumption about nilpotence on $X$.

The identity $(1-z)^{-N-1}=\sum_{i\ge0}\binom{N+i}{i}z^i$
in the formal power series ring shows $e(t)\equiv1$ modulo
$(1-t)^N$ by putting $z=1-t$ and truncating. Also $t^{N+1}$
divides $e(t)$. The two moduli are relatively prime, so their
product divides $e(t)^2-e(t)$. Evaluation at $T$ proves
idempotence. The value $e(1)=1$ shows that $Z_*=0$.
Writing $a(t)=e(t)/t$, the row $E a(T)u$ satisfies
\[
                E a(T)u\,j E=E a(T)T E=E .
\]
It is a left inverse with values in the summand defined by $E$.

Thus (2) implies (1). A split subobject of the Kimura finite
dimensional motive $h(A)$ is Kimura finite dimensional
\cite{KimuraFive}, proving (1) implies (4). Under (4) the
idempotent of any summand with zero realization is nilpotent by
Lemma~\ref{l:nilimg7} applied now to $X$. A nilpotent idempotent
vanishes, proving (3). Condition (3)
applied to $Z$ proves (2). Once these tests succeed we have (4),
so the polynomial inverse and the membership equivalence in
Theorem~\ref{t:gram7} apply. Conversely a Lefschetz projector
with the specified inclusion already supplies (1), and the same
theorem gives the membership test.
\end{proof}

For a dominant rational map to a smooth projective $X$ take the
transpose graph as $j$. Failure of Betti injectivity rules out a
splitting. Otherwise compute $Z$ with the Betti data of $X$ and
the nilpotence bound of $A$. If $Z$ vanishes, use
\eqref{eq:incidence7} for the remaining test. Both identities
are explicit polynomial equalities of cycles modulo rational
equivalence. The construction does not assert the existence of
a nonzero summand invisible to Betti cohomology. Nor does it
establish its vanishing for every dominant rational map.

\section{Independent coordinates for all Chow projectors}\label{s:idem7}
The span of a family of differences need not determine its individual
members. We now give actual coordinates for every Chow idempotent on
an abelian variety. In the special fiber of Theorem~\ref{AB} they
distinguish the independent choice of a retraction from the symmetry
constraint on a graph. The parameters are Chow groups themselves.
This is a classification relative to those groups, without a claim
that one knows bases for them.

\subsection{Two free parameters over a numerical point}
Return to $R,B,I$ of Section~\ref{s:projfive}. In this subsection
write $e$ for the distinguished lift of a numerical idempotent
$\bar e\in R_{\rm num}$, using O'Sullivan's section
\cite{OSulVII} on all numerical correspondences. In particular the
choice makes sense without Lefschetz membership. We use ordinary
block decomposition by complementary idempotents, as in
Proposition~\ref{p:offfive}, in coordinates adapted to image and
kernel separately.

\begin{thm}[Two graph coordinates]\label{t:idemimg7}
Every idempotent lifting $\bar e$ has a unique expression
\[
 p=
 \begin{pmatrix}e\\u\end{pmatrix}
 (e+vu)^{-1}
 \begin{pmatrix}e&v\end{pmatrix},
 \qquad u\in(1-e)Ie,\quad v\in eI(1-e).
\]
Every pair is allowed. Fixing $u$ fixes precisely the image, and
fixing $v$ fixes precisely the kernel. Membership of $p$ in $B$
is equivalent to $\bar e\in\bar B$ and $u,v\in B$. For the
existence of a Lefschetz retraction onto the given image, when
$\bar e\in\bar B$, it suffices and is necessary that $u\in B$.
\end{thm}
\begin{proof}
The corner inverse exists by nilpotence of $vu$. Multiplication of
the row and column gives $e+vu$, so the expression defines an
idempotent reducing to $\bar e$. Conversely write a lift as
$p=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$.
The element $a=epe$ is invertible in the corner by nilpotence
of $a-e$. The isomorphism in the proof of
Theorem~\ref{t:viiiimage} gives $pe\,a^{-1}ep=p$.
Indeed $ep$ and $pe$ compose to $a$ and to $pep$, each a unit
in its corner. Hence $d=ca^{-1}b$. Put $u=ca^{-1}$ and
$v=a^{-1}b$. Then $p$ factors as the stated column, followed in
matrix order by $a$ and the stated row. From $a^2+bc=a$ one gets
$e+vu=a^{-1}$. The formulas recover both parameters uniquely.

The image is the graph of $u$ and the kernel is the graph of $-v$
over the complementary summand. Explicitly the column has left
inverse projection to the first coordinate, and the kernel of the
row is the column $(-v,1-e)^{\mathsf t}$ with left inverse
projection to the second coordinate. Thus these graphs recover
their defining maps. If $p\in B$ then $\bar e\in\bar B$, and the
distinguished lift $e$ belongs to $B$. The formulas for $u,v$ use
only compositions and a finite geometric series, proving necessity.
The displayed formula proves sufficiency. For the last assertion
$pe\,a^{-1}$ has column $u$ below $e$ and second column zero.
The criterion of Theorem~\ref{t:viiiimage} therefore tests precisely
$u$, even if a candidate retraction changes the numerical kernel.
\end{proof}

Taken over every numerical idempotent the charts are disjoint and
exhaust all idempotents. To specify the base explicitly, decompose the
ordinary numerical motive as $\bigoplus_j T_j^{n_j}$ for pairwise
nonisomorphic simples, as in Proposition~\ref{p:multfive}. In each
right vector space $\operatorname{End}(T_j)^{n_j}$ choose any ordered
pair of complementary subspaces. Projection onto the first along the
second specifies the corresponding numerical matrix uniquely, and
every idempotent matrix occurs by taking its image and kernel.
Semisimplicity \cite{JannsenFive} gives the indicated product of
matrix rings. This includes the whole threefold case even when the
numerical summand has non-Tate constituents.

\subsection{The individual lifts of a Tate projector}
For $d=g$ let $e_i=L^i$, now denoting by $e$ their list as in
Proposition~\ref{p:cubefive}. In this setting we can eliminate corner
notation altogether. Use $D_L=\deg L^g$ and allow
$x_i,y_i\in e_i+K_B^i(A)$, with $x_0=y_0=1$. Put
\[
 P(x,y)=D_L^{-1}\sum_{i=0}^g y_{g-i}\times x_i,\qquad
 q=P(e,e).
\]
The ample class $L$ need not be symmetric for this calculation.

\begin{thm}[The entire idempotent fiber]\label{t:lists7}
All Chow idempotents of Betti class $\operatorname{cl}(q)$ are
parametrized bijectively by the two independent lists $(x,y)$ above,
via $P(x,y)$. Their product and transpose are
\[
 P(x,y)P(u,v)=P(x,v),\qquad {}^tP(x,y)=P(y,x).
\]
The image depends exactly on $x$, the kernel exactly on $y$,
and the self-transpose idempotents are precisely $P(x,x)$.
Membership in the divisor algebra is equivalent to membership of all
entries of both lists.
\end{thm}
\begin{proof}
For two normalized lists the only intermediate degree pairings in
a composition are $\deg(y_{g-i}u_i)=D_L$. This proves the product
formula, and transposition follows by reindexing. Moreover
$P(x,y)_*L^i=x_i$ and $({}^tP(x,y))_*L^i=y_i$, giving injectivity.

For surjectivity take such an idempotent $p$ and put $x_i=p_*L^i$,
$y_i=({}^t p)_*L^i$. These are normalized by the specified Betti
action. We have $qpq=q$ because this equality holds on Betti
realization and that realization is faithful on the endomorphisms of
the image of $q$, a direct sum of Tate lines. More explicitly,
the endomorphisms between distinct lines vanish and the diagonal
entries are scalars. Now $pqp$ is idempotent by $qpq=q$ and
$p-pqp$ is an idempotent in $I$. By Kimura's nilpotence it is
zero. Expanding $pqp$ gives exactly $P(x,y)$ by the projection
formula. The multiplication law and injectivity identify equal
images by the two equations for equality of split subobjects in
Section~\ref{s:viiitest}. Transposing proves the kernel statement.
Finally a Lefschetz correspondence and its transpose preserve divisor
polynomials by \cite{KahnCL}, proving necessity on both lists.
Sufficiency follows from the external product formula.
\end{proof}

For a threefold we can write out the three positive codimensions and separate the parameters from their relations.

\begin{cor}[Threefold parameters]\label{c:threeimg7}
For $g=d=3$ let
\[
 \mathcal V=\operatorname{Pic}^0(A)_\Q\oplus K_B^2(A)
                          \oplus\mathrm{CH}_0(A)^0_\Q .
\]
Translation by the base list identifies the idempotent fiber with
$\mathcal V\times\mathcal V$ and its self-transpose part with
$\mathcal V$. For the full fiber the only divisor tests are on
the two codimension-two entries. Modulo algebraic equivalence the
parameters of the full fiber are two independent copies of
$\operatorname{Griff}^2(A)_\Q$, with one diagonal copy for the
self-transpose part.
\end{cor}
\begin{proof}
The three homogeneous kernels are the indicated groups by the
description of $\operatorname{Pic}^0$ and the degree map on
zero-cycles. All divisor and zero-cycle entries are Lefschetz,
the latter by Kahn's theorem \cite[Theorem~2]{KahnCL}. Modulo
algebraic equivalence both outside kernels disappear, since on a
connected smooth projective variety points are algebraically
equivalent. Every remaining class lifts by definition of the
Griffiths group. To see that no idempotents of the quotient are
missed, apply the proof of Theorem~\ref{t:lists7} in the quotient.
The image of $q$ still has faithful endomorphism realization. A
homologically trivial correspondence in the quotient lifts to a
homologically trivial Chow class, so it is nilpotent there too.
The same recovery formulas then give the asserted bijections.
\end{proof}

In particular a normalized graph to $\mathbb P^g$ in this fiber must
be on the diagonal. The converse for a specified list requires
realizing its entries by the pullbacks of a single rational map.
The two-coordinate theorem by itself only asserts the existence of
an actual Chow projector for every pair.

\section{Specialization of Lefschetz splittings}\label{s:family7}
An obstruction exhibited on a single fiber can rule out the existence
of a Lefschetz splitting very generally. This provides a geometric
test in families even when evaluating the operator in
\eqref{eq:incidence7} directly at a very general point is difficult.
The principle combines the spread of cycle relations with
specialization. We use the method of Mumford and Voisin for rational
equivalence \cite{MumfordFive,VoisinFive} and the general method of
Gabber described by Reichstein and Scavia \cite{RigidityImg}. We give
the argument to include varying retractions and varying divisor
classes, both of which are existential data.

\subsection{Simultaneous equations on cycles}
Fix a smooth irreducible quasi-projective base $D$ over $\C$ and
finitely many smooth projective families over $D$. On their relative
products allow specified Chow classes on the total spaces, with
fiber restriction by refined pullback. Consider a finite system of
equalities in the Chow rings of the fibers. Start with the specified
classes and finitely many unknown cycle classes of prescribed
codimensions. Allow addition, rational scalar multiplication,
intersection, pullback and proper pushforward along projections,
permutations of factors and diagonals. Thus identities between
compositions of correspondences are allowed.

\begin{lem}[Solvability locus]\label{l:spreadimg7}
The locus in $D(\C)$ on which there is a simultaneous solution is
a countable union of Zariski closed subsets. This remains true for a
countable disjunction of such systems. The closed subsets can all be
defined over one countable algebraically closed subfield containing
fields of definition of the data.
\end{lem}
\begin{proof}
Choose such a subfield $k\subset\C$ by taking the algebraic closure
inside $\C$ of the field generated over $\Q$ by the coefficients of
the defining equations, cycles and maps. There are only countably
many irreducible closed subvarieties of the resulting base over $k$,
since their ideals have finite generating lists on finitely many
affine charts.

Suppose a solution exists at a complex point $t$. Its image on the
$k$-model of the base is the generic point of an irreducible
subvariety $Z$ defined over $k$. Regard $k(Z)$ as embedded in
$\C$ by this point. The prescribed fiber classes at $t$ are base
changes of the restrictions to $k(Z)$, obtained by restricting first
over the smooth open of $Z$. This follows from functoriality of
pullback between smooth varieties, followed by the direct limit over
opens. The unknown cycles and all equalities descend to a finitely
generated extension $F/k(Z)$ inside $\C$. Indeed there are finitely
many components to define, and rational equivalences after clearing
denominators are witnessed by finite sums of divisors of rational
functions. Enlarging the field to define each witness realizes all
equalities at once. Equivalently one uses the direct limit of the
Chow groups over finitely generated intermediate fields.

Take an integral model of $F$ proper and dominant over $Z$, by
taking the closure in a relative projective space of a projective
model over $k(Z)$. Denote it by $Y$. On a nonempty smooth open of
$Y$ the unknown cycles spread by closure, and the equations hold
after further shrinking by localization. The operations in the
equations commute with restriction to opens and with passage to the
generic fiber. We may base change this open and its equations to
$\C$. The model stays integral since $k$ is algebraically closed.
Write $V\subset Y_\C$ for the resulting smooth open. Properness and
dominance give surjectivity onto $Z_\C$.

Given a closed point of $Z_\C$, choose a closed point $y$ above
it. On $V$ the equations restrict to points by refined pullback.
For $y$ outside $V$ take an integral curve through $y$ meeting $V$.
For instance, on an affine neighborhood take a finite Noether
normalization and a line through the image of $y$ not contained in
the image of the closed complement of $V$. The latter image is
closed of smaller dimension. A component of the preimage through
$y$ has dimension at least one by the number of equations cutting
out the line and at most one by finiteness. Hence it dominates the
line. If $Y$ has dimension zero there is no point outside $V$.
Normalize the curve and take the discrete valuation ring at a
point over $y$. The generic point maps to $V$, so the equations
pull back there, using the smooth open of the normalized curve over
$V$ and functoriality of intersection on smooth varieties.

Specialize all these unknown classes over this discrete valuation
ring. The families are smooth projective over it. Specialization
is compatible with intersection products, proper projection,
smooth pullback and diagonal intersection
\cite[Chapters~6 and 20]{FultonFive}. Concretely one closes a
generic cycle and intersects with the special fiber. Changing the
closure adds a cycle on the special fiber whose self-intersection
contribution is zero because its normal line is trivial. The same
compatibility of refined pullbacks shows that the prescribed
classes specialize to their prescribed values. Thus every equation
holds at the closed point, also when the original model $Y$ was
singular at $y$. We have proved that all of $Z_\C$ belongs to the
locus. Taking the union over the countable set of such $Z$ gives
the result, and a countable disjunction preserves it.
\end{proof}

In a family we must control which of these relations survive specialization.

\begin{thm}[Three specialization tests]\label{t:familyimg7}
Let $\mathcal A\to D$ be an abelian scheme of relative dimension $g$
and $\mathcal X\to D$ a smooth projective family of relative
dimension $d$. In each of the following questions the affirmative
locus is a countable union of closed subsets of $D$.
\begin{enumerate}
\item Is a given relative degree-zero endomorphism of $h(A_t)$ an
idempotent in the divisor algebra?
\item Does a given relative correspondence $j_t:h(X_t)\to h(A_t)$
admit a retraction whose projector is in the divisor algebra?
\item Does $h(X_t)$ admit any split inclusion in $h(A_t)$ with
projector in the divisor algebra?
\end{enumerate}
Consequently a negative answer on any one fiber implies a negative
answer very generally. An affirmative answer at a point generic over
a countable field of definition implies an affirmative answer on all
fibers.
\end{thm}
\begin{proof}
Express a requested divisor polynomial on $A_t^2$ as
$\sum_{\nu=1}^m\prod_{i=1}^g D_{\nu i}$ with unknown rational
divisors. Coefficients are absorbed in one factor for $g>0$.
For $g=0$ allow a rational scalar directly. For fixed $m$ the first
question imposes equality to the given correspondence and its square.
For the second introduce an unknown row $r$ of degree zero, impose
$rj_t=\Delta_{X_t}$ and identify $j_t r$ with the polynomial.
For the third allow the column to vary too. Relative diagonal
classes give the constants. All systems are of the kind in
Lemma~\ref{l:spreadimg7}, and the union over $m$ is countable.
The conclusions follow from irreducibility and the description over
the countable field in the proof of that lemma.
\end{proof}

For rational maps this statement assumes the given class restricts to
the intended graph class on each fiber under discussion. It applies,
for example, on a smooth stratum carrying a flat family of graph
closures with those fibers. A degeneration of a graph can acquire
additional components. One must retain their cycle contributions
when applying the specialization test to that degeneration.

\begin{proof}[Proof of Theorem~\ref{AE}]
Necessity of Betti injectivity follows by realization.
Under injectivity Theorem~\ref{t:phantom7} proves the first assertion
and reduces the second to the equivalence of the first and third tests
of Theorem~\ref{t:gram7}. The projection of
Proposition~\ref{p:divimg7} expresses the membership test as a
Chow equality, and Corollary~\ref{c:incidence7} specializes it to
the graph inclusion.
\end{proof}

\section{A degree estimate for curves under multiplication}\label{s:jets7}
The gap between polynomial density in Theorem~\ref{t:sixdense}
and realization by one graph concerns positivity. We first bound
the cost of imposing a curve on a linear system. All varieties
in this section are over $\C$. Let $A$ be an abelian threefold,
$H$ a fixed symmetric very ample integral divisor, and $C\subset A$
an integral curve generating $A$ up to translation. Thus $C-C$
generates $A$ as an algebraic group. Let $h:X\to A$ be its
normalization map and write $C_m=[m]C$ with reduced structure,
$m$ a positive integer. Constants in estimates may depend on
$C,A,H$, but are independent of $m$.

\subsection{Differentiation in the direction of a curve}
Multiplicity estimates on groups often combine translation,
differentiation and degree bounds. For the setting of interpolation
on finite subsets see Fischler and Nakamaye \cite{FishSeven}.
Here the moving direction comes from the tangent to $X$ and
the exceptional case will be a surface swept out by translates
of the curve.

\begin{lem}[Two derivatives with bounded contact order]\label{l:jetseven}
If an integral divisor $S$ contains $C_m$ and is smooth at its
generic point along $C_m$, then $m\le c\, (H^2\cdot S)$ for a
constant $c$ independent of $S,m$.
\end{lem}
\begin{proof}
Put $a=H^2\cdot S$. The invariant one-forms restrict injectively
to $X$. Indeed the homomorphism from its Jacobian onto $A$ induced
by $h$ is surjective by generation, and pullback of one-forms is
injective under a surjective homomorphism in characteristic zero.
Here we use the usual identification of differentials under the
Abel map \cite{MilneJacSeven}. Equivalently one may pull a vanishing
form back along a dominant sum of sufficiently many copies of
$h(x)-h(y)$, where the pullback is a sum of zero forms. The latter
dominance follows because the successive proper images are closed,
irreducible and increasing, and equality in dimension forces stability
under addition by $C-C$. In particular $b=\deg K_X>0$.

On $A\times X$ consider the directions along which
$u-mh(x)$ is constant, using $u$ for the first coordinate.
They form a regular line subbundle of the tangent bundle, obtained
by transporting the vertical directions by the automorphism
$(v,x)\mapsto(v+mh(x),x)$. Write $D$ for differentiation along a
local nonvanishing generator. If $f$ is a local equation of $S$,
the successive conditions
\[
 f=Df=\cdots=D^j f=0
\]
are intrinsic. On any reduced subvariety where the previous
conditions hold, $D^j f$ defines a section of the restriction of
$\mathcal O_A(S)\boxtimes K_X^j$. Changing the equation multiplies
the leading term by a unit, and changing the vector field multiplies
it by the $j$th power of its change of parameter. All other terms
have lower derivatives. Every condition holds on the graph
$\Gamma=\{(mh(x),x)\}$.

On $S\times X$, the first derivative over a smooth point $u$ is
the pullback of the nonzero invariant conormal at $u$, multiplied
by $m$ after translation to the origin. It has exactly $b$ zeros
with multiplicities. Choose a component $Q$ of the first derivative
divisor containing $\Gamma$. It dominates $S$ because it meets
the smooth locus there and the fibers there are finite. Its
multiplicity $e$ is at most $b$, as seen on the generic fiber.
The other components, including any above the singular locus,
will only contribute nonnegative intersection terms.

Suppose first that the direction is tangent to $Q$ at its general
point. Under $(u,x)\mapsto u-mh(x)$ the image of $Q$ has dimension
at most one by the differential criterion in characteristic zero.
Its dimension is at least one because the fibers in the ambient
product have dimension one. Denote the image by $B$. The inverse
image of $B$ is irreducible of dimension two, hence equals $Q$.
Thus $S=B+C_m$ and $B\times X\to S$ has generic degree at most $b$.
Average a positive representative of $H$ over translations.
On the product of the normalizations the pullback of its square has
density twice the Gram determinant of the two tangent vectors.
If $v$ is the derivative from $B$, this determinant is
$m^2\|v\wedge h'(x)\|^2$ in local complex coordinates with the
associated area convention. Integrating the squared wedge over
$X$ defines a positive definite Hermitian form in $v$. A nonzero
null vector would be parallel to every nonzero tangent of $h$,
contrary to injectivity on invariant forms. By compactness of
the unit sphere the integral is bounded below by a fixed positive
multiple of $\|v\|^2$. Integration over the normalization of $B$
and the degree formula give
\[
 ba\ \ge\ \deg(B\times X\to S)\,a
       \ \ge\ c_0 m^2(H\cdot B)\ \ge\ c_0 m^2
\]
for $c_0>0$. This is more than needed.

Otherwise work at a general smooth point of $Q$ over the smooth
part of $S$. Use local analytic coordinates with first two
coordinates $f,y$ defining $Q$. We have $Df=fU+y^e V$ with $V$
a unit. Nontangency means $Dy$ is a unit at this point. Along an
integral curve of $D$ through the point, $y$ has order one.
Multiplying the differential equation for $f$ by the integrating
factor for $U$ gives order $e+1$ for $f$. Hence on $Q$ derivatives
through order $e$ vanish identically and the $(e+1)$st cuts a
proper divisor containing $\Gamma$.

Suppress all pullbacks. An effective divisor on an abelian variety
is nef by translation against any given curve. Both $S$ and $K_X$
therefore pull back to nef classes. Bounding the degree on $Q$
by that on the full first derivative divisor gives the following
inequality. Indeed, if $F_1$ denotes that divisor, $F_1-e[Q]$ is
an effective cycle. Intersecting it with $H$ and $S+(e+1)K_X$
gives a nonnegative degree even if $Q$ is not Cartier. Since
$e\ge 1$, we obtain
\[
 m^2(H\cdot C)=H\cdot\Gamma
 \ \le\ H(S+(e+1)K_X)(S+K_X)[S\times X]
       =(e+2)b\,(H\cdot S^2).
\]
The equality at left uses the graph over $X$, so it includes any
degree of $X\to C_m$. By the Hodge index theorem on the hyperplane
surface, $(H\cdot S^2)H^3\le a^2$. Together with $e\le b$ this
proves the estimate.
\end{proof}

\subsection{A residual linear system}
We next turn this lower bound into a pair of equations meeting
transversally at the generic point of $C_m$. The residual scheme
will contribute the desired class with a minus sign. We use the
classical linkage sequence of Peskine and Szpiro, in the duality
form used in \cite{LinkSeven,ResidualSeven}.

\begin{lem}[Residual cost]\label{l:costseven}
There exists an ideal $\mathcal J_m$ on $A$ generated after twisting
by $k_m H$ with $k_m=O(m)$, whose zero scheme has codimension at
least two. On its blowup with exceptional divisor $E$ and map $\pi$,
\[
 -\pi_*E^2=S_m\,b_m H-[C_m],\qquad
 H^2\cdot S_m=O(m),\quad 0<b_m=O(m),
\]
where $S_m$ is an effective integral divisor.
\end{lem}
\begin{proof}
The degree of $C_m$ is at most $m^2(H\cdot C)$. The restriction
of $tH$ to its normalization has at most $1+t m^2(H\cdot C)$
sections. Since $h^0(A,tH)$ grows with leading term $H^3t^3/6$,
a nonzero section vanishing on $C_m$ exists with $t=O(m)$.
Choose a smooth divisor at infinity in $|H|$ avoiding the generic
point of $C_m$ and write the section as a rational function with
poles bounded by $t$ times that divisor. Invariant vector fields
differentiate such functions at a cost of one additional pole order
per step. At the generic point the vanishing order along $C_m$ is
$O(t)$, since at a general smooth point of the curve we may cut
by two general hyperplanes through the point and bound the local
intersection by $tH^3$.

If this order is $j$, apply $j-1$ derivatives so that the result
vanishes simply along the curve. This is possible by differentiating
the first nonzero homogeneous term in the two normal parameters,
since invariant vector fields span the tangent bundle and the
characteristic is zero. Clearing poles gives a divisor of class
$aH$, $a=O(m)$, with just one component $S=S_m$ through the generic
point, of multiplicity one and smooth there. The previous lemma
gives $H^2\cdot S\gg m$.

For a large fixed integer $B$ put $t'=Bm$. At least
$\binom{t'+3}3-\binom{t'-d_S+3}3$ sections of $t'H$ are independent
on $S$, where $d_S=H^2\cdot S$ and $t'\ge d_S$.
Indeed a general linear projection of the embedded $S$ to
$\mathbb P^3$ is birational onto a surface of degree $d_S$.
A general center misses $S$, and the pairs of distinct
points whose joining line meets the center have dimension at most
one, since meeting a fixed line imposes three conditions on the
center and the pair space has dimension four. In ambient dimension
three use the identity. Restrict polynomials on the projected
hypersurface to get the stated difference. For $B$ large this
difference is at least a constant times $B^2m^3$, exceeding
$1+Bm^3(H\cdot C)$. Thus there is an equation $g$ through $C_m$
which does not vanish identically on $S$.

The stabilizer of $C$ is finite since otherwise $C$ is an elliptic
coset. The generic degree $d_m$ of $C\to C_m$ is the size of its
intersection stabilizer $\operatorname{Stab}(C)\cap A[m]$, since
distinct translates of a curve meet in only finitely many points.
Thus $H\cdot C_m=m^2(H\cdot C)/d_m\gg m^2$. The order of $g|_S$
along $C_m$ is bounded by $(t'd_S)/(H\cdot C_m)=O(1)$.
Let $f$ denote the rational function defining the preceding
divisor of class $aH$. For invariant vector fields $v,w$ the operator
\[
                 (vf)w-(wf)v
\]
is tangent to $f=0$. Such directions span the tangent plane at the
generic point in question because $df$ is nonzero. Choose a
direction transverse in $S$ to $C_m$ and apply it to $g$ until
the order on $S$ is one. At each step the order drops by one by
the local parameter rule in characteristic zero. Each step adds at
most $a+2$ to the pole bound with the same divisor at infinity.
After clearing poles, the resulting divisor $G$ of class $b_mH$,
$b_m=O(m)$, meets $S$ properly and with multiplicity one along $C_m$.

Put $Y=S\cap G$ and define the residual ideal
$\mathcal I_R=\mathcal I_Y:\mathcal I_{C_m}$. The linkage sequence is
\[
 0\to\mathcal I_Y\to\mathcal I_R\to
 \omega_{C_m}\otimes\mathcal O_{C_m}(-S-G)\to0 .
\]
Indeed the quotient is
$\mathcal H om_Y(\mathcal O_{C_m},\mathcal O_Y)$, and duality for
the finite closed immersion identifies the Hom into $\omega_Y$
with $\omega_{C_m}$. Here $Y$ is Gorenstein by complete intersection,
$\omega_A$ is trivial and the integral curve is Cohen--Macaulay.
Take $k_m=a+b_m+4$ and $N=k_m H-S-G$. This is ample since $aH-S$
is effective and nef. The twisted Koszul sequence for $Y$ has
left term $\mathcal O_A(N)$ and middle terms for $N+G,N+S$.
All three are ample, so Kodaira vanishing gives
$H^1(\mathcal I_Y(k_m H))=0$. Hence sections of
$\omega_{C_m}(N)$ lift. They include a section nonzero at the
generic point, since by duality $H^1(\omega_{C_m}(N))=0$ and
Riemann--Roch gives $h^0=p_a(C_m)-1+\deg N|_{C_m}>0$.
The normalization has positive genus since abelian varieties
contain no rational curves.

Both $k_mH-G$ and $k_mH-S$
are generated, since each is the sum of a nef class and at least
$4H$ with $H$ very ample. For instance regularity with respect to
$H$ follows by Kodaira vanishing for the three successive negative twists by $H$,
since they remain ample. Let $\mathcal J_m$ be the
ideal generated by the twisted global sections of $\mathcal I_R$
after untwisting. It contains $\mathcal I_Y$, agrees with it
generically on each component other than $C_m$, and is the unit
ideal at the generic point of $C_m$ by the lifted section.
Consequently its codimension-two Segre component is
$[Y]-[C_m]$. Indeed at the remaining generic points it is a regular
sequence of length two with its full scheme multiplicity, so
the projective normal bundle formula computes $-\pi_*E^2$ there.
More explicitly, remove the intersections of distinct components
and the closed subsets where the stated generic ideal equalities
fail. They form a finite set. On its complement the normal bundle
calculation on the residual and the unit ideal on $C_m$ give the
claimed identity. Localization extends it over the removed set,
whose $\mathrm{CH}_1$ vanishes.
This proves the claim, including the case of residual multiplicities.
\end{proof}

\section{Realization of a whole normalized list on a threefold}\label{s:single7}
We retain $A/\C$ of dimension three and a very ample class $L$,
which need not be symmetric. In this section take the preceding
$H$ to be $L+[-1]^*L$, and put $h_0=H/2$. Thus $h_0$ and $L$
have the same Betti class. We allow rational divisor classes and
always clear denominators before taking a linear system. Our goal
is to choose the successive centers so that the correction in each
codimension leaves the lower codimensions unchanged.

\subsection{Measuring an imposed center}
For an ideal supported in codimension at least two write $R(\mathcal J)$
for $-\pi_*E^2$ on its blowup. Assign cost $2k$ if $\mathcal J(kH)$
is generated. A coefficient $u>0$ on its exceptional divisor
then costs $2ku$ measured in units of $h_0$. All budgets and
coefficients below are rational. We use the following elementary
observation for $j=2,3$. Any positive rational $r$ is a sum of
positive rational $j$th powers with the sum of their bases at most
$2(2^j-1)r^{1/j}$. Write $r=N/D^j$ with positive integral $N,D$
and expand $N$ in base $2^j$. Use each digit as the number of
copies of $(2^i/D)^j$ at position $i$. Summing the geometric
series up to the last position gives the bound.

\begin{lem}[Simultaneous centers]\label{l:budget7}
Let $M$ be any rational divisor numerically equivalent to $h_0$.
For ideals as above with $\sum_i 2k_i u_i<1$ and pairwise disjoint
supports, there is a projective birational model $\pi:Y\to A$ and
an ample rational Cartier divisor $D$ with
\[
 \pi_*D=M,\qquad
 \pi_*D^2=M^2-\sum_i u_i^2 R(\mathcal J_i).
\]
Complete intersections of two very ample divisors $U,V$ may be used
with an integral cost bound $l$ if a single line bundle $T$ of
class $lh_0$ has both $T(-U)$ and $T(-V)$ globally generated.
The charge is then $lu$. In particular one can charge $tu$ when
$U,V\in |T|$ for the same very ample bundle $T$ of class $t h_0$.
\end{lem}
\begin{proof}
Take the simultaneous blowup, equal locally to the single blowup
where a center is present. It embeds over $A$ in the product
of the projective spaces given by the generators, because each
individual blowup does and the supports are disjoint. With
$D=\pi^* M-\sum_i u_i E_i$, write $D$ as the sum of the pullback of
$M-\sum_i 2k_i u_i h_0$ and the positive multiples of the respective
projective hyperplane classes. The former class downstairs is ample
by numerical equivalence and the strict inequality. Restriction of
the product polarization proves ampleness. Pushforward gives the
formulas since distinct exceptional divisors are disjoint and
$\pi_*E_i=0$. In the complete intersection case the two equations
generate the ideal sheaf after the stated twists, hence the same
proof applies and $R(\mathcal J)=UV$ by the normal bundle formula.
\end{proof}

We may always move a finite collection of curves and points on this
threefold to disjoint positions by separate torsion translations.
The difference of any two supports has dimension at most two.
Torsion points are dense and preserve rational Chow classes as
in Lemma~\ref{l:efffive}. If the cost uses a symmetric integral
twist $kH$, translating the ideal may twist the generators by a
torsion line bundle. We can increase $k$ by one, since each twist
of $H$ by a degree-zero line bundle is a translate of $H$ by the
surjective polarization map. For the special complete intersection
charged at equality one may instead choose its two members generally,
after fixing all other centers. Two successive general cuts miss
each of finitely many curves and points.

\begin{lem}[Small costs for the divisor algebra]\label{l:small7}
Let $Z$ be a rational divisor polynomial of codimension two.
If its Betti class is sufficiently close to $\lambda h_0^2$ for
$\lambda\in\Q_{>0}$, in a fixed relative neighborhood scaled by $\lambda$,
then $Z$ is a sum of terms $u_i^2 R(\mathcal J_i)$ with total cost
at most $C\sqrt\lambda$. The constants depend only on $A,H$.
The homologically trivial part of $Z$ may be arbitrary.
\end{lem}
\begin{proof}
Choose very ample symmetric integral divisors $D_i$ whose classes
form a basis of the rational N\'eron--Severi space, by taking
ample perturbations and clearing denominators. The classes $h_0 D_i$
form a basis of algebraic degree-four cohomology by hard Lefschetz
and the theorem on $(1,1)$ classes \cite{HodgeFive}.
Choose a common even integer $t$ large enough that $t h_0\pm D_i$
are very ample. The list of products
$H(t h_0\pm D_i)$ has a strictly positive rational combination
equal to $h_0^2$, by summing the pairs. Their differences span
the space. Varying the coefficients by a fixed rational right
inverse of the class map therefore represents every nearby rational
class by coefficients bounded above and below by positive constants.
Scaling gives the same assertion with coefficients comparable to
$\lambda$. Subtract their Chow representatives from $Z$.

The difference is a sum of terms $D_i\alpha$ and $\beta\gamma$
with $\alpha,\beta,\gamma\in\operatorname{Pic}^0(A)_\Q$.
Indeed expand divisors into symmetric and degree-zero parts, and
use injectivity on symmetric divisor products
\cite[Lemma~2.4]{KahnCL}. For the mixed terms one may replace the
$D_i$ by the second factors of the list, since those span the
symmetric divisor classes. Allocate half of each positive coefficient
to that product, replacing $H$ there by $H+\delta$ for the required
degree-zero class divided by this half coefficient. Degree-zero
rational classes are represented by actual line bundles by
divisibility of the complex points of the dual variety. All twists
remain very ample. The base products and the mixed corrections thus
cost $O(\sqrt\lambda)$ using the rational square expansion and
uniformly large twists for the fixed numerical classes.

Include $H^2$ in the original list with a strictly positive
coefficient, by reducing the other coefficients at the center of
the neighborhood. Reserve half of its coefficient. For each
remaining term $\beta\gamma$ replace a small positive rational
multiple $rH^2$ of this reserve by
\[
 \frac r2\big((H+\beta/r)(H+\gamma)
                 +(H-\beta/r)(H-\gamma)\big)
      = r H^2+\beta\gamma .
\]
Choose the finitely many $r$ with sum less than the reserve and
sum of square roots at most $\sqrt\lambda$. Leave the unused part
unchanged. All needed twists can be fixed uniformly because
degree-zero twists of an ample bundle are translates. Thus all
these coefficients, after the rational square expansion, still cost
$O(\sqrt\lambda)$. Use general members to make all the complete
intersections disjoint, since the factors are very ample. This
proves the lemma even when the number of terms in a Chow expression
has no prior bound.
\end{proof}

\subsection{Using the nondivisor part of the middle class}
The asymmetry between the square of the twisting cost and the cube
of the multiplication parameter is central to the construction.
We spell out the grading calculation that provides the third power.

\begin{lem}[Weight of the quotient]\label{l:weightreal7}
On $\mathrm{CH}^2(A)/\mathsf L^2(A)$ the action of $[m]_*$ is
multiplication by $m^3$. Curves contained in translates of proper
abelian subvarieties represent zero in this quotient.
\end{lem}
\begin{proof}
Beauville's Fourier decomposition \cite{BeauvilleCH} identifies
the weight-$s$ summand in codimension two with that in codimension
$1+s$ on the dual variety. Only $-1\le s\le2$ can occur, and
$s=-1$ is absent since codimension zero has only weight zero.
At $s=0$ the Fourier image consists of divisors, and at $s=2$
it consists of zero-cycles. Both are in the divisor algebra
by Kahn \cite[Theorem~2]{KahnCL}. The inverse Fourier transform
preserves this algebra because its formula uses the exponential of
the Poincar\'e divisor, projections, inversion and a sign, to which
\cite[Theorem~1]{KahnCL} applies. The only remaining weight is one,
where the pushforward eigenvalue is $m^{2+1}$. On an abelian
surface a curve is a divisor, and on an elliptic curve it has
codimension zero. Pushforward by the inclusion preserves the
algebra, and translation preserves it by pullback of divisors under
inverse translation. This proves the last assertion.
\end{proof}

Fixing the first class leaves a compatibility problem for the middle class.

\begin{prop}[The middle class at fixed first class]\label{p:middlereal7}
Suppose $M,x_2$ have the Betti classes of $L,L^2$, respectively.
There exists a model and an ample rational divisor as in
Lemma~\ref{l:budget7} with
\[
                    \pi_*D=M,\qquad \pi_*D^2=\tfrac34 x_2 .
\]
\end{prop}
\begin{proof}
Set $B=M^2-\tfrac34 x_2$. Apply Lemma~\ref{l:efffive} to $-B$ in
codimension two and discard nongenerating components using
Lemma~\ref{l:weightreal7}. Thus
$-B\equiv\sum_j v_j[C_j]$ modulo divisor products for generating
integral curves and positive rational $v_j$. For each curve take
the residual scheme of Lemma~\ref{l:costseven}. Write $d_{j,m}$
for the generic degree onto its reduced image. Since
$[m]_*[C_j]=d_{j,m}[C_{j,m}]$, the loss
\[
       B_m=\sum_j \frac{v_j d_{j,m}}{m^3} R(\mathcal J_{j,m})
\]
equals $B$ modulo divisor products. Its Betti class tends to zero.
Indeed $b_m H\cdot S_m$ and $C_{j,m}$ have $H$-degree $O(m^2)$
and the $d_{j,m}$ are bounded. A positive curve's cohomology norm
is bounded by a fixed multiple of its degree, by integrating a
fixed finite set of smooth test two-forms bounded in the metric
of $H$. This proves the assertion. The cost of $B_m$ after the
rational square expansion and torsion translations is
$O(m\cdot m^{-3/2})=O(m^{-1/2})$.

Choose a small rational $\eta>0$ and impose one complete intersection
of two general members of $|H|$, with exceptional coefficient
$(1/2-\eta)/2$. This costs $1/2-\eta$ and subtracts
$(1/2-\eta)^2h_0^2$. The still required loss is
\[
          Z=B-B_m-(1/2-\eta)^2h_0^2 .
\]
It belongs to the divisor algebra and its class approaches
$(\eta-\eta^2)h_0^2$ as $m$ increases. First choose $\eta$ so
that $C\sqrt{\eta-\eta^2}<1/4$ in Lemma~\ref{l:small7}, then
choose $m$ sufficiently large for that lemma and for the residual
cost to be less than $1/4$. The total cost is strictly less than
one. The disjointness choices and Lemma~\ref{l:budget7} give the
two identities, as required.
\end{proof}

\subsection{Changing the last class}
A point condition on a threefold leaves both earlier classes
unchanged. Here we use the freedom to repeat rational Chow classes
at distinct points while keeping the sum of the exceptional
coefficients small.

\begin{lem}[Small point losses]\label{l:pointreal7}
For a rational zero-cycle $Z$ of degree $r>0$ on $A$ and any
$\varepsilon>0$, there is an equality in rational Chow
\[
 Z=\sum_i a_i^3[p_i],\qquad a_i\in\Q_{>0},\quad
                 \sum_i a_i\le14 r^{1/3}+\varepsilon .
\]
The points may be taken distinct outside any prescribed proper
closed subset.
\end{lem}
\begin{proof}
Write $Z=r[0]+\sum_{s=1}^3 Z_s$ in Beauville weights, since
the weight-zero part has dimension one and is detected by degree
by Lemma~5.1~\cite{series3} and Kahn's Theorem~2 \cite{KahnCL}.
For each nonzero term use the effective construction of
Proposition~\ref{p:cubefive} in top degree. This writes $Z_s$
as a fixed positive rational combination of points minus $b_s[0]$,
$b_s\ge0$, because a symmetric ample cube is its degree times $[0]$.
Equivalently replace each negative point by the residual points of a
complete intersection through it. Apply $m^{-s}[m]_*$ to each such
identity. The left hand side is unchanged. The positive point
contributions cost $O(m^{-s/3})$ by the cube expansion. The
coefficient reserved at the origin is $r-\sum_s b_s/m^s$, positive
for large $m$ and at most $r$. Expanding it as well proves the
bound. Move each occurrence separately by torsion as before.
\end{proof}

We now impose the conditions simultaneously so that the chosen classes come from one graph.

\begin{thm}[Exact realization by one graph]\label{t:realgraph7}
Let $A$ be a complex abelian threefold, $L$ very ample and
$1\le d\le3$. For any rational Chow classes $x_i$ with
$\operatorname{cl}(x_i)=\operatorname{cl}(L^i)$ for $1\le i\le d$
there is a single dominant rational map
$f:A\dashrightarrow\mathbb P^d$ and positive rational $\lambda_i$
such that $f^*H_{\mathbb P}^i=\lambda_i x_i$ simultaneously,
where $H_{\mathbb P}$ is the hyperplane class.
For $d=3$ the normalized graph projectors in the Betti fiber of
$q_{L,3}$ are exactly the self-transpose Chow idempotents in it.
\end{thm}
\begin{proof}
Complete a shorter list by $x_i=L^i$ and apply
Proposition~\ref{p:middlereal7} with $M=x_1$. Choose $n$ so
that $nD$ is very ample on $Y$. Choose a positive rational $r$
smaller than $\deg D^3$ and so small that $14nr^{1/3}<1$.
Put $\lambda=(\deg D^3-r)/\deg L^3$. The class
$\pi_*D^3-\lambda x_3$ has degree $r$. Apply
Lemma~\ref{l:pointreal7} outside the centers with $\varepsilon$
small enough that $n\sum_i a_i<1$. Blow up the corresponding
smooth points of $Y$, with map $\sigma$ and exceptional planes
$F_i$. Hyperplanes through a point of the embedding by $nD$
generate the ideal of that point twisted by $nD$, by the
homogeneous coordinates of projective space. The product embedding
argument of Lemma~\ref{l:budget7} shows that
$D'=\sigma^*D-\sum_i a_i F_i$ is ample. Each $F_i$ has normal
bundle $\mathcal O_{\mathbb P^2}(-1)$, so its cube pushes to the
point and its smaller positive powers push to zero. Thus
$(\pi\sigma)_*(D')^i$ equals $x_1,\tfrac34 x_2,\lambda x_3$
in the three positive degrees respectively.

Take a very ample integral multiple $ND'$ and four general
sections. They have no common zero on the threefold by successive
cuts and give a finite surjective morphism to $\mathbb P^3$,
since a contracted curve would have degree zero. The induced
rational map from $A$ has graph dominated birationally by the
model, so the projection formula gives the asserted classes
with additional factors $N^i$. General projection to $\mathbb P^d$
preserves the classes through degree $d$. Indeed, when $d<3$
the preimage of the projection center under the finite map has
dimension $2-d$. On its complement the pullback of the new
hyperplane bundle is the original one. Thus the projected graph
on the model and the original powers agree there. Their difference
in dimension $3-i$ vanishes by localization since $3-i>2-d$
for every $i\le d$. Pushing to $A$ gives the claim, without
requiring smoothness of the entire model. Finally Theorem~\ref{t:lists7}
identifies self-transpose idempotents with $P(x,x)$.
The graph formula \eqref{eq:graphfive} cancels all the normalizing
scalars and every graph in this fiber is of that form.
\end{proof}

This proves realizability of the normalized Chow data. It does
not prescribe the unnormalized multidegrees or a bound on the
degree of a realizing map. The proof uses dimension three twice,
for the divisor quotient in Lemma~\ref{l:weightreal7} and for the
disjointness of translated curves.

\begin{proof}[Proof of Theorem~\ref{AF}]
Theorem~\ref{t:realgraph7} proves the simultaneous pullback
claim with scalars obtained by clearing the ample divisor on the
model. For the projector assertion Theorem~\ref{t:lists7} reduces
the two lists to one by transposition, so that the simultaneous
claim applies without any compatibility condition on the choice
of the three homologically trivial corrections.
\end{proof}

\section{A field obstruction on a constant variety}\label{field27}

We next work over function fields over $\C$. The ordinary
divisor algebra $\mathsf L^*$ uses only divisors over the field of
the argument. The transferred algebra $\widetilde L^*$ uses
Galois-invariant sums of products over a separable closure.
The following examples separate these two meanings for a
rational map in Question~6.3 of \cite{KahnCL}.

Let $s\ge2$ and choose pairwise nonisogenous complex elliptic
curves $E_1,\ldots,E_s$ with endomorphism rings $\Z$.
Take $A=\prod_i E_i$ and $T=A^n$, with $n\ge1$.
Write $P_{ij}$ for the generic point in the $j$th coordinate
of $E_i^n$, viewed in $E_i(F)$ for $F=\C(T)$.
Let $G\le\mathfrak S_n$ act by permuting the $n$ copies of $A$.
Write $k=F^G$ and $k_H=F^H$ for $H\le G$. Then $F/k$ is Galois
with group $G$. Put $V=\Q^n$, with basis $e_1,\ldots,e_n$ on
which $G$ acts by the same permutations. For $v\in V$ define
\[
 b_i(v)=\sum_j v_j\big([P_{ij}]-[0]\big)
             \quad\text{in }\mathrm{CH}_0(E_{i,F})_\Q .
\]
For $u\in V^{\otimes s}$ write $z(u)$ for the linear extension
of $v_1\otimes\cdots\otimes v_s\mapsto
 b_1(v_1)\times\cdots\times b_s(v_s)$. Invariant classes are
identified with their rational descents.

\begin{prop}[Separate invariance of the point factors]\label{r18:kahnsep}
For $u\in(V^{\otimes s})^H$ one has
\[
 z(u)\in\mathsf L^s(A_{k_H})
          \quad\Longleftrightarrow\quad
 u\in(V^H)^{\otimes s}.
\]
The map $u\mapsto z(u)$ over $F$ is injective.
\end{prop}

\begin{proof}
Sufficiency follows by descending each invariant divisor and
taking products. For necessity, a divisor class over $k_H$
is a sum of pullbacks of divisor classes from the $E_i$ over
$k_H$. Indeed the geometric N\'eron--Severi group is spanned
rationally by the coordinate origins by the Rosati description,
and the dual abelian variety is the product of the duals.
The decomposition can also be checked after geometric extension
by subtracting the pullbacks of the restrictions to the coordinate
curves and using injectivity of rational restriction. On each
elliptic curve a divisor class is a combination of the origin and
a $k_H$-point by the description of $\operatorname{Pic}^0$.
A product of $s$ such divisors is therefore a combination of
point tuples, since two divisors from one curve have zero product.

Take nonzero holomorphic one-forms $\omega_i$ on $E_i$ and their
ordered exterior product $\omega$ on $A$. A rational zero-cycle
on $A_F$ gives by spreading a correspondence pulling $\omega$
back to $H^{s,0}(T)$. This depends only on the Chow class.
Indeed the difference of two spreads agreeing in generic Chow
is supported, up to rational equivalence, over a proper closed
subset of $T$ by localization. Pairing with a form of type
$(\dim T-s,\dim T)$ on $T$ kills the resulting correspondence
by the rank argument of Section~9~\cite{series3}. This is the
differential-form test of \cite{MumfordFive,BSFive}.
For graphs the operation is ordinary pullback.

A $k_H$-point of $E_i$ defines an $H$-invariant rational map
$T\dashrightarrow E_i$. It is a translation of a homomorphism
by \cite[Corollary~3.6]{MilneKAV}. Nonisogeny and the endomorphism
hypothesis give a constant plus $\sum_j a_j P_{ij}$ with
$(a_j)_j\in(\Z^n)^H$. Its pullback on one-forms thus lies in
the copy of $V^H\otimes\C$ spanned using
$e_j\mapsto\operatorname{pr}_{ij}^*\omega_i$.
The ordered wedge across the $s$ distinct factors embeds
$V^{\otimes s}\otimes\C$ into $H^{s,0}(T)$ by the exterior
algebra of the one-forms of a complex torus. The pullback
for $z(u)$ is exactly the image of $u$ under this embedding,
since a constant coordinate kills $\omega$. This proves
injectivity. The preceding description of all divisor products
forces this image into the subspace from $(V^H)^{\otimes s}$.
Scalar extension is faithful, proving the necessity over $\Q$.
\end{proof}

The same obstruction can be encoded by a reduced base scheme
instead of a signed sum of points. In particular, the example
below concerns the graph itself and every projector onto its
prescribed image.

\begin{thm}[Graph descent over all intermediate fields]\label{r18:kahngraph}
With these data there is a dominant rational map
$f:A_k\dashrightarrow\mathbb P^s_k$ such that for every $H\le G$
the following conditions are equivalent.
\begin{enumerate}
\item The normalized graph projector $p_f$ of
\eqref{eq:graphfive} belongs to $\mathsf L^s(A_{k_H}^2)$.
\item A degree-zero Chow retraction of the graph inclusion
over $k_H$ gives a projector in $\mathsf L^s(A_{k_H}^2)$.
\item $H=1$.
\end{enumerate}
Nevertheless $p_f\in\widetilde L^s(A_k^2)$, all geometric
N\'eron--Severi classes on every power of $A$ descend rationally
to $k$, and the abstract summand $h(\mathbb P^s)$ has a
Lefschetz realization inside $h(A_k)$ already over $k$.
\end{thm}

\begin{proof}
Let $D$ be the finite reduced subscheme of $A_k$ with the
$n$ distinct geometric points $(P_{1j},\ldots,P_{sj})$.
The set is Galois stable, so this defines a finite \'etale scheme
over $k$. Its pullback on $\omega$ in the preceding proof is
the image of $\sum_j e_j^{\otimes s}$. If $[D]$ is an ordinary
divisor product sum over $k_H$, this tensor must belong to
$(V^H)^{\otimes s}$. Contracting the last $s-1$ positions against
the coordinate functional at any given $j$ gives $e_j\in V^H$.
Thus $H=1$. Conversely, over $F$ the individual points are
products of rational divisor classes from the coordinate curves.

Choose a very ample class on $A$ and take a sufficiently high
multiple $M$. The blowup construction of Lemma~\ref{l:blowfive}
works over $k$ because the center is finite \'etale and the
required nonempty open of linear projections has a rational
point over the infinite field $k$. On the blowup, the pullback
of $M$ minus the exceptional divisor is very ample. Using $s+1$
general sections gives a finite map to projective space, and
hence the required rational map on $A_k$. With $a_i=f^*H_{\rm hyp}^i$
for the hyperplane class, the exceptional divisor computation gives
\[
 a_i=M^i\quad (i<s),\qquad a_s=M^s-[D].
\]
The pairings $m_i=\deg(a_i a_{s-i})$ are $\deg(M^s)$ at the
interior indices and $\deg(M^s)-n>0$ at the two ends.
The projective bundle formula therefore gives the split graph
and projector \eqref{eq:graphfive} over $k$ without any
smoothness assumption on the rational map. Over $F$ all columns
are in the divisor algebra, proving (3) implies (1) and also
the transferred assertion. Condition (1) implies (2).

Let $q$ be any projector in (2), and write $p=p_f$.
The common inclusion gives $pq=q$ and $qp=p$. On zero-cycles
$p_*w=(\deg w)a_s/m_s$, so $q_*a_s=a_s$. Since a correspondence
preserves numerical equivalence and the numerical class of a
zero-cycle is its degree, $q_*[0]$ has degree one. The equality
$pq=q$ gives $q_*[0]=a_s/m_s$. Restriction of a divisor product
to $\{0\}\times A$ is a divisor product. Thus (2) forces
$a_s$ and hence $[D]$ to lie in the ordinary divisor algebra,
which implies (3). Finally all geometric endomorphisms on powers
of this constant product descend, giving the N\'eron--Severi
assertion by a product polarization. Taking the normalized
columns $M^i$ with dual rows $M^{s-i}/\deg(M^s)$ gives the
abstract projective-space summand by divisor products over $k$.
\end{proof}

One can prescribe a normal subextension on the same parameter
space, without changing the constant variety.

\begin{cor}[All normal subextensions in one tower]\label{r18:kahnnormal}
Take the regular permutation representation of $G$. For each
normal subgroup $N\trianglelefteq G$ there is a dominant rational
map $f_N$ as above for which both projector conditions hold over
$k_H$ exactly when $H\subseteq N$.
\end{cor}
\begin{proof}
For each orbit $O$ of $N$ on the coordinates put
$v_O=\sum_{j\in O}e_j$. Replace the base locus by the tuples
$(\sum_{j\in O}P_{ij})_{1\le i\le s}$, one for each $O$.
They are distinct at the generic point since the supports are
disjoint, and normality ensures Galois stability of their set.
Their pullback tensor is $\sum_O v_O^{\otimes s}$. Contracting
with repeated coordinate functionals now forces every $v_O$
to be $H$-fixed. For the regular action this happens precisely
when $H\subseteq N$, as is seen already on the orbit of the
identity for necessity. In that case every tuple descends
individually. Applying the same blowup and projector calculation
with $[G:N]$ in place of $n$ proves the claim.
\end{proof}

Every finite group has a faithful permutation representation,
so even for $s=2$ the degrees $[F:k]$ in this intermediate-field
test are unbounded. The statement concerns the specified Galois
tower. It gives no lower bound for a different splitting extension
outside the tower. These examples address the special rational-map
case of \cite[Question~6.3]{KahnCL} and do not classify arbitrary
projectors. The negative answer to the separate simplicity variant
is due to O'Sullivan, as recorded there.

\section{Two obstructions over the ground field and a reduction to projective space}\label{r19:proj}
Kahn's Question~6.3 \cite{KahnCL} starts with a direct summand.
We give a criterion for \emph{every specified projector} over
an arbitrary field, including the case of a smooth projective
target of unknown type. There are two tests. The first is one fixed
linear operation on cycles. The second tests rational support of a
finite list of zero-cycles. The latter cannot in general be dropped,
even when every endomorphism is defined over the ground field.
We then show that testing a single graph with projective-space
target already encodes this entire membership problem. All coefficients
are rational. Neither test asserts that rational equivalence is
decidable.

\subsection{The ordinary divisor algebra over a nonclosed field}
Let $Y/k$ be an abelian variety of dimension $n$. Use $\mathsf L$
for the algebra generated by divisor classes over $k$, without
adjoining transfers of products. Write
\[
 Z(Y)=\mathrm{CH}_0(Y)_\Q,\qquad
 Z_{\rm pt}(Y)=\langle [y]:y\in Y(k)\rangle_{\Q},
 \qquad D(Y)=Z(Y)/Z_{\rm pt}(Y).
\]
In particular a closed point of degree greater than one does
not by definition count as a rational point. Fix $0\le c\le n$,
put $d=n-c$, and let $x_1,\ldots,x_b$ be a basis of the space of
products of symmetric divisors of codimension $c$ over $k$.
The row of correspondences
\[
 T_i=\delta^*x_i,\qquad \delta(y,y')=y'-y,\qquad T=(T_i)_i
\]
has degree $-d$. On zero-cycles it gives the map
$(z_i)\mapsto\sum_i z_i*x_i$ by the change of variables
$(y,y')=(y,y+v)$ in the definition of the correspondence action
as in Theorem~6.2~\cite{series3}. Indeed the first projection gives
$y$, the difference map gives $v$, and the second projection gives
their sum. Kahn's Theorem~2 \cite{KahnCL} gives
\begin{equation}\label{r19:projpts}
      T_*Z_{\rm pt}(Y)^b=\mathsf L^c(Y).
\end{equation}
Indeed in his Pontryagin presentation the point factors multiply
to rational points and the weight-zero part is obtained by keeping
the origin as coefficient. The latter part is exactly the space
spanned by the $x_i$ by the decomposition of a divisor under inversion.

The geometric splitting used in Proposition~\ref{p:divimg7} does
not by itself give an ordinary splitting over $k$. Galois averaging
a sum of products can produce a transferred correspondence. We
therefore explain the field of definition of the splitting.

\begin{lem}[A splitting by ordinary symmetric divisors]\label{r19:projsplit}
There is a column $U$ of degree $d$ correspondences on $Y$, each
a sum of products of symmetric divisors over $k$, with $TUT=T$
as Chow correspondences. The coefficients can be obtained by
rational linear equations in intersection numbers of these divisors.
\end{lem}

\begin{proof}
We use the invariant-theoretic argument of Milne
\cite[\S3, Theorem~3.2]{r19:projmilne}, keeping only endomorphisms
over $k$. The point of the following verification is that Milne's
geometric statement is over an algebraically closed field.
Choose a prime $\ell$ invertible in $k$, put $F=\overline{\Q}_\ell$,
and let $V$ be the rational Tate module over $F$. Fix a polarization
over $k$ and trivialize the Tate line for this calculation, giving
an alternating perfect form $\psi$ on $V$. Set
\[
 D=\operatorname{End}_k^0(Y)\otimes_\Q F,\qquad
 H=\operatorname{Cent}_{\operatorname{Sp}(V,\psi)}(D).
\]
The endomorphism algebra is semisimple by complete reducibility,
acts faithfully, and is closed under the adjoint for $\psi$ by
Rosati duality \cite{MilneKAV}. Here faithfulness after extending
coefficients also follows from injectivity on $\ell$-adic
endomorphisms. Indeed an endomorphism killing $Y[\ell^a]$ factors
over $k$ through multiplication by $\ell^a$, so the map on the
finite free endomorphism lattice is injective after completion.

We record why on every power $Y^r$ the $H$-invariants in
$\bigwedge^\bullet ((V^\vee)^{\oplus r})$ are spanned over $F$
by products of $k$-divisor classes. Split $V$ into the isotypic
pieces $U_i\otimes W_i$ for the simple modules of $D$, with $W_i$
the multiplicity spaces. Duality for the involution pairs the
indices. In a two-element orbit the form pairs the two summands
perfectly with each other and vanishes on each separately.
The corresponding factor of $H$ is the full general linear group
on one multiplicity space, acting dually on the other. In a
singleton orbit an intertwining form on $U_i$ is unique up to
scalar by Schur's lemma. Its transpose is proportional to itself
with sign $+1$ or $-1$. The alternating form on the summand is
the tensor product with a form of opposite symmetry on $W_i$.
This gives the full symplectic or full orthogonal group there.
The factors act independently. In particular $H$ is reductive,
including its components.

By the classical first fundamental theorems
\cite[\S\S4,10]{KraftSharp}, multilinear invariants on these
multiplicity spaces are spanned by pair contractions. The
general linear contraction uses one vector and one covector.
The orthogonal group here includes reflections, so no additional
orientation tensor is needed. Expanding in the $U_i$ coordinates,
the possible bilinear contractions on two copies of $V$ are
exactly the span of $\psi(av,w)$ with $a\in D$. Indeed $D$ acts
as the full matrix algebra independently on the $U_i$ and the
pairings on them are perfect. This also allows either ordering in
a paired orbit. Antisymmetrizing tensor powers gives products of
alternating two-forms on $V^{\oplus r}$. Such forms in the indicated
span are precisely those obtained from self-adjoint elements of
$M_r(D)$ relative to the product polarization. Each is an $F$-linear
combination of classes of symmetric divisors over $k$. For a rational
self-adjoint endomorphism, clear denominators and compose with the
polarization. Pulling back the Poincar\'e bundle along the resulting
symmetric homomorphism paired with the identity gives twice its
divisor class under the identification with symmetric homomorphisms.
Symmetrizing under inversion does not change that class in cohomology.
The converse follows from the same identification and the functorial
Weil pairing. This proves the assertion, using the exterior algebra
description of the cohomology of an abelian variety.

The pairing of invariant classes in complementary degrees on any
power is perfect. Indeed Poincar\'e duality is $H$-equivariant
and invariants are a direct summand, with no maps from a nontrivial
simple summand to the trivial representation. The intersection
matrix of ordinary symmetric divisor monomials therefore detects
their realized linear relations. Its entries are rational. Its
kernel over $\Q$ is also the space of Chow relations on these
monomials, since cohomological vanishing implies numerical
vanishing and symmetric divisor products inject into numerical
classes by \cite[Lemma~2.4]{KahnCL}. In particular a rational basis
of these Chow classes remains independent over $F$ in realization.

The maps of graded realizations defined by $T$ are $H$-equivariant.
Split their images and kernels degree by degree by reductivity,
and take an inverse from each image to a source complement and
zero on the complementary target. This gives a degree $2d$ map
on cohomology satisfying the inner inverse identity. By
K\"unneth and Poincar\'e duality, its entries correspond to
$H$-invariant classes in codimension $n+d$ on $Y^2$. They therefore
belong to the span just computed. The equation $TUT=T$ is linear
in the unknown coefficients of $U$. Pairing it with complementary
symmetric monomials gives a rational system solvable over $F$,
hence over $\Q$. Composition preserves the ordinary divisor spaces
by \cite[Theorem~1]{KahnCL} and weight zero by the multiplication
eigenvalues. The intersection-matrix test lifts the resulting
identity to Chow.
\end{proof}

\subsection{The residual zero-cycles}
Replace $U$ by $UTU$ so that $UTU=U$ as well, keeping both
$TU$ and $UT$ unchanged. Define $E=(TU)_*$ on $\mathrm{CH}^c(Y)_\Q$ and $J=(UT)_*$ on
$Z(Y)^b$. Both are idempotent. The latter preserves
$Z_{\rm pt}(Y)^b$ by \eqref{r19:projpts} and Kahn's closure
under composition, since $U_*$ takes ordinary divisor products
to ordinary top products. Write $\bar J$ for its action on $D(Y)^b$.

\begin{thm}[Two exact obstructions]\label{r19:projtest}
There is an isomorphism
\[
 \frac{\mathrm{CH}^c(Y)_\Q}{\mathsf L^c(Y)}
 \ \xrightarrow{\ \sim\ }\ \ker E\ \oplus\ \operatorname{im}\bar J,
 \qquad
 z\longmapsto\big((1-E)z,\ [U_*z]\big).
\]
In particular the two vanishing tests together are independent of
the choices. Only Beauville weights $2,\ldots,c$ can contribute to
the second test. If the classes of $r$ points of $Y(k)$ span
$Y(k)\otimes\Q$, the second test uses a space of rational point
classes of dimension at most $\binom{r+n}{n}$ per coordinate.
\end{thm}
\begin{proof}
Both entries vanish on the ordinary algebra by \eqref{r19:projpts}.
By reflexivity
$JU_*=U_*$ and $U_*E=U_*$. If both entries vanish, $z=T_*U_*z$
is a sum as in \eqref{r19:projpts}. Conversely any element of
$\ker E$ maps to itself in the first entry and to zero in the
second. A representative $w\in Z(Y)^b$ of a class in
$\operatorname{im}\bar J$ gives $T_*w$ with first entry zero
and second entry $[Jw]=[w]$. This proves the isomorphism.

For the weights, all operations preserve the Beauville index
after accounting for the codimension shift. Explicitly a weight-zero
correspondence of degree $d$ sends a class of pullback eigenvalue
$m^{2c-s}$ to one of eigenvalue $m^{2(c+d)-s}$, by applying $[m]$
on both factors before pushforward. Over an algebraic closure
all zero-cycles are divisor products by \cite[Theorem~2]{KahnCL},
with weights from zero to $n$. Rational restriction is injective.
The image of $U_*$ has no weights above $c$ because $U_*E=U_*$
and $T_*$ lands geometrically in the divisor algebra.

The degree-zero Pontryagin ideal of zero-cycles over the algebraic
closure has $(n+1)$st power zero, since its weights are positive
and add. Thus the finite logarithm
\[
 \lambda(y)=\log_*[y]=
 \sum_{a=1}^{n}(-1)^{a-1}([y]-[0])^{*a}/a
\]
is additive in $y$, has weight one by $[m]_*\lambda(y)=m\lambda(y)$,
and $[y]=\exp_*\lambda(y)$ by finite inversion. The weight-zero
part is spanned by $[0]$. To treat weight one, express a zero-cycle
over $k$ as a linear combination of closed points. After base change
each yields the sum of its geometric points with inseparable
multiplicities. Its weight-one part is the logarithm of their
sum with those multiplicities. This sum is Galois fixed. Over
an imperfect field of characteristic $p$ it is therefore defined
over a finite purely inseparable extension. Multiplication by
a suitable power $p^a$ sends the sum into $Y(k)$, since it
factors through the $a$-fold relative Frobenius followed by
Verschiebung. Division by $p^a$ on logarithms is allowed.
Thus both low weights lie in $Z_{\rm pt}(Y)$. Finally the truncated exponentials
of linear combinations of the $r$ logarithms are in the span of
monomials of total degree at most $n$. All these monomials belong
to $Z_{\rm pt}(Y)$ by its Pontryagin closure, proving the bound.
\end{proof}

The reflexive normalization above is needed only to
write $[U_*z]$ on the entire domain. With an arbitrary inner
inverse the second coordinate is $[U_*Ez]$.

For $k$ algebraically closed the second summand is zero.
More generally, if every geometric N\'eron--Severi class descends
rationally, then $E$ remains a projection onto the ordinary
divisor space after passing to an algebraic closure. Indeed the same
$x_i$ span there and all geometric zero-cycles are sums of points.
Any class in the divisor space after that extension therefore
satisfies $Ez=z$ already over $k$, by restriction and transfer.
Apply this to $Y=A^2$ and the projector of
Theorem~\ref{r18:kahngraph} for a nontrivial group. It passes
the first test and fails the second over $k$. In particular
replacing the span of rational points by all zero-cycles in
\eqref{r19:projpts} would give a false criterion. At the opposite
extreme, if $Y(k)$ is torsion, only the origin is needed in the
second test.

\subsection{A specified projector, a prescribed inclusion and an abstract summand}
Let $A/k$ have dimension $g>0$, put
$R=\mathrm{CH}^g(A^2)_\Q$ with composition as multiplication and
$B=\mathsf L^g(A^2)$. Use bars on correspondences for numerical
classes. Kahn's question has distinct interpretations according
to which part of the splitting is prescribed.

\begin{thm}[Three tests for a summand]\label{r19:projimage}
Let $p\in R$ be idempotent. Use Theorem~\ref{r19:projtest}
with $Y=A^2$ and $c=g$.
\begin{enumerate}
\item For a specified splitting the two obstructions for $p$
vanish exactly when the projector is Lefschetz.
\item For a prescribed inclusion with image that of $p$, first
solve the linear equations in $\bar e\in\bar B$
\[
          \bar p\bar e=\bar e,\qquad \bar e\bar p=\bar p.
\]
If there is no solution, no retraction gives a Lefschetz projector.
Otherwise lift any solution by symmetric products to $e\in B$.
A retraction giving a Lefschetz projector exists exactly when the
two obstructions for
\[
                p e(epe)^{-1}-e
\]
vanish, with inverse in $eRe$. For $p=0$ the expression is zero.
\item If only the isomorphism class of the summand inside $h(A)$
is prescribed, a Lefschetz projector exists precisely when
$\bar p$ is equivalent to some idempotent of $\bar B$ by mutually
inverse numerical maps between the summands.
\end{enumerate}
\end{thm}

\begin{proof}
The first assertion applies the quotient isomorphism to the
correspondence as a cycle. For the second, the two equations
are necessary since two projections onto the same subobject
act as the identity on each other's images. They imply
$\bar e^2=\bar e\bar p\bar e=\bar e$. The lift exists since divisor
classes are numerically symmetric and the symmetric products
inject into numerical classes. The lift is idempotent by
compatibility of the weight-zero part with composition.

For clarity on the field hypothesis in Theorem~\ref{t:viiiimage},
the numerical equations replace the use of Betti realization
there. Abelian motives are finite-dimensional in the sense of
Kimura \cite[Theorem~4]{KahnCL}, so Chow endomorphisms
lifting numerical zero are nilpotent \cite[Proposition~7.5]{KimuraFive}.
Thus $epe$ and $pep$ are invertible in their corners. The same
two-sided inverse calculation as in Theorem~\ref{t:viiiimage}
gives $q=pe(epe)^{-1}$ with
$qp=p$, $pq=q$, $qe=q$, $eq=e$. These equations determine $q$
uniquely, as any other solution $q'$ satisfies $qq'=q'=q$.
Consequently if another projector with that same image belongs
to $B$, it gives the same $q$ by the formula, now computed in
$B$ by a finite geometric series. Conversely $q-e\in B$ gives
the required projector $q$. This proves the second assertion.

For the third, lift the numerical idempotent symmetrically
and lift the two numerical maps arbitrarily, cutting them down
on either side by the two Chow projectors. Both composites
are again invertible in the corners by nilpotence, so each
lifted map is an isomorphism of the Chow summands. The reverse
implication is functoriality.
\end{proof}

This distinguishes three levels of information without imposing
a field of definition for the geometric endomorphisms. The linear
equations use numerical classes of the input. They do not give
an enumeration of all numerical cycles. The last test allows a
change of embedding, including in examples where the first two
tests fail.

\subsection{One graph encodes a whole membership test}
A prescribed column in a graph is not sufficient if subsequent
columns could contribute independent obstructions. We make the
prescribed column the last one. The two ingredients are a base
ideal with assigned generic lengths and control of unintended
components even over finite fields.

\begin{lem}[Sections with assigned base cycle]\label{r19:projbase}
Let $Y$ be smooth, geometrically integral and projective of
dimension $n$ over $k$, with very ample $L$. Let $1\le c\le n$,
assuming $k$ infinite if $c=n$. Given any effective codimension
$c$ cycle $C=\sum_i m_i[Z_i]$ with distinct integral supports,
for all large $t$ there are $c+1$ sections of $tL$ with no base
components of codimension below $c$. Their base scheme has
pushed-forward Segre component $C$ in codimension $c$.
\end{lem}

\begin{proof}
At the generic point $\eta_i$ of $Z_i$ the regular local ring
has dimension $c$. With regular parameters $u_1,\ldots,u_c$
take the ideal $(u_1^{m_i},u_2,\ldots,u_c)$. Its quotient has
length $m_i$. Take the schematic closure of each local subscheme
and the union of these closures, with ideal $\mathcal I$. This
has support $\bigcup_i Z_i$ and the prescribed stalks. Indeed
on affine neighborhoods the closures are defined by contraction
of the primary ideals. Use $\mathcal I=\mathcal O_Y$ for $C=0$.

Choose $b$ such that $\mathcal I(bL)$ is globally generated.
Pick the first $c$ sections of $\mathcal I(tL)$ successively,
requiring each to avoid vanishing identically on any component
of the previous intersection, starting with $Y$. Also require
their images at every $\eta_i$ to be successively independent
in the $c$-dimensional fiber of the twisted ideal modulo the
maximal ideal. Prior to the $c$th cut no component lies inside
the prescribed support by dimension. These cuts are proper,
and pure since the successive hypersurfaces form a regular
sequence locally along the intersection. Choose the last section
to avoid all components of this intersection outside the
prescribed support.

Here are details of simultaneous avoidance. Every forbidden
condition is a proper linear subspace over $k$, by global
generation. For a field of $q$ elements we have $c<n$. At a
generic point under test, choose a section in degree $b$ with
nonzero image in the tested fiber or quotient. The point is
generic on a positive-dimensional variety. Two sections of $L$
have ratio transcendental over $k$ there, since the projective
coordinates generate its function field. Multiplying the chosen
section by their $t-b+1$ monomials of degree $t-b$ gives that
many $k$-independent images. Thus the forbidden proportion is
at most $q^{-(t-b+1)}$ per test. At step $j+1$ the number of
components to avoid is at most $t^j\deg_L(Y)$ by proper
intersection. The sum of forbidden proportions, including the
fixed number of prescribed fibers, is less than one for all
large $t$. Over infinite fields ordinary linear avoidance suffices.

At each $\eta_i$ the first $c$ sections already generate the
ideal by Nakayama's lemma. The base is therefore a regular
embedding generically on these components, and there are no
other components in codimension $c$. The leading Segre component
is the fundamental cycle there by the regular embedding formula
\cite[\S4.2]{FultonFive}. Higher-codimension loci cannot affect
this component.
\end{proof}

The center of the linear system carries the class to be tested. The same map will work after base change.

\begin{thm}[One projective-space test over every extension]\label{r19:projgraph}
Let $Y/k$ be an abelian variety of dimension $n$ with very ample
$L$, and take $1\le c\le n$ and $z\in\mathrm{CH}^c(Y)_\Q$.
There exists a dominant rational map $f:Y\dashrightarrow
\mathbb P^c_k$ and integers $t,N>0$, $b$ with graph pullbacks
of powers of the hyperplane class given by
\[
 a_i=(tL)^i\quad(0\le i<c),\qquad
 a_c=(t^c-b)L^c-Nz .
\]
For every field extension $K/k$ and each adequate quotient of
rational Chow groups over $K$, the following are equivalent.
\begin{enumerate}
\item The class of $z_K$ lies in the ordinary divisor algebra.
\item The normalized graph projector $p_{f_K,L_K}$ is Lefschetz.
\item Some retraction of the graph inclusion over $K$ gives
a Lefschetz projector in that quotient.
\end{enumerate}
The same $f$ works in all these tests.
\end{thm}

\begin{proof}
First suppose $k$ infinite or $c<n$. Clear denominators in $z$
and write the result $Nz$ as a signed cycle. Each negative
occurrence of an integral support $Z$ can be replaced by a
residual effective cycle minus $r^c L^c$. Indeed use the first
$c$ proper cuts of Lemma~\ref{r19:projbase} for $[Z]$ and
$r$ large. Their intersection contains $Z$ with multiplicity
at least one. Subtract $[Z]$ from that intersection. Consequently
$Nz+bL^c$ is represented by an effective cycle $C$. Apply the
lemma to $C$ and use its sections as the coordinates of $f$.
The blowup computation in Theorem~\ref{t:segfive} uses no
dominance assumption for the formula for $a_i$. All Segre
terms below $c$ vanish, and the term in codimension $c$ is $C$.
This gives the claimed identities. For large $t$ the degree
of $L^{n-c}a_c$ is positive. An image of dimension less than
$c$ would give zero by the projection formula on the graph,
so $f$ is dominant.

If $k$ is finite and $c=n$, every geometric point is torsion
and the logarithm calculation gives $z\in\Q L^n$ by restriction
and transfer. Choose $N,b$ with $Nz+bL^n=0$. Take $n$ proper
cuts of equal degree using the same avoidance bound above,
which still applies up to the last cut since the preceding
components have positive dimension. Choose a section in a
sufficiently large multiple of this degree nonvanishing on their
finite intersection by restriction surjectivity for high twists.
Raise the first sections to the corresponding power. This gives
$n+1$ sections of a common degree $t$ without base locus and
the same formulas.

All identities persist after extension and passage to a
quotient. The normalizing numbers in \eqref{eq:graphfive} are
positive, equal to $\deg(L^{n-c}a_c)$ at the two ends and
$t^c\deg(L^n)$ in the interior. Thus the formula proves
$(1)\Rightarrow(2)\Rightarrow(3)$. For the converse, let $q$
be a projector as in (3). In codimension $c$ its image is
the line spanned by $a_c$ and it fixes this class. Suppress
the subscript $K$. The class $w=({}^tq)_*L^{n-c}$ is Lefschetz by
Kahn's pushforward theorem and
\[
                \deg(w a_c)=\deg(L^{n-c}a_c)>0.
\]
The ordinary numerical divisor spaces in complementary degrees
pair perfectly by the invariant calculation in
Lemma~\ref{r19:projsplit}, applied over $K$. Thus there is an
ordinary divisor product $\alpha$ of codimension $c$ with
$\deg(w\alpha)\ne0$. Indeed one may replace $w$ numerically by
a symmetric product combination. It follows that $q_*\alpha$
is a nonzero multiple of $a_c$ and is Lefschetz, proving (1).
\end{proof}

Taking $Y=A^2$, $c=g$ and $z=p$ reduces the specified projector
question even for an arbitrary smooth projective summand to
one graph with target $\mathbb P^g$. This changes the ambient
abelian variety and the summand. It preserves the membership
answer over every extension, without asserting an isomorphism
of the two motives. Conversely, deciding all these graph
questions would decide membership of arbitrary cycle classes
in the divisor algebra. The residual rational equivalences
in Theorem~\ref{r19:projtest} explain why the reduction alone
is not a general decision procedure.

\begin{cor}[Independence of the retraction for projective space]\label{r19:projall}
For any dominant rational map $f:Y\dashrightarrow\mathbb P^d$
from an abelian variety of dimension $n$, over any field, the
existence of a Lefschetz projector onto its graph image is
equivalent to the normalized projector being Lefschetz.
Both are equivalent to all $a_i$ lying in the ordinary divisor
algebra, also in any adequate quotient with rational coefficients.
\end{cor}
\begin{proof}
We justify positivity without invoking generic smoothness
in positive characteristic. Work geometrically to compute
degrees. Choose an open of definition flat and surjective over
a dense open of the target, by generic flatness and dominance.
Two general complementary linear spaces of codimensions $i$
and $d-i$ intersect at a general point $y$ there. The resulting
cycles $a_i,a_{d-i}$ have effective representatives by proper
cuts on the graph followed by pushforward. On the chosen source
open these representatives are the flat inverse images. In
particular $\deg(L^{n-i}a_i)>0$.

The intersection on this open has support the nonempty fiber
over $y$ of pure dimension $n-d$. Cutting the second cycle
by $n-d$ general hyperplanes of $L$ gives an isolated intersection
point on the open, since general hyperplanes cut a component
closure and avoid its boundary in the final intersection.
For a pair of components meeting there, the difference map
from their product to $Y$ has an isolated point of the fiber
over zero. Its source has dimension $n$, so the dimension
inequality for fibers implies dominance. As in
Lemma~\ref{l:posfive}, general translation then gives a proper
nonempty intersection, hence $m_i>0$ even in the inseparable
case. This justifies the normalized formula.
For any Lefschetz projector $q$ onto that image the preceding
transpose argument with $L^{n-i}$ therefore forces $a_i$ to be
Lefschetz. Formula~\eqref{eq:graphfive} gives the converse.
\end{proof}

\section{Independent graph obstructions in one Galois tower}
\label{multi30sec}
The examples in Section~\ref{field27} distinguish a prescribed
inclusion from an abstract copy of its source. One can also
measure how many independent failures arise on a single constant
variety. Work with the curves, points, $F,T,k_H,V$ of that
section. Let $c_j(H)$ count the $H$-orbits on ordered $j$-tuples
of indices, allowing repetitions, and let $o=c_1(H)$.

\begin{thm}[A split space of graph obstructions]\label{multi30}
For each $H\le G$ the following space embeds as a retract of
$\widetilde L^s(A_{k_H})/\mathsf L^s(A_{k_H})$ over $\mathbb Q$:
\[
 \bigoplus_{\substack{I\subseteq\{1,\ldots,s\}\\ |I|\ge2}}
 \frac{(V^{\otimes I})^H}{(V^H)^{\otimes I}}.
\]
Its dimension is
\[
 \sum_{j=2}^s\binom{s}{j}\big(c_j(H)-o^j\big)
 =\frac1{|H|}\sum_{h\in H}(1+\#\operatorname{Fix}(h))^s-(1+o)^s .
\]
The embeddings and retractions can be chosen compatibly with
restriction to all subgroups. Their image is spanned by the
classes of the last columns of dominant rational maps to
$\mathbb P^s$ with reduced finite base schemes. The same ample
bundle suffices for all the maps in this finite construction.
\end{thm}
\begin{proof}
For a subset $I$ use the map $z$ of
Proposition~\ref{r18:kahnsep} on the indicated factors and
insert $[0]$ at every other factor. Each class descends as a
transferred divisor product sum. Separate invariance gives an
ordinary product. For the converse project zero-cycles to the
factors in $I$ by proper pushforward. A term indexed by a set
not contained in $I$ disappears because a discarded factor
has degree zero. A proper subset of $I$ gives a constant
coordinate and hence zero pullback of the top holomorphic form
on these factors. On the surviving term the spread pulls the
form back to the indicated tensor, by the proof of
Proposition~\ref{r18:kahnsep}. That proof works on $T$ with
the shorter list of output factors, since the other input
elliptic curves admit no nonconstant homomorphisms to those
outputs.

For precision, extract the coefficients of the wedges with
one differential per indicated factor in the fixed complex
basis on $T$. Apply any fixed $\mathbb Q$-linear projection
$\mathbb C\to\mathbb Q$ fixing one, coefficient by coefficient.
This operation commutes with permutations of the input copies.
Descent forces simultaneous $H$-invariance. Any ordinary divisor
product gives a tensor of separately fixed vectors by the point
description in Proposition~\ref{r18:kahnsep}, since a discarded
factor contributes just its degree. The coefficient map thus
descends and is a left inverse. These constructions all use
the same restriction to $F$ and the same coefficient projection.
No compatibility with corestriction of the ordinary algebra is
assumed. Counting orbit sums and then applying the orbit-counting
formula gives both displayed dimensions.

Finally expand every orbit sum of the indicated difference
products by inclusion and exclusion. Each term is a multiple
of the class of a reduced orbit of point tuples with entries
$P_{ij}$ or $0$. The multiplicity is the number of preimages
of a point in the equivariant projection of the orbit, which
is constant. Conversely a reduced orbit of such tuples expands
in difference products by writing each point class as its
difference plus the origin. Terms with fewer than two variable
coordinates are ordinary. For each orbit scheme $D$ the blowup
construction in Theorem~\ref{r18:kahngraph} gives the last
column $M^s-[D]$. There are only finitely many choices including
all subgroups, so take a common sufficiently high power $M$.
Its top power is ordinary. This proves the span assertion.
\end{proof}

For a regular action of a group of order $n$ the last summand
alone contributes $n^{s-1}-1$ dimensions at the ground field.
The normalized value of every retraction projector on the
origin is forced by the graph calculation above. Thus even
with the abelian variety and the abstract Tate summand fixed,
the space of ordinary Lefschetz obstructions can be unbounded
as the parameter field varies. We do not assert that the
displayed retract exhausts the full Chow quotient.

\section{One Grassmannian graph testing a list of cycle classes}\label{grass31sec}

The criterion in Section~\ref{r19:proj} tests one cycle at a time.
A fixed target with several Schubert classes of the same degree poses
two additional problems. The graph must split on the whole motive,
and a projector could select a nontrivial representation consisting of
algebraic classes, as in Example~\ref{ex:viiiweil}. We handle the first
problem by prescribing an ideal on the source and the second by
constructing enough independent pairings with divisor products.

Throughout this section $k$ is infinite, $A/k$ is an abelian variety of
dimension $g$, and $L$ is a very ample divisor on $A$. All Chow groups
have rational coefficients. For a nonzero ideal sheaf $\mathcal I$ on
$A$ let $\pi:B\to A$ denote its blowup and write
$\mathcal I\mathcal O_B=\mathcal O_B(-E)$. Write
\[
 b_i(\mathcal I)=(-1)^{i-1}\pi_*(E^i\cap[B])\qquad(i>0).
\]
These are the pushed Segre components in the convention of
Theorem~\ref{t:segfive}. Cartier divisor powers on possibly singular
schemes act on the fundamental cycle. By the projection formula
one may use any proper birational model mapping to $B$ and pull
back $E$ to that model.

\subsection{Prescribing the components of one Segre class}

We first record the avoidance needed when changing an ideal in
successive codimensions. In this step a component need only avoid
being contained in the old center. It may intersect that center.

\begin{lem}\label{move31}
Let $Z\subsetneq A$ be closed and $1\le c\le g$. For every
$w\in\mathrm{CH}^c(A)$ there are integers $N>0$ and $a$ and an
effective cycle $C$ of class $Nw+aL^c$ none of whose components is
contained in $Z$.
\end{lem}
\begin{proof}
For an integral codimension-$c$ subvariety $V$, choose $c$ members
of $|tL|$ containing $V$, with $t$ large enough that its twisted
ideal is generated by sections. Require proper successive cuts and
independent images of these sections in the conormal space at the
generic point of $V$, as in Lemma~\ref{r19:projbase}. At each step
also avoid all components of the cuts on $Z$ that are not contained
in $V$. Each avoidance condition excludes a proper linear subspace
by generation, so the simultaneous choice exists over the infinite field. Off $V$ the final
intersection with $Z$ has dimension at most $g-1-c$. At the generic
point of $V$ the sections generate the maximal ideal of the regular
local ring by Nakayama's lemma. Hence the intersection cycle is
$[V]+R$ with $R$ effective and no component of $R$ contained in $Z$.
This represents $-[V]$ by $R-t^cL^c$. For $+[V]$, use
$t^cL^c-R$ and apply the negative construction to each term of $-R$.
Clear denominators in a cycle representing $w$ and add these
expressions.
\end{proof}

The avoidance property lets us correct one codimension at a time without changing the components already prescribed.

\begin{lem}[Simultaneous Segre prescription]\label{segre31}
Given $1\le d\le g$ and arbitrary $z_i\in\mathrm{CH}^i(A)$ for
$1\le i\le d$, a single ideal $\mathcal I$ and integers $N_i>0$,
$a_i'$ satisfy
\[
 b_i(\mathcal I)=N_i z_i+a_i' L^i\qquad(1\le i\le d).
\]
If the initial classes are zero, their corresponding components can
also be taken to be zero.
\end{lem}
\begin{proof}
Start with the unit ideal. Suppose the formula holds below $c$.
Use Lemma~\ref{move31} with $Z=V(\mathcal I)$ and
$w=z_c-b_c(\mathcal I)$. Write $[C]=Nw+aL^c$ and choose a positive
integer $m$ divisible by $N$. Construct an ideal $\mathcal J$ with
support $|C|$ and leading Segre cycle $(m^c/N)C$. As in
Lemma~\ref{r19:projbase}, take the closures of ideals
$(u_1^e,u_2,\ldots,u_c)$ at the generic points with the required
multiplicities $e$, using regular parameters. The generic embeddings
are regular of length $e$, which gives this leading cycle. Use the
unit ideal for $C=0$.

On a common birational model the divisor for
$\mathcal I^m\mathcal J$ is $mE+F$, where $F$ comes from
$\mathcal J$. Such a model is obtained by blowing up the pullback
of $\mathcal J$ on the first blowup. Every mixed intersection of
$E$ and $F$ is supported above $Z\cap |C|$, of codimension at
least $c+1$ on the base. In degrees at most $c$ its pushforward
therefore vanishes by dimension. The pure $F$ terms vanish below
$c$ for the same reason with $|C|$ in place of the intersection.
Consequently
\[
 \begin{aligned}
 b_i(\mathcal I^m\mathcal J)&=m^i b_i(\mathcal I) &&(i<c),\\
 b_c(\mathcal I^m\mathcal J)&=m^c b_c(\mathcal I)+(m^c/N)[C]\\
 &=m^c z_c+(m^c a/N)L^c .
 \end{aligned}
\]
The earlier coefficients remain integral and the multipliers positive.
The initial zero steps can be skipped, taking $N_i=1$ and $a_i'=0$.
Induction proves the assertion.
\end{proof}

\subsection{The graph and its Schubert columns}

Let $r,s\ge1$, $d=rs\le g$ and $G=\operatorname{Gr}(r,r+s)$
parametrize $r$-planes. Write $S$ for the universal subbundle and
$Q$ for the universal quotient on $G$. For a partition $\lambda$
with at most $r$ parts, each at most $s$, write $|\lambda|$ for
the sum of its parts and $s_\lambda$ for the Schur polynomial in
$r$ variables. Write $\sigma_\lambda=s_\lambda(S^\vee)$, evaluated
on Chern roots. We use the Schubert basis theorem, Giambelli formula
and complementary-partition duality \cite[Chapter~14]{FultonFive}.
For the relative duality formula see also Darondeau and Pragacz
\cite[Theorem~2.5]{DP31}. In particular the rectangle $(s^r)$
represents a rational point. The product cell decompositions on
$G$ and $G^2$ give the corresponding Tate decomposition over $k$.
Indeed the products of Schubert classes generate by localization
on the cells and are independent by the dual pairings. Thus the
sum of dual exterior products equals the diagonal, as it acts by
the identity on the Schubert basis.

\begin{lem}[Graph formula]\label{graph31}
Let $L_1,\ldots,L_r$ be ample integral divisors on $A$. For any
$\mathcal I$ as above and all sufficiently large integers $t$, there
is a dominant rational map $f:A\dashrightarrow G$ with
\[
 f^*\sigma_\lambda=
 \pi_*\bigl(s_\lambda(t\pi^*L_1-E,\ldots,t\pi^*L_r-E)\cap[B]\bigr).
\]
For $i=|\lambda|>0$ this gives, with $P_{\lambda j}$ defined by
$s_\lambda(x_1+u,\ldots,x_r+u)=\sum_j P_{\lambda j}(x)u^j$,
\begin{equation}\label{eqgrass31}
 f^*\sigma_\lambda=t^i s_\lambda(L_1,\ldots,L_r)
   -\sum_{j=1}^i t^{i-j} P_{\lambda j}(L_1,\ldots,L_r)b_j(\mathcal I).
\end{equation}
In particular $P_{\lambda i}=s_\lambda(1,\ldots,1)>0$.
\end{lem}
\begin{proof}
Take the line bundles $M_a=\mathcal O_B(t\pi^*L_a-E)$, globally
generated for large $t$ by sections of $\mathcal I(tL_a)$ on $A$, by Serre generation and pullback to the blowup.
Choose $r$ general vectors $v_a$ of $r+s$ such sections, one vector
per bundle. On $B\times G$ impose $v_a\bmod S=0$ for all $a$.
These equations form a section of $\bigoplus_a M_a\boxtimes Q$.

To check its fundamental cycle, let $T$ be the affine parameter
space of all the vectors. Over $B\times G$ the universal incidence
is a vector bundle of rank $\dim T-rs$, by generation. Its
dimension is $\dim T+g$. Inside it the locus where the vectors
are dependent has dimension at most $\dim T+g-1$, since after
trivialization their values in the selected plane form an arbitrary
square matrix. The same dimension bound holds over the inverse
image in $B$ of the center. The incidence dominates $T$ since
any $r$ vectors lie in some $r$-plane. The fiber dimension theorem
now bounds both bad loci in a general fiber by $g-1$. The good
part is the graph of the span map on an open in $A$, reduced by
elimination with an invertible minor. Each component of the fiber
has dimension at least $g$ by the number of equations. Thus the
graph closure is the only component and has generic multiplicity
one. The localized top Chern class pushes to its fundamental
cycle, since it is supported on this fiber, has dimension $g$
and has multiplicity one on the smooth graph open
\cite[\S14.1]{FultonFive}. This argument avoids a smoothness
assumption on the blowup.

For independent formal variables $x_a$ and Chern roots $y_b$ of
$Q$ put
\[
 F_\lambda(x)=\int_G \sigma_\lambda
                   \prod_{a=1}^r\prod_{b=1}^s (x_a+y_b).
\]
This is a symmetric polynomial of degree $|\lambda|$ with each
variable of degree at most $s$. It equals $s_\lambda(x)$.
Indeed, specializing $x$ to the roots of $S^\vee$ on a first
copy of $G$ makes the product the diagonal class on $G^2$.
The natural map from the first subbundle to the second quotient
vanishes exactly on the diagonal, with independent equations in
the affine matrix charts. Integration over the second copy thus
gives $\sigma_\lambda$ on the first. This specialization is
injective on the indicated polynomial space. The Schur polynomials
in the rectangle form a basis there, by triangularity with the
monomial symmetric functions, and their specializations form the
Schubert basis. Evaluating the identity at $x_a=c_1(M_a)$ proves
the formula by proper pushforward along the graph. Expansion gives
\eqref{eqgrass31}, with the stated sign from the definition of $b_j$.
Positivity follows from the tableau formula, which includes the
tableau with row $a$ filled by $a$.

Finally the pairing of the rectangular column with $L^{g-d}$
is a polynomial in $t$ with leading coefficient
$\deg(L^{g-d}\prod_a L_a^s)>0$ by ampleness. If the image were
proper, the point class on the split Grassmannian could be
represented by a rational point outside the image closure, making
this column zero. Such a point exists by the rational affine cell
and infinitude of $k$. This proves dominance for all large $t$.
\end{proof}

\subsection{The simultaneous test}

Assume the following numerical independence for the chosen ample
divisors. For every $0\le i\le d$, require
\begin{equation}\label{admiss31}
 \bigl\{s_\lambda(L_1,\ldots,L_r):|\lambda|=i,\
                       \lambda\subseteq(s^r)\bigr\}
 \quad\text{linearly independent modulo numerical equivalence.}
\end{equation}
Here the list is indexed by partitions, so repeated classes violate
the condition. The following theorem keeps the source, the target
and the graph fixed during every subsequent field extension.

\begin{thm}[Simultaneous test by a fixed Grassmannian]\label{univ31}
Under \eqref{admiss31}, let $z_i\in\mathrm{CH}^i(A)$ be arbitrary
for $1\le i\le d$. There is a dominant rational map
$f:A\dashrightarrow G$ whose transpose graph is a split inclusion
of rational Chow motives. For every extension $F/k$ and every
adequate quotient over $F$, the following are equivalent.
\begin{enumerate}
\item All $(z_i)_F$ belong to the ordinary divisor algebra in the quotient.
\item All Schubert columns of $f_F$ belong to that algebra.
\item Some retraction of the graph inclusion gives a Lefschetz projector.
\item The particular retraction constructed below gives a Lefschetz projector.
\end{enumerate}
Consequently, for any one such quotient over $k$, every split dominant
graph to $G$ admits a Lefschetz retraction projector if and only if
$\mathrm{CH}^i_\sim(A)=\mathsf L^i_\sim(A)$ for all $0\le i\le d$.
\end{thm}
\begin{proof}
Use the ideal of Lemma~\ref{segre31} and the graph of
Lemma~\ref{graph31}. In degree $i$ choose complementary ordinary
divisor polynomials $w_\mu$ pairing dually with the numerical
list \eqref{admiss31}. This is possible by the perfect pairing
in Lemma~\ref{r19:projsplit}. Put $u_\lambda=f^*\sigma_\lambda$.
The matrix of degrees $\deg(w_\mu u_\lambda)$ has leading term
$t^i$ times the identity by \eqref{eqgrass31}. Choose $t$ large
enough for invertibility in every degree. Inverting these rational
matrices gives rows $v_\mu$ in the span of the $w_\mu$ pairing
dually with the actual columns. They define a left inverse in the
Tate decomposition since the pairings are scalars and maps between
different Tate degrees vanish. Its projector is
$\sum_{\lambda}v_\lambda\times u_\lambda$. The pairings persist
over $F$ and in every adequate quotient, proving $(2)\Rightarrow
(4)\Rightarrow(3)$. The triangular formula \eqref{eqgrass31} proves
$(1)\Leftrightarrow(2)$ by induction. At step $i$ any one partition
of size $i$ gives coefficient $-s_\lambda(1,\ldots,1)N_i\ne0$
on $(z_i)_F$.

Let $q$ be any projector as in (3). In degree $i$ the rows
$({}^tq)_*v_\mu$ are ordinary divisor polynomials by Kahn's
Theorem~1 \cite{KahnCL}. They still pair dually with the columns
since $q_*u_\lambda=u_\lambda$. In particular they are independent
numerically. Choose divisor polynomials $\alpha_\lambda$ dual to
these rows over $F$, using Lemma~\ref{r19:projsplit} again. Then
$q_*\alpha_\lambda$ is in the span of the columns and pairs with the
$v_\mu$ exactly as $u_\lambda$ does. Thus it equals $u_\lambda$ in
the quotient and is Lefschetz. This proves $(3)\Rightarrow(2)$.

For the final assertion use the construction with one arbitrary
class and all others zero. Conversely for an arbitrary split graph
in the stated quotient whose columns are all Lefschetz, a retraction
gives numerical independence of the columns. Dual rows can again
be chosen in the divisor algebra by the perfect pairing, giving
the desired projector.
\end{proof}

There are ample divisors satisfying \eqref{admiss31} on any product
of $r$ abelian varieties of dimensions at least $s$. First take the
pullbacks $D_a$ of ample divisors on the individual factors.
The monomials of exponents between zero and $s$ are independent
in each degree by pairing with their complementary monomials,
taking complements in the dimensions of the factors. Thus the
Schur lists are independent. For any very ample $L$ the divisors
$L_a=mD_a+L$ are ample, and the same minors remain nonzero for
large $m$ by their leading terms.

In particular any finite collection of cycle membership questions
on arbitrary abelian varieties over the same infinite field can be
tested by one graph after enlarging the source. Group the data by
codimension, taking a separate factor for each positive-codimension
class and adding the pullbacks of the classes in each degree. Pullback
along the corresponding coordinate inclusion with all other entries
zero recovers each original class. Both operations preserve the
divisor algebra over every extension. If the greatest codimension
is at most $rs$, adjoining $r$ additional abelian factors of dimensions
at least $s$ supplies \eqref{admiss31} by the same construction.
This applies in particular to any finite list of specified projectors
by treating each as a class on the corresponding square.

\subsection{A test after adjoining one parameter}

There is a uniform version for rational equivalence over a finite
field. It changes the field where the graph is drawn, while the
cycle membership question remains over the original field.

\begin{cor}\label{parameter31}
Let $k$ be any field, with $A$, $r$, $s$ and ample divisors as in
\eqref{admiss31}. For any list $z_i$ as in Theorem~\ref{univ31}
there is a single dominant split graph over $k(u)$, with $u$
indeterminate, such that for every $F/k$ the following are equivalent.
\begin{enumerate}
\item All $(z_i)_F$ lie in the ordinary divisor algebra in rational Chow.
\item Over $F(u)$ the graph admits a Lefschetz projector with its
specified inclusion in rational Chow.
\end{enumerate}
\end{cor}
\begin{proof}
The independence survives extension by the complementary pairings.
Apply Theorem~\ref{univ31} over $k(u)$. For any smooth projective
$Y/F$, restriction
$\mathrm{CH}^*(Y)_\Q\to\mathrm{CH}^*(Y_{F(u)})_\Q$
is an isomorphism. Indeed cycles over the generic point spread
to the affine line by closure, and homotopy invariance identifies
the Chow groups on the line bundle with those on $Y$
\cite[\S\S1.8,3.3]{FultonFive}. For injectivity a rational
equivalence on the generic fiber spreads over a nonempty open
of the line, by taking the closures of the subvarieties bearing
the finitely many rational functions and discarding the finitely
many fibers supporting the discrepancy. Restrict to a closed
point of that open by the Cartier fiber pullback. Push back down
to $Y$ and divide by the degree of the point. This proves injectivity
even if the open has no rational point. As the isomorphism preserves
products and codimensions, it also identifies the ordinary divisor
algebras, giving the result.
\end{proof}

\section{The Grassmannian of lines and a negative case for every graph}
\label{grfour31sec}

Take $A/\C$ of dimension $g\ge4$ and $G=\operatorname{Gr}(2,4)$,
the Grassmannian of lines in projective three-space. There is a
sharp difference between the divisor ranks one and two. In rank
at least two, a single graph can test all four degrees. In rank
one, even an abstract Lefschetz summand need not admit any
Lefschetz realization by a dominant graph.

\subsection{Independence and existence of split graphs}

Let $N^i(A)$ be the rational group of cycles modulo numerical
equivalence and $\rho_A=\dim N^1(A)$. Set $\theta$ equal to a
very ample divisor class.

\begin{prop}\label{grrank31}
If $\rho_A\ge2$, condition~\eqref{admiss31} holds for a suitable
pair of ample classes. For every $A$ as above, a dominant rational
map to $G$ with split transpose graph exists precisely when
$\dim N^2(A)\ge2$. If $\rho_A=1$, every rational plane in $N^2(A)$
containing $\theta^2$ occurs as the middle image of such a graph.
\end{prop}
\begin{proof}
The only multiplicity greater than one in the Schubert basis is
in codimension two. The two Schur polynomials, evaluated at $x,y$,
are $xy$ and $x^2+xy+y^2$. In rank at least two choose a divisor
$D$ independent of $\theta$. The classes $\theta^2,\theta D$ are
independent by hard Lefschetz on $H^2$ and the equality of numerical
and Betti equivalence on $A$ \cite{HodgeFive,LiebermanFive}.
For $x=\theta$ and $y=m\theta+D$ the exterior product of the
two columns in $\bigwedge^2 N^2(A)$ has leading term
$m^2\theta^2\wedge(\theta D)$. Indeed $xy=m\theta^2+\theta D$
and the other column is
$(m^2+m+1)\theta^2+(2m+1)\theta D+D^2$.
For large $m$ both classes $x,y$ are ample. All remaining Schur
polynomials have positive degree against a complementary power of
$\theta$, by ampleness and their nonnegative coefficients. Thus
Theorem~\ref{univ31} applies.

Necessity of the dimension bound follows by passing the splitting
to numerical motives. In rank one fix any plane
$\langle\theta^2,z\rangle$ as in the statement and lift $z$ to
Chow. Apply Lemma~\ref{segre31} with $z_2=z$ and the other classes
zero. Put $C=b_2(\mathcal I)=N_2z+a_2'\theta^2$. With
$L_1=\theta$ and $L_2=2\theta$ the two columns in
Lemma~\ref{graph31} are
\[
                 2t^2\theta^2-C,\qquad 7t^2\theta^2-3C .
\]
Their determinant in the basis $\theta^2,C$ is $t^2$. The
other columns are nonzero numerically for large $t$, by their
leading coefficients. In each degree the independent columns
admit complementary dual cycles by the definition of numerical
equivalence. Lifting these cycles to Chow gives a left inverse
since their degrees of intersection are unchanged.
\end{proof}

\subsection{Two-dimensional Betti images}

The obstruction in rank one can be read off even for targets
that are not sums of Tate motives. For a polarization of $A$
let $\psi$ be its alternating form on $V=H_1(A,\Q)$ and set
\[
 H=\operatorname{Cent}_{\operatorname{Sp}(V,\psi)}
                      (\operatorname{End}^0(A)).
\]
The argument of Lemma~\ref{r19:projsplit} applies to Betti
realization as well. Thus $H$ is reductive, the invariants
on every power are the rational divisor polynomials in
cohomology, and Lefschetz correspondences act $H$-equivariantly.

\begin{lem}\label{grchar31}
If $\operatorname{End}^0(A)$ is commutative, $H$ has no
nontrivial rational algebraic character $H\to\mathbb G_m$.
\end{lem}
\begin{proof}
The commutative semisimple algebra of endomorphisms acts by
commuting normal operators for the positive metric associated
to the polarized complex structure. Indeed its Rosati involution
is the adjoint for this metric, since the endomorphisms commute
with the complex structure. Complexifying the real space with
the associated Hermitian metric gives simultaneous eigenspaces.
On their eigenvalues the adjoint acts by complex conjugation.
The symplectic form pairs an eigenspace only with that indexed
by the conjugate embedding, by the adjoint identity for $\psi$.
Hence $H_\C$ is the product of symplectic groups for real
embeddings and general linear groups for conjugate pairs, the
latter acting dually on the two spaces of each pair.

A character of this product is a product of powers of the
determinants on the general linear factors. Indeed the symplectic
and special linear groups are generated by their root subgroups,
on which every character is trivial. Complex conjugation sends
each of the chosen determinant characters to its inverse by
interchanging the paired spaces. An invariant exponent therefore
equals its negative and is zero.
\end{proof}

Positivity supplies a fixed quotient line in the graph image. The character calculation controls its kernel.

\begin{thm}[Rank two in the graph image]\label{grall31}
Suppose $\operatorname{End}^0(A)$ is commutative. Let
$f:A\dashrightarrow X$ be dominant with $X/\C$ smooth projective
and $1\le i\le\dim X$. Suppose $\dim H^{2i}(X,\Q)=2$ and the
Betti graph pullback is injective in this degree. If its image
in degree $2i$ is the image in that degree of a numerical
Lefschetz projector, the entire plane consists of cohomological
divisor polynomials. In particular $\dim\mathsf L^i_{\rm num}(A)
\ge2$.

For a split graph inclusion from $h(G)$, in Chow or in any
adequate quotient, existence of a Lefschetz projector with that
inclusion is equivalent to membership of every Schubert column
in the corresponding divisor algebra. When $\rho_A=1$, no such
graph inclusion admits a Lefschetz projector even numerically.
\end{thm}
\begin{proof}
Write $U$ for the two-dimensional image. It is $H$-stable by
equivariance of the putative projector. The functional
$x\mapsto\int_A x\theta^{g-i}$ is $H$-invariant and nonzero on
$U$. To see nonvanishing, take the $i$th power of a very ample
class on $X$ and intersect on a resolution of the graph. The
pullbacks of $i$ general hyperplanes cut properly and meet the
open of the graph above which the projection to $A$ is an
isomorphism. Indeed the image of this open under the other
projection contains a dense open by dominance. General linear
sections of codimension $i$ meet it, and on the smooth locus
of the dominant map over that open the preimage has dimension
$g-i$. Hence a nonzero effective cycle survives pushforward and
has positive degree against $\theta^{g-i}$.

The kernel of the functional in $U$ is a rational one-dimensional
representation, thus trivial by Lemma~\ref{grchar31}. The quotient
is also trivial. Complete reducibility makes $U$ a sum of two
trivial representations, proving the first assertion.

For $X=G$, passing a splitting to numerical motives gives
injectivity on Betti cohomology, since the numerical pairings of
the Tate rows and columns give the identity. The preceding argument
handles the middle degree. In each other degree the same positive
functional is nonzero on a one-dimensional stable space and hence
identifies it with the trivial representation. All the numerical
columns are therefore divisor polynomials. They have dual divisor
rows by the perfect pairing in Lemma~\ref{r19:projsplit}. As in
the proof of Theorem~\ref{univ31}, applying the projector to
divisor polynomials then recovers the actual columns in the
quotient. Conversely, divisor columns have dual divisor rows by
the same pairing and give the required projector. For $\rho_A=1$
the space $\mathsf L^2_{\rm num}(A)$ is spanned by $\theta^2$,
contradicting the first assertion.
\end{proof}

\subsection{A Weil fourfold with the two different answers}

For a concrete application take a polarized complex abelian
fourfold of Weil type for an imaginary quadratic field $K$,
with $\operatorname{End}^0(A)=K$. Thus the two embeddings act
on the tangent space with equal multiplicity. Assume its plane
of Weil classes is algebraic. This holds for the classical
examples in Example~\ref{ex:viiiweil}. For discriminant one
see also Floccari and Fu \cite[Theorem~1.1 and its new proof]{FF31},
crediting Markman. The general algebraicity input for arbitrary
discriminant is Markman's preprint \cite[Corollary~1.6.1]{Mark31}.
We isolate this input so the special examples need no extension
of the classical theorems.

\begin{cor}\label{weil31}
For such an $A$, the abstract Chow motive $h(G)$ is isomorphic
to a summand of $h(A)$ defined by a Lefschetz projector. There
exist dominant rational maps $A\dashrightarrow G$ with split
graph inclusion. Yet for every such graph and every retraction
the resulting projector fails to be Lefschetz even numerically.
\end{cor}
\begin{proof}
Rosati on $K$ is conjugation, so the self-adjoint part is
$\Q$, giving $\rho_A=1$. The two determinant lines in
Example~\ref{ex:viiiweil} give a rational plane with perfect
pairing, independent of $\theta^2$ by their exterior degrees.
The interpolation argument there works for any such $K$. Choose
$\alpha\in K^\times$ with $\alpha/\bar\alpha$ not a root of unity.
This is possible since the roots of unity in $K$ are finite and
each condition $\alpha=\zeta\bar\alpha$ cuts out a proper rational
linear subspace. The two outside eigenvalues in degree four
are selected by a rational polynomial, giving a numerical
Lefschetz projector. Lift the algebraic determinant plane and
its dual rows as in the example, using O'Sullivan's section.
Together with the other four Tate degrees this gives the abstract
summand. Proposition~\ref{grrank31} supplies split graphs because
$\dim N^2(A)\ge3$. Theorem~\ref{grall31} rules out a Lefschetz
projector for every one of these inclusions.
\end{proof}

In fact the usual graph pairing of
Proposition~\ref{p:viiigram} is nonsingular for these split maps.
The outside degree pairings are nonzero by positivity, and the
degree-one and degree-three columns are positive multiples of
$\theta$ and $\theta^3$ in cohomology by hard Lefschetz and
$\rho_A=1$. The cup form on rational Hodge classes in degree four
is positive definite. The primitive degree-two rational Hodge
classes vanish by $\rho_A=1$, leaving $\Q\theta^2$ and the
primitive degree-four Hodge classes, both positive by the Hodge
index and Hodge--Riemann relations \cite{HodgeFive}.
Hence the middle columns have nonsingular Gram matrix.
The failure of Lefschetz membership persists for the normalized
projector itself.

For completeness, one can check the endomorphism hypothesis in a
concrete family without assuming a description of its generic Hodge
group. Take the classical Weil domain for $K=\Q(\sqrt{-1})$
\cite[\S2]{GeemenVIIIb}, on $\C^4$ with lattice $\Z[\sqrt{-1}]^4$
and Hermitian form $h$ of matrix $\operatorname{diag}(1,1,-1,-1)$,
linear in the second entry. For a positive two-plane $W$, take
the complex structure acting by $\sqrt{-1}$ on $W$ and by
$-\sqrt{-1}$ on $W^{\perp_h}$. The imaginary part of $h$ is
integral on the lattice, invariant under this complex structure
and positive when evaluated on a nonzero vector and its image.
The Riemann bilinear relations give a polarized abelian fourfold.
Scalar multiplication by $\sqrt{-1}$ has multiplicities two and
two, and the Hermitian determinant is one.

The commutant of all these complex structures in rational linear
endomorphisms is $K$. Near $W_0=\C^2\oplus0$, write the positive planes as graphs of $tX$ for arbitrary
complex two-by-two matrices $X$ and small real $t$. With $J_X(t)$
the corresponding structure, the orthogonal complement is the
graph in the opposite direction of $tX^*$. Differentiating
the change of basis gives
\[
 J_X'(0)=
 \begin{pmatrix}0&-2\sqrt{-1}X^*\\2\sqrt{-1}X&0\end{pmatrix}.
\]
A common real endomorphism commutes with all matrices of the form
$\left(\begin{smallmatrix}0&U^*\\ U&0\end{smallmatrix}\right)$
for complex $U$. Taking $U=I$ forces the block form
$\left(\begin{smallmatrix}D&B\\B&D\end{smallmatrix}\right)$
with real-linear blocks. Commutation for all $U$ then gives
$DU=UD$ and $BU=U^*B$. The former forces $D$ to be a complex
scalar. For the latter, $B$ commutes with both diagonal coordinate
projections, hence is block diagonal in the two coordinates.
Taking the two off-diagonal matrix units successively forces
both diagonal entries of $B$ to vanish. Rationality relative to the
lattice now puts the scalar in $K$.

For each rational endomorphism outside $K$ the commutation equations
define a proper real analytic subset of the connected domain of
positive planes, the matrix ball $\{X:I-X^*X>0\}$. Such a subset
is closed with empty interior. The Baire category theorem excludes
the union of these countably many sets from covering the domain.
At a remaining point every rational endomorphism of the abelian
variety belongs to $K$, and scalar multiplication supplies $K$.
The algebraicity input is the classical discriminant-one case
cited in Example~\ref{ex:viiiweil}.

\section{Parity of algebraic images and graphs to even quadrics}
\label{quadrics32}

We separate two issues in Question~6.3 of Kahn \cite{KahnCL}.
For a fixed graph, the action of the Lefschetz group restricts the
possible ranks. To show that a negative result is nonvacuous we must
also construct graphs with split inclusions. The first argument applies
to arbitrary spaces of algebraic classes. The second treats all split
even quadrics. Throughout this section $A$ is a complex abelian variety
of dimension $g$, $\theta$ is a very ample class, $N^i(A)$ denotes
codimension-$i$ cycles modulo numerical equivalence over $\Q$, and
we identify these classes with their Betti images by
\cite{LiebermanFive}. Write $L_i\subset N^i(A)$ for the subspace
of divisor polynomials and $\rho_A=\dim N^1(A)$.

\subsection{A parity constraint in every degree}

Use the group $H$ on $V=H^1(A,\Q)$ from the proof of
Theorem~\ref{grall31}. We take the centralizer of the rational
endomorphism algebra in the symplectic group, using the polarization
to pass between homology and cohomology. In particular the $H$-fixed
classes in even cohomology are the divisor polynomials by the
invariant calculation of Lemma~\ref{r19:projsplit}.

\begin{prop}[Parity of the moving part]\label{parity32}
Suppose $\operatorname{End}^0(A)$ is commutative. For any rational
$H$-stable subspace $U\subset N^i(A)$ one has
\[
             \dim U-\dim(U\cap L_i)\in 2\mathbb Z_{\ge0}.
\]
If $U$ contains the graph pullback of a power of an ample class in
degree $i$ under a dominant rational map to a smooth projective
variety of dimension at least $i$, then $U\cap L_i\ne0$.
In particular, when $\rho_A=1$, every such $U$ containing the
specified graph pullback has odd dimension.
\end{prop}
\begin{proof}
Write $D=\operatorname{End}^0(A)$. Let $N$ be the kernel of the
action of $H$ on $U$. The Hodge circle, acting by $z$ and $\bar z$
on the two Hodge summands of $V_\C$ for $|z|=1$, lies in $N(\R)$.
Indeed it preserves the polarization, commutes with $D$, and acts
trivially on type $(i,i)$. Consequently
$\operatorname{End}_N(V)=D$. One inclusion holds by definition
of $H$. For the other, a rational map commuting with the circle
preserves the Hodge decomposition. Dualize and clear denominators
on the homology lattice. The resulting complex linear map on the
universal cover descends to a holomorphic group endomorphism, which
is algebraic since the tori are projective. This also proves the
claim with the contravariant action on cohomology. Commutants
commute with extension of scalars here, since the defining linear
equations are the coefficients of the coaction.

Over $\C$ the group $H$ is a product of symplectic and general
linear groups as in Lemma~\ref{grchar31}. On each eigenspace of
$D_\C$ of dimension at least two, the projection of $N_\C$ cannot
act by scalars. Otherwise all endomorphisms of that eigenspace,
extended by zero, would commute with $N_\C$, whereas $D_\C$ acts
there by scalars. This applies also to either member of a paired
general linear block. The commutators of $N_\C$ with the corresponding
simple derived factor lie in their intersection by normality. They
have positive-dimensional Zariski closure after taking the subgroup
they generate. Indeed a finite
image of the commutator map on the connected factor would be
constant, forcing scalar action by irreducibility. This closure
is normal in the derived factor because conjugation preserves the
commutators in question. Simplicity of
the Lie algebra of $\mathrm{SL}_r$ or $\mathrm{Sp}_{2r}$ now gives
the whole factor. Thus $N$ contains the derived group of $H$.

The action on $U_\C$ therefore splits into characters of the
determinants of the general linear factors. Complex conjugation
inverts these determinants. Each nonzero weight occurs with its
negative and with equal multiplicity, since $U$ is rational.
The zero weight space is precisely $(U\cap L_i)_\C$. This proves
the parity assertion. Now assume the graph hypothesis.
Integration against $\theta^{g-i}$
is a nonzero invariant functional on $U$ by the positivity argument
in Theorem~\ref{grall31}. Complete reducibility gives a fixed
line. In Picard number one $L_i=\Q\theta^i$, proving the claim.
\end{proof}

For example, let a smooth projective target have a rational Chow
motive that is a sum of Tate motives. For a split transpose graph
with a Lefschetz projector its degree-$2i$ image is algebraic,
$H$-stable, and of dimension the target's $2i$th Betti number.
Thus in Picard number one a single positive even Betti number in
even degree excludes such a projector, provided $D$ is commutative.
This applies to flag varieties with such a multiplicity, by their
Schubert cells. It makes no assertion that the given graph splits.

\subsection{The two middle columns on an even quadric}

Fix an integer $p\ge1$ with $2p\le g$ and a complex vector
space $W$ of dimension $p+1$. We use the convention that
projective bundles parametrize lines. In
$\mathbb P(W\oplus W^\vee)$ consider the quadric
$Q=\{[x:y]:y(x)=0\}$ of dimension $2p$. This model suffices because a nonsingular
quadratic form in $2p+2$ variables over $\C$ is an orthogonal sum
of $p+1$ hyperbolic planes. Write $h$ for its hyperplane
class and $\Lambda=\{x=0\}$. The split quadric has one Tate summand
in each codimension from zero through $2p$ with a second one in
codimension $p$. This follows by iterating the isotropic quadric
decomposition of Rost recalled in \cite[Introduction]{Brosnan32},
ending with two points. Its rational Chow basis consists of the
powers of $h$ and $[\Lambda]$: the powers pair to degree two, whereas
$\deg([\Lambda]h^p)=1$. Proportionality of $[\Lambda]$ to $h^p$
would force self-intersection $1/2$, impossible for an integral cycle.

\begin{thm}[Existence and Lefschetz splittings]\label{quad32}
A dominant rational map $A\dashrightarrow Q$ with split transpose
graph in rational Chow motives exists exactly when
$\dim N^p(A)\ge2$. Every plane in $N^p(A)$ containing $\theta^p$
occurs as the middle image of such a map. If $\operatorname{End}^0(A)$
is commutative, a split dominant graph admitting a Lefschetz projector
exists exactly when $\rho_A\ge2$. In this last case we can choose
all graph columns to be divisor polynomials in Chow.
\end{thm}
\begin{proof}
We first give a construction with two adjustable line bundles.
On $\mathbb P(W)$ write $\mathcal U=\mathcal O(-1)$ for the
tautological line and $\mathcal K$ for its annihilator in the
constant bundle $W^\vee$. Put
\[
 Y=\mathbb P_{\rm lines}(\mathcal U\oplus\mathcal K),
 \qquad u=c_1(\mathcal U^\vee),\qquad H'=c_1(\mathcal O_Y(1)).
\]
The map $q:Y\to Q$ forgets the line in $W$. It is an isomorphism
off $\Lambda$, since $x$ there determines the line. By the
projective bundle formula there is a unique homogeneous polynomial
$P(U,V)$ of degree $p$ with $q^*[\Lambda]=P(u,H')$. It is nonzero
since $q_*q^*$ is the identity. On the section defined by $\mathcal U$
one has $H'=u$ and the image misses $\Lambda$. Hence $P(1,1)=0$.
In particular $P(1,T)$ is not a multiple of $T^p$.

On a blowup $\pi:B\to A$ as in Section~\ref{grass31sec}, let
$\ell=t\pi^*\theta-E$ be very ample for $t$ large, and take
$R$ pulled back from a very ample class on $A$. Use $p+1$ general
sections of $\ell$ to obtain a rational map to $\mathbb P(W)$.
Its graph closure $B_1\subset B\times\mathbb P(W)$ is cut out, as
a fundamental cycle, by the vanishing of the section modulo
$\mathcal U$. Indeed, for a globally generated bundle of rank $p+1$
a general section has zero scheme of dimension at most the base
dimension minus $p+1$: the incidence at each point imposes $p+1$
independent linear conditions. Above that zero scheme, adjoining
a line adds only $p$ dimensions, leaving no further component of
the expected dimension. Off it the graph has multiplicity one.
The top Chern class of the rank-$p$ quotient thus gives the
fundamental cycle, as in Lemma~\ref{graph31}. Pushing along the
projective factor gives
\[
       (\pi_1)_*(u^j\cap[B_1])=\ell^j\cap[B]
                     \qquad (0\le j\le p),
\]
where $\pi_1:B_1\to B$ is projection. Indeed the top Chern
polynomial of $(W/\mathcal U)\otimes\mathcal O(\ell)$ is
$\sum_{i=0}^p u^i\ell^{p-i}$.

Over $B_1$ choose a general section of
$\mathcal F\otimes\mathcal O(u+R)$, where
$\mathcal F=\mathcal U\oplus\mathcal K$ is pulled back to $B_1$.
This bundle is generated. After twisting by $u$ the first summand
is trivial and the second is generated by contractions of alternating
forms on $W$ with the tautological vector. We obtain a rational
map to $Y$ with first component generically nonzero. The same
incidence argument gives the graph $B_2$ over $B_1$. For projection
$\pi_2:B_2\to B_1$ one has
\[
       (\pi_2)_*((H')^j\cap[B_2])=(u+R)^j\cap[B_1]
                          \qquad(0\le j\le p).
\]
On the projective bundle of lines the graph class is
$\sum_{i=0}^p c_i(\mathcal F/\mathcal O(-1))(u+R)^{p-i}$.
Multiply by $(H')^j$ and expand $c_i$ as
$\sum_{a=0}^i c_a(\mathcal F)(H')^{i-a}$. For $i+j\ge p$
the pushforward of $c_i(H')^j$ is the component of degree $i+j-p$
of $c(\mathcal F)c(\mathcal F)^{-1}$ by fiber integration.
Indeed the projective bundle projection sends $(H')^{p+b}$ to
the degree-$b$ part of $c(\mathcal F)^{-1}$ for $b\ge0$ and
kills powers of degree less than $p$. All required indices occur since
$i+j-p\le i$ for $j\le p$. Thus only $i=p-j$ contributes and
its coefficient of $(u+R)^j$ is one. For
$i+j<p$ it vanishes. For $j>p$ the same expansion truncated at
$a=i$ still gives a polynomial in $u,R$.

The two choices can be made so that $B_2\to Q$ is dominant.
At a fixed smooth point outside the exceptional locus, prescribe
the first map to have differential of rank $p$ by very ampleness.
On the kernel of that differential prescribe a differential of rank
$p$ in the fiber direction, possible since $g-p\ge p$. Indeed
sections of $\mathcal O(R)$ pulled back from $A$ separate first
jets there, and the indicated generators span the fiber before
projectivizing. The first component can be kept nonzero. Both
maximal rank requirements are nonempty open conditions, so they
hold together with the dimension bounds above. Let $f:A\dashrightarrow Q$ be the resulting rational map. The
differential has rank $2p$ where the first component is nonzero
and $q$ is an isomorphism, so $f$ is dominant. The proper map
$B_2\to A\times Q$ agrees with the graph of $f$ on a dense open
of $A$. It therefore pushes $[B_2]$ to the graph cycle with
multiplicity one. The projection formula allows us to compute the
action of the transpose graph on this model.

Let $z$ lift a second generator of the prescribed plane. Use
Lemma~\ref{segre31} with $L=\theta$, $b_j=0$ for $j<p$ and
$b_p=N z+a\theta^p$, $N>0$. Take $R=m\pi^*\theta$ for a
positive integer $m$. The class $h$ pulls back to $H'$.
For $0\le j\le p$ the two bundle computations therefore replace
$u^j(H')^{p-j}$ by $\ell^j(\ell+R)^{p-j}$ on $B$. Its term
free of $E$ pushes to $t^j(t+m)^{p-j}\theta^p$. Terms with
$E^i$ for $0<i<p$ have zero pushforward and the last term
$(-E)^p$ pushes to $-b_p$. By linearity this gives
\[
 f^*h^p=(t+m)^p\theta^p-b_p,\qquad
 f^*[\Lambda]=P(t,t+m)\theta^p .
\]
Here $f^*$ denotes the transpose graph action. The coefficient
of $\ell^p$ in $P(\ell,\ell+R)$ is $P(1,1)=0$, which explains
the absence of the exceptional term in the second column. Choose
$m$ avoiding the finitely many roots of $P(t,t+m)$. These two
columns are independent. In other degrees the single column is
nonzero by positivity, as in Theorem~\ref{grall31}. Explicitly,
for $0\le i\le2p$ a general intersection of $i$ hyperplanes on
$Q$ meets the open over which the graph is the image of the
domain of $f$. Its pullback has a component of dimension $g-i$
meeting that domain. Intersecting its pushforward on $A$ with
$\theta^{g-i}$ gives positive degree. Complementary
numerical dual rows lift to Chow and still pair to the identity.
Since the target is a sum of Tate motives this is a left inverse.
Conversely any splitting gives two independent middle columns
numerically.

It remains to produce a Lefschetz splitting for $\rho_A\ge2$.
Take $B=A$ with $\ell=\theta$, and let $R=m\theta+D_0$ with
$D_0$ an integral divisor class independent of $\theta$ numerically.
The graph pushforwards in all degrees are now divisor polynomials,
by the preceding projective bundle calculations and $u^{p+1}=0$.
Write $P(U,V)=\sum_j a_j U^j V^{p-j}$, and let $j_0>0$ be the
first positive index with $a_{j_0}\ne0$. Put $T=m+1$. Subtract
$a_0 f^*h^p$ from the second middle column. Its exterior product
with the first, in the order first then second, has leading term
\[
 -j_0a_{j_0}T^{2p-j_0-1}\,\theta^p\wedge(\theta^{p-1}D_0).
\]
Indeed the contributions with one $D_0$ have coefficients $p-j_0$
and $-p$, and higher indices give lower powers of $T$. The wedge
is nonzero by hard Lefschetz and \cite{HodgeFive,LiebermanFive}.
For large $m$ the class $R$ is very ample and the two columns
are independent. To see that the rows can be chosen in the
divisor algebra, use the invariant description in the proof of
Lemma~\ref{r19:projsplit}. The pairing between degrees $2i$
and $2g-2i$ is perfect and $H$-invariant. Complete reducibility
implies perfect pairing on the fixed spaces, since the trivial
representation pairs trivially with every nontrivial irreducible.
Those spaces consist of divisor polynomials. Take complementary
dual rows there and lift them by the same polynomials in Chow.
The resulting pairings are degree pairings and hence unchanged.
The composite on $h(Q)$ is the identity, and its reverse composite
is a sum of exterior products of divisor polynomials, as required.
In Picard number one, under the commutativity assumption,
Proposition~\ref{parity32} excludes a Lefschetz graph projector.
\end{proof}

This proves Theorem~\ref{introquad32}. For $p=2$ the quadric is
the Pl\"ucker model of $\operatorname{Gr}(2,4)$. In higher
dimension the construction uses the two rulings directly.
Whenever $\rho_A=1$, $\operatorname{End}^0(A)$ is commutative and
$\dim N^p(A)>1$, there are split dominant graphs but none gives
a Lefschetz projector. This conclusion concerns the given graph
inclusions. Existence of an abstract Lefschetz summand is a
separate issue, as in Corollary~\ref{weil31}.

\section{Limitations and open problems}\label{s:open}
The obstructions are identities in Chow groups. Deciding them for every variety remains open. Encoding by a graph can change the summand, and a favorable retraction does not imply the same result for every retraction.
Theorem~\ref{univ31} requires an infinite field and numerical independence. The negative answer in Corollary~\ref{weil31} concerns a fixed source and target and every split dominant graph between them. It does not assert that an abstract summand is inaccessible by arbitrary correspondences. These limitations leave two distinct questions.

\smallskip
\noindent\textit{Question.} For which smooth projective targets
$X$ and abelian sources $A$ does a split dominant graph exist,
and when can one choose it with a Lefschetz projector?
This is the graph case of Kahn's Question~6.3.

\smallskip
\noindent\textit{Question.} Without commutativity of
$\operatorname{End}^0(A)$, which actions on algebraic classes
can replace the parity constraint of Proposition~\ref{parity32}
in the Picard number one case?

\section*{Provenance and review}
ChatGPT and Codex assisted with mathematical development, literature searches, computation, writing and editing. The arguments are offered for independent review. No formal verification, complete human certification or assertion of priority is implied.

\end{document}